\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{subcaption}
\usepackage{array,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots,fillbetween}
\pgfplotsset{
  keep if/.style 2 args={x filter/.code={%
    \edef\tempa{\thisrow{#1}}\edef\tempb{#2}%
    \ifx\tempa\tempb\else\fi}},
  keep if both/.style n args={4}{x filter/.code={%
    \edef\tempa{\thisrow{#1}}\edef\tempb{#2}%
    \edef\tempc{\thisrow{#3}}\edef\tempd{#4}%
    \ifx\tempa\tempb\ifx\tempc\tempd\else\fi
    \else\fi}},
  figaxis/.style={axis line style={qgray},tick style={qgray},
    tick label style={font=\scriptsize},label style={font=\small},
    title style={font=\footnotesize}},
  panel/.style={figaxis, scale only axis, axis lines=left,
    label style={font=\footnotesize}},
}
\tikzset{fourup/.style={trim axis left, trim axis right}}
\newlength{\fourpad}\newlength{\fourcol}\newlength{\fouraxis}\newlength{\fourspan}
\newcommand{\fourupsetup}{%
  \setlength{\fourpad}{0.9cm}%
  \setlength{\fourcol}{\dimexpr(\linewidth-\fourpad)/4\relax}%
  \setlength{\fouraxis}{\dimexpr\fourcol-1.15cm\relax}%
  \setlength{\fourspan}{\dimexpr4\fourcol-1.15cm\relax}}
\definecolor{qpos}{RGB}{221,233,246}
\definecolor{qcone}{RGB}{46,94,152}
\definecolor{qaccent}{RGB}{204,85,30}
\definecolor{qgray}{RGB}{125,125,125}
\definecolor{qhard}{RGB}{238,214,200}
\definecolor{qgreen}{RGB}{62,130,86}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[titles]{tocloft}
\usepackage[
  hidelinks,
  pdftitle={The Spin Glass Is Half Full: Positive Curvature and Smoothed Exact Quadratic Binary Optimization},
  pdfauthor={Marc Harary}
]{hyperref}
\usepackage[numbers]{natbib}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\rnd}{\operatorname{rnd}}
\newcommand{\SmoothedPReal}{\mathsf{Smoothed\text{-}P}_{\mathbb R}}
\newcommand{\NCQUBO}{r\text{-}\mathrm{NCQUBO}}
\newcommand{\IQUBO}{r\text{-}\mathrm{IQUBO}}

\title{The Spin Glass Is Half Full:\\
Positive Curvature and Smoothed Exact\\ Quadratic Binary Optimization}
\author{Marc Harary\thanks{Correspondence to
  \href{mailto:hararymarc2@gmail.com}{\nolinkurl{hararymarc2@gmail.com}}.}\\[3pt]
\small Department of Computer Science\\
\small University of Illinois Urbana-Champaign\\[3pt]
\small \href{mailto:mharary2@illinois.edu}{\nolinkurl{mharary2@illinois.edu}}}
\date{19 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For fixed rational quadratic forms with a positive eigenvalue, we give
an exact Turing algorithm with expected polynomial bit complexity on
Gaussian factor columns rounded at a stated precision. For the planar
objective $\lambda_n z_1^2-(z_2-1/4)^2$ over subset sums of independent
standard Gaussian columns rounded to $6n$ fractional bits, this bound
holds at $\lambda_n=n^{-2}$. At $\lambda_n=2^{-13n}$ a lattice assumption
and finite-input conventions rule out expected polynomial bit time.
The two bounds use the same rounded input model. The intermediate
curvature regime is open.

In the unit-cost real-RAM model with continuous factors, at most $r+1$
fixed improvement cones put every maximizing aggregate on a Pareto
frontier. This gives exact expected-polynomial optimization for fixed
dimension $r$ and a fixed form with positive curvature. Under polynomial
scale bounds, a separate bin-and-slope algorithm needs just one independent
Gaussian scalar per column along one fixed positive direction. For
centered Gaussian columns and $H_n=\operatorname{diag}(\lambda_n I_p,-I_q)$
with $\lambda_n=e^{-\alpha n+o(n)}$ and $\alpha\ge0$, the cone method's
real-RAM runtime exponent is $\min\{q\alpha/2,\log2\}$ with maxima
filtering and twice that with pairwise filtering.
\end{abstract}

\newpage
{\small\setcounter{tocdepth}{2}\tableofcontents}
\newpage

\section{Introduction}\label{sec:introduction}

We give an exact Turing algorithm with expected polynomial bit time for
fixed-rank quadratic maximization on rounded Gaussian factor inputs. The
upper bound requires a positive eigenvalue and a specified input precision.
In a planar family at one fixed precision, we also prove conditional
hardness once the positive curvature is sufficiently small. For continuous
Gaussian inputs, the real-RAM results quantify how much randomness the
algorithms need and how their running time grows as curvature shrinks.

We represent the quadratic objective using $r$ linear combinations of its $n$ binary
variables.  Fix a symmetric matrix
$H\in\R^{r\times r}$, an affine term $\ell\in\R^r$, a constant $\kappa$, and
columns $V_1,\ldots,V_n\in\R^r$.  For $x\in\{0,1\}^n$ put
\begin{equation}\label{eq:intro-objective}
 z(x)=\sum_{i=1}^n x_iV_i,
 \qquad
 f(x)=z(x)^\top Hz(x)+\ell^\top z(x)+\kappa.
\end{equation}
We call $x$ a string and $z(x)$ its aggregate.  Let $V$ be the $r\times n$ matrix with
columns $V_i$.  As a function of $x$, the quadratic part of $f$ has matrix
$V^\top HV$, so this quadratic unconstrained binary optimization (QUBO)
instance has rank at most $r$. We ask for an exact maximizer. In the
fixed-form results, $r$ and $H$ are fixed as $n$ grows. The curvature
results allow the eigenvalues of $H$ to vary with $n$ at fixed dimension.

The signs of the eigenvalues of $H$ govern the worst case.  If $H\succeq0$,
then $f$ is convex in $z$ and attains its maximum over the zonotope
$\sum_i[0,V_i]$ at a vertex, which is a subset sum.  For fixed $r$ the
zonotope has $O(n^{r-1})$ vertices, and enumerating them takes polynomial time
\citep{allemand-et-al-2001,ferrez-et-al-2005}.  With an affine term, a single
negative eigenvalue makes the problem weakly NP-hard.  With $r=1$ and $H=-1$, maximizing
$-(\sum_ia_ix_i-t)^2$ solves closest Subset Sum.  Testing whether the optimum
is zero decides Subset Sum.  Adding a positive eigenvalue does not
help in the worst case, as the planar saddle shows
(Proposition~\ref{prop:hard}).  Table~\ref{tab:trichotomy}
lists the three sign classes.

\subsection{Rounded Gaussian inputs and Turing bit complexity}
\label{sec:intro-rounded}

\paragraph{Exact optimization at finite precision.}
Fix the dimension $r$ and a rational form $H$ with a positive eigenvalue.
Draw columns $V_i=a_i+\sigma G_i$, where the $G_i$ are independent standard
Gaussian vectors and the centers have norm at most $A$. Round each
coordinate to $b$ fractional bits. With rational affine data and
$b\ge6n+\lceil\log_2(1/\sigma)\rceil$, Proposition~\ref{prop:rounded}
gives an exact algorithm with expected bit cost polynomial in $n$, $b$,
the description length of the deterministic rational data, $A$, and
$1/\sigma$. The algorithm maximizes the objective on the rounded columns,
over the cube or an exact-cardinality layer. For the planar form
$H=\operatorname{diag}(\lambda_n,-1)$, the same proposition gives a bound
uniform in the supplied rational $\lambda_n>0$, with polynomial
dependence on $\max\{1,\lambda_n^{-1/2}\}$.

\paragraph{Two regimes of the same rounded problem.}
Round independent standard planar Gaussian columns to $6n$ fractional bits.
Given these columns and rational $\lambda_n$ in binary, maximize
\[
 \lambda_n z_1^2-(z_2-1/4)^2
\]
over their subset sums $z$. At $\lambda_n=n^{-2}$, an exact Turing
algorithm runs in expected polynomial bit time. At $\lambda_n=2^{-13n}$,
no exact Turing algorithm has that bound under Assumption~\ref{ass:vv}
and the sampler convention of Section~\ref{sec:conventions}.
Corollary~\ref{cor:common-precision} proves both bounds with these same
inputs, objective family, and cost model. Only $\lambda_n$ changes.
The intermediate curvature regime is open.

\paragraph{Hardness at and near the concave endpoint.}
The conditional lower bounds of Section~\ref{sec:concave} use the
Vafa--Vaikuntanathan assumption in the rounded Turing model.
At $\lambda=0$, consider
the rank-one fixed-target problem of maximizing $-(a^\top x-1/4)^2$ for
Gaussian $a$.  On inputs rounded to linear precision, or even to
polylogarithmic precision of degree above three, it has no exact Turing
algorithm with polynomial expected running time
(Theorem~\ref{thm:concave-endpoint}).  The same hardness holds for
$H=\operatorname{diag}(2^{-\nu_n},-1)$ when the positive term is too small to
resolve at the input precision.  On an event of probability tending to one,
that term then only breaks ties among subsets of minimum residual.  For a
polynomially bounded integer exponent and inputs rounded to $b_n$ bits at
such a precision, the condition reads $\nu_n\ge2b_n+4\log_2n+3$
(Theorem~\ref{thm:window}).  It covers every polynomially bounded integer
$\nu_n\ge\gamma n$, for fixed $\gamma>0$, at precision $b_n=\lceil Cn\rceil$
with $0<C<\gamma/2$, and the schedule $\nu_n=\lceil3(\log_2(2n))^4\rceil$ at
polylogarithmic precision (Corollary~\ref{cor:window-rates}).
Table~\ref{tab:phase} in Section~\ref{sec:phase} records the bounds at common precision.

\paragraph{Hardness with noise in flat or negative directions.}
Proposition~\ref{prop:flat-switch} encodes arbitrary Subset
Sum with noise only along a flat direction.
Proposition~\ref{prop:negative-padding} does the same with noise only along
one negative direction.  Both use fixed indefinite forms with deterministic
coordinates bounded by one, and both round each Gaussian to $2N+10$
fractional bits for $N$ items.  An always-exact Turing algorithm with polynomial
expected bit time on these rounded inputs would give
$\mathrm{NP}=\mathrm{RP}$.  At rank two, the negative-axis instance of
Example~\ref{ex:same-center} is hard for a different reason.  With
inverse-polynomial probability its exact maximizers solve a Gaussian
discrepancy search, and that search is hard under the lattice assumption of
\citet{vafa-vaikuntanathan-2025} (Theorem~\ref{thm:rank-two-negative}).
Whether such rank-two instances encode arbitrary Subset Sum is open.  Unless
$\mathrm{NP}=\mathrm{RP}$, Theorem~\ref{thm:witness-list} and
Corollary~\ref{cor:no-witness-reduction} rule out randomized polynomial-time
reductions that place a unique witness in designated bits of a maximizer with
inverse-polynomial probability.

\subsection{Continuous Gaussian inputs and real-RAM work}
\label{sec:intro-continuous}

\suppressfloats[t]
\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\linewidth}
 >{\raggedright\arraybackslash}p{.19\linewidth}
 >{\raggedright\arraybackslash}p{.24\linewidth}
 >{\raggedright\arraybackslash}p{.30\linewidth}@{}}
\toprule
Signs of $H$ & Worst case &
Continuous factors (unit-cost real-RAM) &
Rounded Gaussian factors (Turing bit time)\\
\midrule
positive semidefinite &
polynomial by vertex enumeration &
polynomial without noise (Proposition~\ref{prop:psd}) &
expected polynomial at the precision of Proposition~\ref{prop:rounded}
for $H\ne0$\\
negative semidefinite and nonzero, with a target &
weakly NP-hard (Subset Sum) &
\textemdash &
conditional hardness at rank one with a fixed target
(Theorem~\ref{thm:concave-endpoint})\\
indefinite &
weakly NP-hard for $\operatorname{diag}(1,-1)$ &
expected polynomial with Gaussian factor noise (Theorem~\ref{thm:main}) &
expected polynomial for fixed rational $H$ under the precision bound
of Proposition~\ref{prop:rounded}\\
\bottomrule
\end{tabular}
\caption{Fixed-rank quadratic binary maximization. The rounded upper bounds
use rational form and affine data and the precision specified in
Proposition~\ref{prop:rounded}. The rounded rank-one lower bound excludes
expected polynomial bit time under Assumption~\ref{ass:vv} and the sampler
convention of Section~\ref{sec:conventions}. A dash marks a case outside
the bounds displayed here.}
\label{tab:trichotomy}
\end{table}

The planar family of Section~\ref{sec:intro-rounded} lies in the indefinite row of Table~\ref{tab:trichotomy} for
$\lambda_n>0$. Its negative direction encodes the target through a squared
discrepancy. The positive direction supplies finitely many fixed cones, and
at each point one of them consists of improving steps. At a
maximizer, that cone contains no displacement to a different attainable
point. Figure~\ref{fig:escape-cones} shows the geometry in the plane.

\begin{figure}[tbp]
\centering
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}[scale=1.3,>={Stealth[length=2.2mm]},font=\small]
 \fill[qpos] (0,0) -- (1.7,1.7) -- (1.7,-1.7) -- cycle;
 \fill[qpos] (0,0) -- (-1.7,1.7) -- (-1.7,-1.7) -- cycle;
 \draw[qgray!70,dashed] (-1.7,-1.7) -- (1.7,1.7);
 \draw[qgray!70,dashed] (-1.7,1.7) -- (1.7,-1.7);
 \draw[->,qgray] (-1.7,0) -- (1.85,0) node[right] {$v_1$};
 \draw[->,qgray] (0,-1.7) -- (0,1.85) node[above] {$v_2$};
 \fill[qcone,opacity=.85] (0,0) -- (4:1.45) arc[start angle=4,end angle=24,radius=1.45] -- cycle;
 \fill[qcone,opacity=.85] (0,0) -- (-24:1.45) arc[start angle=-24,end angle=-4,radius=1.45] -- cycle;
 \fill[qcone,opacity=.85] (0,0) -- (177:1.45) arc[start angle=177,end angle=183,radius=1.45] -- cycle;
 \node[qcone] at (16:1.72) {$K_1$};
 \node[qcone] at (-16:1.72) {$K_2$};
 \node[qcone] at (-1.3,0.27) {$K_3$};
 \node[qgray] at (0.62,1.45) {$q<0$};
 \node[qgray] at (0.62,-1.45) {$q<0$};
 \node[qcone!75!black] at (1.25,-1.05) {$q>0$};
 \node[qcone!75!black] at (-1.25,-1.05) {$q>0$};
\end{tikzpicture}
\caption{Three cones inside $\{q>0\}$}
\label{fig:escape-cones-a}
\end{subfigure}\hfill
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}[scale=1.3,>={Stealth[length=2.2mm]},font=\small]
 \begin{scope}
  \clip (-1.7,-1.7) rectangle (1.7,1.7);
  \foreach \c in {-1.3,-0.5175} {
    \draw[qgray!75,thin,domain=-1.7:1.7,samples=60] plot ({\x},{sqrt(\x*\x-\c)});
    \draw[qgray!75,thin,domain=-1.7:1.7,samples=60] plot ({\x},{-sqrt(\x*\x-\c)});
  }
  \foreach \c in {0.3,1.0} {
    \draw[qgray!75,thin,domain=-1.7:1.7,samples=60] plot ({sqrt(\x*\x+\c)},{\x});
    \draw[qgray!75,thin,domain=-1.7:1.7,samples=60] plot ({-sqrt(\x*\x+\c)},{\x});
  }
  \fill[qaccent,opacity=.28] (0.35,0.8) -- ++(-24:1.15) arc[start angle=-24,end angle=-4,radius=1.15] -- cycle;
  \draw[qaccent,thick] (0.35,0.8) -- ++(-24:1.15);
  \draw[qaccent,thick] (0.35,0.8) -- ++(-4:1.15);
 \end{scope}
 \draw[->,qgray] (-1.7,0) -- (1.85,0) node[right] {$z_1$};
 \draw[->,qgray] (0,-1.7) -- (0,1.85) node[above] {$z_2$};
 \draw[->,qcone,very thick] (0.35,0.8) -- ++({0.55*0.7/1.746},{-0.55*1.6/1.746}) node[left] {$g$};
 \fill[black] (0.35,0.8) circle[radius=1.4pt] node[above left] {$z$};
 \node[qaccent!85!black] at (1.18,0.18) {$z+K_2$};
\end{tikzpicture}
\caption{Escape from a point $z$}
\label{fig:escape-cones-b}
\end{subfigure}
\caption{Escape cones for $H=\operatorname{diag}(1,-1)$.  (a)~The shaded double
wedge is the region where $q(v)=v^\top Hv$ is positive.  Three narrow cones lie inside
it except at the origin, and every nonzero functional is strictly positive on all
nonzero vectors in at least one cone.  (b)~Level curves of $f(z)=z_1^2-z_2^2$ and a
point
$z$ with gradient $g=2Hz$.  The cone $K_2$ makes an acute angle with $g$, and
its directions have positive curvature.  Hence $f$ strictly increases
along every step from $z$ into $z+K_2$.  If $z$ were a maximizing subset sum,
no other subset sum could lie in $z+K_2$, so $z$ would be maximal in the order
of $K_2$ (Lemma~\ref{lem:escape-cones}).}
\label{fig:escape-cones}
\end{figure}

\paragraph{One positive eigenvalue suffices.}
Let $V_i=a_i+\sigma G_i$, with independent standard Gaussian vectors $G_i$ and
adversarial centers $a_i$ of norm at most $A$.  For every fixed $H$ with a
positive eigenvalue, Theorem~\ref{thm:main} gives a deterministic algorithm
that returns a global maximizer on every realization.  Its expected number of
real-arithmetic operations is polynomial in $n$, $A$, and $1/\sigma$.

The algorithm rests on one geometric fact (Lemma~\ref{lem:escape-cones}).
There are at most $r+1$ simplicial cones, depending only on $H$, with the
following property.  From every point $z$, one of them leads strictly upward,
in the sense that every nonzero step from $z$ into it strictly increases $f$.
We call them escape cones.  A nonzero gradient selects the cone, since every
nonzero vector of that cone must make an acute angle with the gradient.  At a
stationary point any of them works.  An attainable aggregate $z'$
strictly dominates $z$ in a cone order when
$z'-z$ is a nonzero vector in that cone. A maximizing aggregate is
undominated in the order of any cone of improving steps at that point, so it
lies on that cone's Pareto frontier.  The
standard item-by-item Pareto dynamic program computes these frontiers, and we
call the resulting algorithm the cone method.  To bound the sizes of the
frontiers, we pass to the coordinates of each cone.  There the Gaussian noise
of a column has correlated entries, which the fixed-moment bounds of
\citet{brunsch-roeglin-2015} do not allow.  We split that noise into an
isotropic part and an independent remainder.  Conditionally on the remainder,
and after a truncation, the bounds apply.

\paragraph{One noisy positive direction suffices.}
In real arithmetic, Theorem~\ref{thm:one-direction} needs only one independent
Gaussian scalar per column, along a fixed direction of positive curvature. Every other
coordinate may be adversarial within the stated scale bounds. The
algorithm rounds the deterministic coordinates to group strings into bins.
It evaluates the final candidates on the original real input. Within a bin the objective is nearly a convex function of the noisy sum plus
a linear term, so a maximizer is nearly best for the linear score at a nearby
slope.  In each bin the algorithm keeps the strings that are nearly best for
one of polynomially many fixed linear scores.  A Gaussian count of
near-winners (Lemma~\ref{lem:near-winners}) bounds each list by
$e^{\sqrt{2/\pi}}<2.23$ strings in expectation.

A flat direction $e$, with $e^\top He=0$, still suffices when the noisy
coordinate enters $f$ with a coefficient bounded away from zero
(Theorem~\ref{thm:flat-margin}).

\paragraph{Exact runtime rates as positive curvature shrinks.}
For $H_\lambda=\operatorname{diag}(\lambda,-1)$ the number of escape cones
stays at three, and their apertures shrink like $\sqrt\lambda$ as
$\lambda\downarrow0$. The cone method remains expected-polynomial while
$\lambda_n\ge n^{-O(1)}$ and $A/\sigma\le n^{O(1)}$
(Theorem~\ref{thm:poly-resolution}). With centered Gaussian columns and
$\lambda_n=e^{-\alpha n+o(n)}$ for $\alpha\ge0$, the exponential growth rate
of the expected final frontier size is $\min\{\alpha/2,\log2\}$
(Theorem~\ref{thm:entropy}). For
$H_n=\operatorname{diag}(\lambda_nI_p,-I_q)$ with fixed $p,q\ge1$, the
rate is $h=\min\{q\alpha/2,\log2\}$ (Theorem~\ref{thm:fixed-inertia}).

Theorem~\ref{thm:runtime-laws} gives the corresponding runtime laws. The
normalized log runtime converges in probability to $h$ for classical
maxima filtering and to $2h$ for exhaustive pairwise filtering. For every
fixed moment order $s>0$, the exponential rates of the $s$th runtime
moments are $sh$ and $2sh$, respectively. These rates count unit-cost real operations for the two
implementations of the cone method on continuous Gaussian inputs.

\subsection{Where the results are proved}\label{sec:proof-map}

\paragraph{Shared deterministic argument.}
Section~\ref{sec:model} fixes the two models and proves the worst-case
facts. Section~\ref{sec:cones} constructs the escape cones and proves
the exactness of the cone method for any supplied columns.

\paragraph{Rounded Turing proofs.}
Appendix~\ref{app:rounded} proves the bit upper bound. It uses the
continuous work moments from Appendix~\ref{app:smoothing-proofs}, controls
changes to dominance comparisons after rounding, and charges each
operation by its bit cost. Section~\ref{sec:conventions} states the
finite-input conventions. Sections~\ref{sec:obstructions} and
\ref{sec:witness-lists} give directional hardness and limits on witness
reductions. Section~\ref{sec:concave} gives the curvature lower bounds
and combines them with the bit upper bound at a common precision.

\paragraph{Continuous real-RAM proofs.}
Section~\ref{sec:smoothing} and Appendix~\ref{app:main-proof} bound the work of
the cone method under full Gaussian factor noise.
Sections~\ref{sec:near-winners}--\ref{sec:flat-margin} and Appendix~\ref{app:directions-proofs}
give the algorithms for one noisy direction. Section~\ref{sec:shrinking}
and Appendices~\ref{app:shrinking-proofs} and~\ref{app:inertia} derive the
frontier and runtime laws. Appendix~\ref{app:blocks} extends smoothing
to independent vector blocks. Appendix~\ref{app:verification} describes
the Lean checks and the companion archive.

\subsection{What is imported and what is new}\label{sec:intro-new}

The closest earlier smoothed-optimization theorem we found is that of
\citet{kelner-nikolova-2007}.  They
minimize a quasiconcave function of constant rank exactly in expected
polynomial time under a random perturbation of its rank subspace.  Our setting
differs in two ways.  The objective here is an indefinite quadratic, so $-f$
is generally not quasiconcave, and a maximizer need not be a vertex of the
zonotope.  The perturbation here is independent Gaussian noise on each column
around adversarial centers, not a random choice of subspace.
Section~\ref{sec:related} discusses this and other precedents.

Each principal argument combines published tools with a step proved here.  For
each we name the tools first and the new step second.  To our knowledge the
new steps are not in the literature.  The claim rests on a theorem-by-theorem
literature search, and it concerns only these steps, not the imported tools.
\begin{enumerate}
\item \emph{Escape cones.}  We take positive spanning sets and their cosine
measure \citep{davis-1954,conn-et-al-2009,regis-2016} and item-by-item Pareto
dynamic programming \citep{bazgan-et-al-2009}.  We add a minimal positive
basis placed inside the positive-curvature region and thickened into cones of
strict improvement.  The union of the Pareto frontiers of these cones contains
every global maximizer (Lemma~\ref{lem:escape-cones}).
\item \emph{Smoothed frontiers.}  We take the fixed-moment Pareto bounds of
\citet{brunsch-roeglin-2015} and \citet{beier-et-al-2023}.  We add covariance
splitting and truncation, which put Gaussian factor noise into their
coefficient model and give Theorem~\ref{thm:main}.  Appendix~\ref{app:blocks}
adapts a small-ball lemma of \citet{roeglin-2008} to give a fixed-moment
bound for independent vector blocks.
\item \emph{Direction of the noise.}  We take the NP-completeness of Subset
Sum \citep{garey-johnson-1979}, the isolation lemma
\citep{mulmuley-vazirani-vazirani-1987}, and the lattice assumption of
\citet{vafa-vaikuntanathan-2025}.  We add the one-direction algorithm
(Theorem~\ref{thm:one-direction}), the flat-direction theorem and
counterexample (Theorem~\ref{thm:flat-margin} and
Proposition~\ref{prop:flat-switch}), the negative-direction constructions
(Proposition~\ref{prop:negative-padding} and
Theorem~\ref{thm:rank-two-negative}), and the rank-two witness-list theorem
(Theorem~\ref{thm:witness-list}).
\item \emph{Resolution of curvature.}  We take the same Pareto bounds and
classical maxima filtering \citep{kung-luccio-preparata-1975}.  We add a
lower bound that counts occupied intervals of the transverse subset sums.
Together with matching upper bounds, it
identifies the exponential growth rate of the frontier
(Theorems~\ref{thm:entropy} and~\ref{thm:fixed-inertia}).  We also prove the
runtime laws of Theorem~\ref{thm:runtime-laws}.
\item \emph{Conditional lower bounds.}  We take the random-subset-sum theorem
\citep{lueker-1998,da-cunha-et-al-2023} and the lattice-based hardness of
number partitioning \citep{vafa-vaikuntanathan-2025}.  We add the two-copy
bridge from fixed-target subset sum to ternary number partitioning, with its
rounding analysis at every admissible precision (Section~\ref{sec:endpoint}),
and the argument of Theorem~\ref{thm:window} that curvature below the input
resolution cannot change which residual an exact maximizer chooses.  We claim
no new lattice result.
\end{enumerate}

\subsection{The spin-glass reading}

In the spin variables $2x_i-1\in\{-1,1\}$, the quadratic part is built from $r$
patterns, as in a Hopfield energy \citep{hopfield-1982}.  In an eigenbasis of
$H$, the patterns are the $r$ rows of $V$ written in that basis, and those
for negative eigenvalues enter with a negative sign.  One negative pattern
with a fixed target gives closest Subset Sum.  Lemma~\ref{lem:two-copy}
connects it to number partitioning.  Two subsets close to the same target
give a small signed discrepancy when their sums are subtracted.

\citet{mertens-1998} found a phase transition in random number partitioning
with the methods of statistical physics, and
\citet{borgs-chayes-pittel-2001} proved that it is sharp.  Restricted
classes of algorithms provably fail on it
\citep{gamarnik-kizildag-2023,mallarapu-sellke-2025}.  Under a lattice
assumption, no polynomial-time algorithm finds partitions of small
discrepancy \citep{vafa-vaikuntanathan-2025}.  The two-copy bridge gives conditional Turing hardness for
fixed-target Subset Sum on rounded Gaussian inputs (Section~\ref{sec:endpoint}).
Positive curvature supplies the escape cones and admits a one-direction
real-arithmetic algorithm under polynomial scale bounds. The title refers
to these roles for the two signs of curvature. The comparison at common
precision is the rounded Turing result of Corollary~\ref{cor:common-precision}.

\section{Model, worst case, and smoothing}\label{sec:model}

This section fixes the problem and shows why we need smoothing.  It has three
parts.  We first state the objective and the feasible sets.  We then record
the worst case.  Positive semidefinite forms are easy.  A single negative
eigenvalue makes the problem weakly NP-hard, and adding a positive eigenvalue
does not help.  This hardness motivates the third part, the Gaussian factor
model, in which we prove tractability in real arithmetic.  The same subsection
fixes a second model of computation, the Turing model on rounded inputs.
There we bound the bit cost of our algorithm, and later sections prove
conditional hardness for every exact algorithm.

\subsection{Objective and feasible sets}

Throughout, the rank $r\ge1$ and the form $H=H^\top\in\R^{r\times r}$ are
fixed, unless we name a sequence $H_n$ explicitly.  The objective is
\eqref{eq:intro-objective}.  When we regard it as a function of the
aggregate, we write $f(z)=z^\top Hz+\ell^\top z+\kappa$.  The feasible family
is either the whole cube $\{0,1\}^n$ or an exact-cardinality layer
\[
 \mathcal X_{n,k}=\Bigl\{x\in\{0,1\}^n:\sum_ix_i=k\Bigr\}.
\]
An \emph{exact} algorithm returns a feasible maximizer on every input.  In the
Gaussian factor model below, randomness enters only through the analysis of running
time.  The algorithm itself never errs.

Complexity classes contain languages, so we also state the problem as a
decision problem.  For a fixed rational form $H$ with a positive eigenvalue,
define the threshold language over rational data
\begin{equation}\label{eq:language}
 \NCQUBO(H)=\Bigl\{\langle V,\ell,\kappa,\tau\rangle:
 \max_{x\in\{0,1\}^n}f(x)\ge\tau\Bigr\}.
\end{equation}
In the name, $r$ is the rank and NC stands for nonconcave.  When $H$ is
indefinite, we write $\IQUBO(H)$ for the same language, with I for
indefinite.  The notation names one language per fixed form.  A sequence of
forms that degenerates as $n$ grows gives a different problem, and
Section~\ref{sec:shrinking} shows why the distinction matters.

\subsection{The worst case}

We now record the worst case that the smoothed results must beat.  Three
facts describe it, one for each row of Table~\ref{tab:trichotomy}.  The first is
that positive semidefinite forms need no smoothing.

\begin{proposition}[Positive-semidefinite endpoint]\label{prop:psd}
Fix $r$ and $H\succeq0$.  Over $\{0,1\}^n$ the objective $f$ attains its maximum at a
vertex of the zonotope $\sum_{i=1}^n[0,V_i]$.  For $n\ge1$ the zonotope has at most
$2\sum_{j=0}^{r-1}\binom{n-1}j=O_r(n^{r-1})$ vertices, each a subset sum.
When $n=0$, the empty sum gives the single vertex $0$.  A
deterministic algorithm finds an exact maximizer in polynomial time.
\end{proposition}

\begin{proof}
The function $z\mapsto f(z)$ is convex, so it attains its maximum over the
zonotope at a vertex.  Every zonotope vertex is the image of a cube vertex.
The stated count is the general-position maximum, and degeneracies only
decrease it.  Fixed-dimensional algorithms for zonotopes or hyperplane
arrangements list the vertices in polynomial time, and evaluating $f$ at each
vertex returns an optimum
\citep{allemand-et-al-2001,ferrez-et-al-2005,karystinos-liavas-2010}.
\end{proof}

The second fact is that a negative eigenvalue makes the problem weakly
NP-hard already at rank one.  For positive integers $a_i$ and $t$, the maximum of
$-(\sum_ia_ix_i-t)^2$ over $x\in\{0,1\}^n$ is zero exactly when some subset
sums to $t$.  Deciding whether such a subset exists is Subset Sum \citep{garey-johnson-1979}.

The third fact is that a positive eigenvalue does not remove this hardness.
The reduction below puts a Subset Sum instance on the negative axis and adds
one anchor item, $x_0$, whose column lies on the positive axis.  The affine
term makes $x_0=1$ cost a fixed amount, so every optimum has $x_0=0$ and the
positive direction never helps.

\begin{proposition}[Weak hardness of $\operatorname{diag}(1,-1)$]
\label{prop:hard}
Fix $r=2$ and $H=\operatorname{diag}(1,-1)$.  Deciding whether
$\max_{x}f(x)\ge\tau$ for rational $V_i$, $\ell$, and $\tau$ is weakly
NP-hard, even with $\|V_i\|\le1$, $\|\ell\|\le2$, and $\kappa=0$.  The induced
QUBO matrix $V^\top HV$ of the reduction has exactly one positive and one
negative eigenvalue.
\end{proposition}

\begin{proof}
Reduce from Subset Sum with $n\ge1$ positive integer weights $s_1,\ldots,s_n$ and a nonnegative integer target $B$.
Let $M=\max\{B,s_1,\ldots,s_n\}$, and set
\[
 V_0=(1/2,0)^\top,\qquad V_i=(0,s_i/(2M))^\top\ (1\le i\le n),\qquad
 \ell=(-1,B/M)^\top,\qquad \tau=\frac{B^2}{4M^2}.
\]
For a selection $(x_0,x_1,\ldots,x_n)$, write $S=\sum_{i\ge1}s_ix_i$.  Since
$x_0^2=x_0$, the objective equals
\[
 -\frac{x_0}4+\frac{B^2}{4M^2}-\frac{(S-B)^2}{4M^2}\le\tau,
\]
with equality exactly when $x_0=0$ and $S=B$.  Hence $\max_xf(x)\ge\tau$
exactly when some subset of the weights sums to $B$.  All output rationals share
the denominator $4M^2$. A linear scan finds $M$, and each item then costs
one integer multiplication. If every source number has at most $L$ bits, the
denominator and every numerator have at most $2L+2$ magnitude bits, so the
reduction runs in
polynomial bit time. The scaling gives $\|V_i\|\le1/2$ and
$\|\ell\|\le\sqrt2$.  Write
$s=(s_1,\ldots,s_n)^\top$.  The induced matrix is
$\operatorname{diag}\bigl(1/4,-ss^\top/(4M^2)\bigr)$.  Its inertia is
$(1,1,n-1)$ because $s\ne0$.  Subset Sum is weakly NP-complete
\citep{garey-johnson-1979}.  The integral fixed-rank problem admits
pseudopolynomial algorithms \citep{cela-klinz-meyer-2006}, so weak hardness
is the relevant baseline.
\end{proof}

\begin{example}[A small instance]\label{ex:reduction}
Take the Subset Sum instance $\{3,5,7\}$ with target $B=8$, so that $M=8$ and
$\tau=1/4$.  The construction gives $V_0=(1/2,0)$, $V_1=(0,3/16)$,
$V_2=(0,5/16)$, $V_3=(0,7/16)$, and $\ell=(-1,1)$.  Completing both squares,
we find
\[
 f(z)=\Bigl(z_1-\frac12\Bigr)^2-\Bigl(z_2-\frac12\Bigr)^2,
\]
so the threshold set $\{f=\tau\}$ is a hyperbola.  Figure~\ref{fig:reduction}
plots the $16$ aggregates.  Only the witness $\{3,5\}$, with $x_0=0$, lies on
the hyperbola.  The next best selection, with sum $7$, scores $\tau-1/256$.
In the general reduction, a nonzero integer residual lowers the score by at least
$1/(4M^2)$.  The positive direction is present, but selecting the anchor
only lowers the score.
\end{example}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{axis}[panel,
  width=12.5cm, height=4.2cm,
  xmin=-0.04, xmax=1.0, ymin=-0.25, ymax=0.68,
  xlabel={$z_2=S/16$}, ylabel={$z_1=x_0/2$},
  xtick={0,0.25,0.5,0.75}, ytick={0,0.5},
  clip=true]
 \addplot[fill=qhard, draw=none, domain=-0.04:1.0, samples=80]
   {0.5-sqrt(0.25+(x-0.5)^2)} -- (axis cs:1.0,-0.25)
   -- (axis cs:-0.04,-0.25) -- cycle;
 \addplot[qaccent, thick, domain=-0.04:1.0, samples=80]
   {0.5-sqrt(0.25+(x-0.5)^2)};
 \addplot[only marks, mark=*, mark size=1.8pt, qgray,
   keep if both={x0}{0}{witness}{0},
   nodes near coords, point meta=explicit symbolic,
   every node near coord/.style={font=\scriptsize,qgray,anchor=south,yshift=1pt}]
   table[x=z2, y=z1, meta=S,row sep=\\] {
z1 z2 f witness S x0\\
0.000000 0.000000 0.000000 0 0 0\\
0.000000 0.187500 0.152344 0 3 0\\
0.000000 0.312500 0.214844 0 5 0\\
0.000000 0.500000 0.250000 1 8 0\\
0.000000 0.437500 0.246094 0 7 0\\
0.000000 0.625000 0.234375 0 10 0\\
0.000000 0.750000 0.187500 0 12 0\\
0.000000 0.937500 0.058594 0 15 0\\
0.500000 0.000000 -0.250000 0 0 1\\
0.500000 0.187500 -0.097656 0 3 1\\
0.500000 0.312500 -0.035156 0 5 1\\
0.500000 0.500000 0.000000 0 8 1\\
0.500000 0.437500 -0.003906 0 7 1\\
0.500000 0.625000 -0.015625 0 10 1\\
0.500000 0.750000 -0.062500 0 12 1\\
0.500000 0.937500 -0.191406 0 15 1\\
};
 \addplot[only marks, mark=o, mark size=1.8pt, qcone,
   keep if={x0}{1},
   nodes near coords, point meta=explicit symbolic,
   every node near coord/.style={font=\scriptsize,qcone,anchor=south,yshift=1pt}]
   table[x=z2, y=z1, meta=S,row sep=\\] {
z1 z2 f witness S x0\\
0.000000 0.000000 0.000000 0 0 0\\
0.000000 0.187500 0.152344 0 3 0\\
0.000000 0.312500 0.214844 0 5 0\\
0.000000 0.500000 0.250000 1 8 0\\
0.000000 0.437500 0.246094 0 7 0\\
0.000000 0.625000 0.234375 0 10 0\\
0.000000 0.750000 0.187500 0 12 0\\
0.000000 0.937500 0.058594 0 15 0\\
0.500000 0.000000 -0.250000 0 0 1\\
0.500000 0.187500 -0.097656 0 3 1\\
0.500000 0.312500 -0.035156 0 5 1\\
0.500000 0.500000 0.000000 0 8 1\\
0.500000 0.437500 -0.003906 0 7 1\\
0.500000 0.625000 -0.015625 0 10 1\\
0.500000 0.750000 -0.062500 0 12 1\\
0.500000 0.937500 -0.191406 0 15 1\\
};
 \addplot[only marks, mark=*, mark size=3pt, qaccent, keep if={witness}{1}]
   table[x=z2, y=z1,row sep=\\] {
z1 z2 f witness S x0\\
0.000000 0.000000 0.000000 0 0 0\\
0.000000 0.187500 0.152344 0 3 0\\
0.000000 0.312500 0.214844 0 5 0\\
0.000000 0.500000 0.250000 1 8 0\\
0.000000 0.437500 0.246094 0 7 0\\
0.000000 0.625000 0.234375 0 10 0\\
0.000000 0.750000 0.187500 0 12 0\\
0.000000 0.937500 0.058594 0 15 0\\
0.500000 0.000000 -0.250000 0 0 1\\
0.500000 0.187500 -0.097656 0 3 1\\
0.500000 0.312500 -0.035156 0 5 1\\
0.500000 0.500000 0.000000 0 8 1\\
0.500000 0.437500 -0.003906 0 7 1\\
0.500000 0.625000 -0.015625 0 10 1\\
0.500000 0.750000 -0.062500 0 12 1\\
0.500000 0.937500 -0.191406 0 15 1\\
};
 \node[qaccent!85!black, font=\scriptsize, anchor=south] at (axis cs:0.5,0.035) {$8$};
 \node[qaccent!85!black, font=\footnotesize, anchor=west] (wit) at (axis cs:0.6,0.25) {witness};
 \draw[qaccent!85!black, thin] (wit.west) -- (axis cs:0.515,0.025);
 \node[qaccent!85!black, font=\footnotesize] at (axis cs:0.5,-0.17) {$f>\tau$};
\end{axis}
\end{tikzpicture}
\caption{The reduction of Proposition~\ref{prop:hard} on the Subset Sum
instance $\{3,5,7\}$ with target $8$ (Example~\ref{ex:reduction}).  Each of
the $16$ selections gives an aggregate $z=(x_0/2,S/16)$, labeled by its subset sum $S$.  The plot puts $z_2$ on
the horizontal axis.  Gray dots have $x_0=0$, blue rings have $x_0=1$, and the large orange dot is
the witness.  The curve is the lower branch of the level set $f=\tau=1/4$ of
the saddle objective, and the shaded region below it, where $f>\tau$, contains
no aggregate.  Only the
witness $S=8$, with $x_0=0$, reaches the threshold.  Every other selection
scores at most $\tau-1/256$.}
\label{fig:reduction}
\end{figure}

The positive direction fails here because only one variable, $x_0$, can move
the aggregate along it, and the affine term switches that variable off.
Gaussian perturbation removes this obstacle.  It gives every column a nonzero
positive-axis component almost surely, so differences between aggregates can
now point into the region of positive curvature.  The algorithm of
Theorem~\ref{thm:main} then solves the perturbed instance exactly in expected
polynomial time in real arithmetic.  It does not recover the optimizer of the unperturbed hard
center, so it does not contradict Proposition~\ref{prop:hard}.  The next subsection defines the perturbation.

\subsection{Smoothing and the two models of computation}

In the Gaussian factor model, each column is an adversarial center plus
independent Gaussian noise,
\begin{equation}\label{eq:smoothing-model}
 V_i=a_i+\sigma G_i,
 \qquad G_i\stackrel{\mathrm{iid}}\sim N(0,I_r),
 \qquad 0<\sigma\le1,
 \qquad A=\max\Bigl\{1,\max_i\|a_i\|\Bigr\}.
\end{equation}
The affine term and the constant are also adversarial.  The model perturbs the $nr$ factor coordinates.  It does not perturb the
$\binom{n+1}2$ entries of $V^\top HV$, which remain dependent functions of
shared columns.  Section~\ref{sec:smoothing} applies a smoothed Pareto bound to the
transformed factor columns, whose independent Gaussian components are exposed by
conditioning.

\paragraph{Continuous factors and real-RAM work.}
The real-RAM receives the Gaussian realizations as exact reals and charges
unit cost per arithmetic operation or comparison. The expectation is over
the column perturbations. This is the model of the following definition.

\begin{definition}[Fixed-form real-arithmetic smoothed polynomial time]
\label{def:smoothed-p}
Fix $(r,H)$.  We write $\NCQUBO(H)\in\SmoothedPReal$ if there are a
deterministic real-RAM algorithm and a polynomial $p_{r,H}$ with two
properties.
\begin{enumerate}
\item The algorithm is exact on every realization.
\item For every $n$, every $A\ge1$, all centers with $\max_i\|a_i\|\le A$,
every $\ell$ and
$\kappa$, and every $0<\sigma\le1$, its running time $T$ satisfies
$\E T\le p_{r,H}(n,A,1/\sigma)$.
\end{enumerate}
\end{definition}

The polynomial and its constants may depend on the fixed pair $(r,H)$.  The
definition is the unit-cost real-arithmetic analogue of the smoothed
polynomial framework of \citet{blaeser-manthey-2015}.

\paragraph{Rounded inputs and Turing bit time.}
Rounding gives the Gaussian data a finite encoding. For $b\in\mathbb N$ put
\[
 \rnd_b(t)=2^{-b}\bigl\lfloor2^bt\bigr\rceil,
 \qquad\text{so that}\qquad
 |\rnd_b(t)-t|\le2^{-b-1},
\]
where $\lfloor\cdot\rceil$ rounds to a nearest integer.  A rounded instance
replaces every coordinate of every column by its rounding to $b$ fractional
bits. With rational form and affine data we count Turing bit operations.
An exact optimizer maximizes the objective evaluated on these rounded columns.
Proposition~\ref{prop:rounded} bounds the expected bit cost of the cone method
in this model once $b\ge6n+\lceil\log_2(1/\sigma)\rceil$.
\paragraph{Conditional hardness on rounded inputs.}
Sections~\ref{sec:directions} and~\ref{sec:concave} rule out expected
polynomial Turing bit time for the stated rounded input laws.
Section~\ref{sec:conventions} gives the sampler and clock conventions and
specifies which reductions use $\mathrm{NP}\ne\mathrm{RP}$ or the lattice
assumption. Corollary~\ref{cor:common-precision} uses the rounded model for
both its algorithm and its conditional lower bound.

With the problem, the worst case, the smoothing model, and the two models of
computation fixed, we can build the algorithm.  Section~\ref{sec:cones} builds its deterministic
part.
It shows that a positive eigenvalue puts every global maximizer on one of a
few Pareto frontiers, and that a standard dynamic program computes those
frontiers.

\section{Escape cones and exact Pareto programs}\label{sec:cones}

Section~\ref{sec:model} showed that a positive eigenvalue does not help in the
worst case.  This section shows what it does guarantee on every input.  The
argument is deterministic.  Whatever the columns are, a positive eigenvalue
confines the aggregate of every global maximizer to one of at most $r+1$
Pareto frontiers of the subset sums, one for each cone of a fixed family.

An indefinite quadratic can have its unique maximizing aggregate in the
interior of a full-dimensional zonotope. Take columns
$V_1=(1,2)$, $V_2=(-1,2)$, and $V_3=(0,4)$, and maximize
$f(z)=z_1^2-(z_2-4)^2$. The columns span the plane, so the induced quadratic
matrix has one positive and one negative eigenvalue. The zonotope has
center $c=(0,4)$, reached by taking $V_3$ or by taking $V_1$ and $V_2$.
The other subset sums are $c\pm V_i$ for $i=1,2,3$. Their scores are $-3$,
$-3$, and $-16$, respectively, for either sign, while $f(c)=0$. Every
vertex therefore scores strictly below the center.

We replace vertices by Pareto frontiers in two steps.  Section~\ref{sec:escape}
constructs at most $r+1$ cones, depending only on $H$, such that, from every
point, every nonzero step in one of them increases $f$.  A maximizer is then
maximal in the order of one of these cones.  Figure~\ref{fig:escape-cones},
in the introduction, draws them for $H=\operatorname{diag}(1,-1)$.
Section~\ref{sec:dp} turns each cone order into coordinatewise
dominance and computes its maximal subset sums with the standard Pareto
dynamic program.

\subsection{Escape cones}\label{sec:escape}

Positive curvature extends an uphill direction from small steps to steps of any length.  If
a step points uphill and has positive curvature, the quadratic term adds to
the linear gain instead of eroding it, so the step improves $f$ at every
length.  To make
the claim precise, write $q(v)=v^\top Hv$.  For every $z,v\in\R^r$, the exact
finite-difference identity
\begin{equation}\label{eq:finite-difference}
 f(z+v)-f(z)=(2Hz+\ell)^\top v+q(v)
\end{equation}
holds.  Suppose every nonzero direction in a cone has positive curvature and makes an
acute angle with the gradient $2Hz+\ell$.  Then every nonzero step in the cone strictly improves $f$.  We call a
closed cone whose nonzero vectors all have positive curvature an
\emph{improvement cone}.  The lemma below supplies finitely many such
cones, enough that every nonzero gradient makes an acute angle with every
nonzero vector of one of them.  Where the gradient vanishes, positive
curvature alone gives improvement in every cone.  We
call them escape cones, because from every point one of them leads strictly
upward.

\begin{lemma}[Escape cones]\label{lem:escape-cones}
Suppose $\lambda_{\max}(H)>0$.  There are $m\le r+1$ closed, pointed,
full-dimensional simplicial cones $K_1,\ldots,K_m$, depending only on $H$,
with the following property.  For every $z\in\R^r$ some $j$ satisfies
\[
 f(z+v)>f(z)\qquad\text{for all }v\in K_j\setminus\{0\}.
\]
Consequently, for every finite $D\subset\R^r$, every maximizer of $f$ on $D$
is maximal in at least one of the partial orders $u\preceq_jw\iff w-u\in K_j$.
\end{lemma}

The proof has three steps.  First we choose $r+1$ unit directions that lie in
the positive-curvature region and positively span $\R^r$.  Every nonzero
gradient then makes an acute angle with one of them.  Next we thicken each direction
into a cone.  Each cone is narrow enough that its nonzero vectors keep positive
curvature.  It is also narrow enough that every gradient that selected its
direction still has a positive inner product with all its nonzero vectors.
One width
serves every such gradient, because the directions have a uniform cosine
margin, the cosine measure $\beta_H$.  Finally, the
identity \eqref{eq:finite-difference} turns these two properties into strict
improvement.

\begin{proof}
\emph{Directions.}  The set $U_H=\{v:q(v)>0\}$, the positive-curvature
region, is nonempty because $H$ has a
positive eigenvalue.  It is open, symmetric, and closed under nonzero
scaling.  Choose $e\in U_H$, so that $-re\in U_H$ as well.  Because $U_H$ is
open and linear bases are dense in $(\R^r)^r$, we may choose a basis
$v_1,\ldots,v_r$ close enough to $(e,\ldots,e)$ that every $v_i$ lies in
$U_H$ and that $-\sum_iv_i$, which is close to $-re$, lies in $U_H$ as well.
By the minimal positive-basis construction,
$\{v_1,\ldots,v_r,-\sum_iv_i\}$ positively spans $\R^r$
\citep{davis-1954}, \citep[Chapter~2]{conn-et-al-2009},
\citep[Section~5]{regis-2016}.  Normalize these vectors to unit directions
$d_1,\ldots,d_{r+1}$.  Because they positively span $\R^r$, their cosine
measure satisfies
\begin{equation}\label{eq:cosine-measure}
 \beta_H:=\min_{\|g\|=1}\max_{i\le r+1}g^\top d_i>0.
\end{equation}

\emph{Cones.}  By continuity of $q$, choose $0<\eta<1$ with $2\eta<\beta_H/2$
such that the closed $2\eta$-neighborhood of each $d_i$ on the unit sphere
lies in $U_H$.  Choose unit, linearly independent generators
$u_{i1},\ldots,u_{ir}$ with $\|u_{ik}-d_i\|<\eta$, and let $K_i$ be their
nonnegative span.  Take a nonzero $v=\sum_kc_ku_{ik}$ with $c_k\ge0$, and put
$S=\sum_kc_k$.  Then $S>0$ and $\|v-Sd_i\|\le\eta S$, because each generator
lies within $\eta$ of $d_i$.  Since $\|Sd_i\|=S$, the reverse triangle
inequality gives $|\|v\|-S|\le\eta S$, so $\|v\|\ge(1-\eta)S>0$.  Hence
\[
 \Bigl\|\frac v{\|v\|}-d_i\Bigr\|
 \le\Bigl\|\frac v{\|v\|}-\frac vS\Bigr\|+\Bigl\|\frac vS-d_i\Bigr\|
 \le2\eta<\frac{\beta_H}2.
\]
Thus every nonzero $v\in K_i$, not only its generators, satisfies
\begin{equation}\label{eq:cone-properties}
 q(v)>0
 \quad\text{and}\quad
 \Bigl\|\frac v{\|v\|}-d_i\Bigr\|<\frac{\beta_H}2.
\end{equation}
Linear independence of the generators makes $K_i$ closed, pointed,
full-dimensional, and simplicial.

\emph{Improvement.}  Fix $z$ and put $g=2Hz+\ell$.  If $g\ne0$, then
\eqref{eq:cosine-measure} gives some $d_i$ with $g^\top d_i\ge\beta_H\|g\|$.
By \eqref{eq:cone-properties}, $g^\top v\ge\frac{\beta_H}2\|g\|\|v\|>0$ for
every nonzero $v\in K_i$.  The identity \eqref{eq:finite-difference} then
gives $f(z+v)-f(z)=g^\top v+q(v)>0$.  If $g=0$, then $f(z+v)-f(z)=q(v)>0$ on
every cone.  Finally, suppose that another point of $D$ dominated a maximizer
in the order of the cone selected at the maximizer.  That point would then
have strictly larger value, which is impossible.
\end{proof}

We import the positive-basis facts and the cosine measure.  The step specific
to this problem is to place the positive basis inside $U_H$, so that the
exact increment \eqref{eq:finite-difference} is positive on whole cones.  The
construction uses no objective margin and no separation between feasible
aggregates.  The apertures of the cones depend only on $H$.

\begin{example}[Vertices are not enough]\label{ex:zonotope}
Figure~\ref{fig:zonotope} shows another interior maximizer, this time for
six Gaussian columns, together with one improvement cone.  A convex objective attains its
maximum at one of the $12$ vertices of the zonotope.  The saddle objective
with $\ell=(0.1,1.5)$ attains its maximum at an interior subset sum $z^\star$,
where the gradient is $g\approx(1.08,0.45)$.  This gradient makes an acute
angle with every direction of the cone $K=\{v:|v_2|\le0.9v_1\}$, and every
nonzero vector of $K$ lies in the positive-curvature region.  The identity
\eqref{eq:finite-difference} therefore gives every point of $z^\star+K$ other
than $z^\star$ a larger value than $z^\star$, as in the proof of
Lemma~\ref{lem:escape-cones}.  So $z^\star+K$ contains no other subset sum.
Of the $11$ points that are maximal
in the $K$-order, $5$ are interior.  No vertex enumeration would list them.
\end{example}

\input{figures/zonotope}

\subsection{Exact Pareto dynamic programs}\label{sec:dp}

Lemma~\ref{lem:escape-cones} reduces exact optimization to computing, for
each cone, the subset sums that are maximal in its order.  A linear change of
coordinates turns each cone order into coordinatewise dominance, and Pareto
dynamic programs compute exactly the set of maximal vectors under
coordinatewise dominance.  Concretely, write $K_j=B_j\R_+^r$ with $B_j$
nonsingular.  Then $w-u\in K_j$ exactly when $B_j^{-1}u\le B_j^{-1}w$
coordinatewise.  Transforming the columns to $U_i^{(j)}=B_j^{-1}V_i$
therefore turns $\preceq_j$ into coordinatewise dominance.  For a finite set
$S\subset\R^r$, let $\Max(S)$ be its set of coordinatewise maximal vectors.
Fix a cone $K_j$; we omit $j$ from the names of the stored sets.  After $t$
items, $P_t$ stores the undominated partial sums, which we call labels, and
$P_{t,h}$ stores those that use exactly $h$ items.  Each recurrence merges
the candidates that skip the next item with those that take it, then removes
dominated points.  In symbols,
\begin{align}
 P_0&=\{0\}, &
 P_t&=\Max\bigl(P_{t-1}\cup(P_{t-1}+U_t^{(j)})\bigr),\label{eq:dp-binary}\\
 P_{0,0}&=\{0\}, &
 P_{t,h}&=\Max\bigl(P_{t-1,h}\cup(P_{t-1,h-1}+U_t^{(j)})\bigr),
 \label{eq:dp-cardinality}
\end{align}
with empty sets for undefined layers.  Coincident aggregates count as one
label.  Each retained label stores one witness string or a predecessor
pointer.  These are the standard recurrences for additive multiobjective
subset-sum and knapsack labels \citep{bazgan-et-al-2009}.  We state them only
to fix the layers used below.

\begin{proposition}[Exactness]\label{prop:dp-exact}
For every realization and either feasible family, evaluating $f$ on the
terminal witnesses of all $m$ cones returns a global maximizer.
\end{proposition}

\begin{proof}
If $u\le w$ coordinatewise, then $u+s\le w+s$ for every common continuation
$s$.  A dominated prefix label therefore stays dominated after the same future
choices, so pruning it loses no maximal terminal label.  By induction on $t$,
each recurrence retains exactly the maximal aggregates of its prefix family
and count layer.  By Lemma~\ref{lem:escape-cones}, the aggregate of every global
maximizer is maximal for at least one cone. Evaluating the retained witness for such an
aggregate gives the same objective value.  The argument uses no
assumption on the sign of the optimum.
\end{proof}

\begin{example}[The program at work]\label{ex:pareto-run}
Figure~\ref{fig:pareto-run} shows the recurrence \eqref{eq:dp-binary} run on
eight Gaussian columns in the aggregate plane, for
$f(z)=\lambda z_1^2-z_2^2+0.6z_1+0.8z_2$.  For display we use three cones
that are wider than those of Lemma~\ref{lem:three-cones}.  At $\lambda=1$ the
first cone spans the angles $17^\circ$ to $33^\circ$ from the positive
$z_1$-axis.  The second is its mirror image, and the third spans $10^\circ$ on
either side of the negative $z_1$-axis.  For other positive $\lambda$, we multiply the
angular offsets from the corresponding horizontal axis by
$\arctan(\sqrt\lambda)/(\pi/4)$.  The cones lie in the positive-curvature
wedge, and every nonzero gradient makes an acute angle with every nonzero
vector of one of them.

In the top row ($\lambda=1$), the first cone's frontier has sizes
$2,4,4,6,11,18,24,24$ after each item.  After eight items it holds $24$
labels, against $2^8=256$ subset sums.  At
$t=4$, for instance, the program prunes the label $(-1.60,-0.80)$.  The
aggregate of the empty selection, the origin, lies in the cone translated to
that label, so it dominates the label.  The three final frontiers contain $90$ distinct labels.  The best of them under $f$ is the
global maximizer, as Proposition~\ref{prop:dp-exact} promises, and brute
force over all $256$ subsets agrees.  The bottom row repeats the run with
$\lambda=10^{-6}$, the regime of Section~\ref{sec:shrinking}.  There the
program prunes almost nothing, and the three final frontiers together contain all $256$
subset sums.
\end{example}

\input{figures/filmstrip}

The dynamic program is standard.  Lemma~\ref{lem:escape-cones} is the part
specific to the quadratic problem.  It forces every maximizer onto one of the
frontiers that the program computes.  The sizes of those frontiers govern the
running time, and nothing in this section bounds them.  On
worst-case inputs they can be exponential in $n$.  Suppose every column lies
on one line of negative curvature, such as the negative axis of
$\operatorname{diag}(1,-1)$.  Then every nonzero difference of subset sums has
negative curvature, so no cone order compares two distinct subset sums.
Every frontier then contains all
distinct subset sums.  Section~\ref{sec:smoothing} bounds the expected size after
Gaussian smoothing.

\section{Full Gaussian smoothing in the real-RAM model}\label{sec:smoothing}

Section~\ref{sec:cones} reduced exact optimization to computing at most
$r+1$ Pareto frontiers.  It ended with instances in which every frontier
contains every subset sum.  This section shows that smoothing keeps the
frontiers small.  When every coordinate of every column receives Gaussian
noise, every frontier has polynomial expected size.

Figure~\ref{fig:shatter} shows the effect on one such instance, with eight
columns on the negative axis.  Before smoothing, every distinct subset sum
lies on the frontier.  Gaussian noise tilts the differences between sums,
some differences enter the cone of the figure, and the frontier shrinks.
Noise does not act monotonically, however.  Tiny noise first separates sums
that coincided, and the frontier grows before it shrinks.  In general, noise
can create as well as destroy individual dominance relations, so no simple
monotonicity argument bounds the frontiers.  The bound comes instead from a
published theorem on smoothed Pareto sets, which controls every fixed moment
of the frontier size.

We call the algorithm of Section~\ref{sec:cones} the \emph{cone method}.  It
runs the Pareto dynamic program \eqref{eq:dp-binary}, or
\eqref{eq:dp-cardinality}, once for each escape cone and evaluates $f$ on the
final frontiers.  \emph{Exhaustive filtering} implements its $\Max$ step by
comparing every pair of candidate labels.

\input{figures/shatter}

\begin{theorem}[One positive eigenvalue suffices in real arithmetic]\label{thm:main}
Fix $r$ and $H$ with $\lambda_{\max}(H)>0$, and work in the Gaussian factor
model \eqref{eq:smoothing-model}.  For every $\ell$ and $\kappa$, the cone
method with exhaustive filtering returns a global maximizer over
$\{0,1\}^n$, or over $\mathcal X_{n,k}$, on every realization.  Its running
time $T$, counted in unit-cost real arithmetic, satisfies
\[
 \E T\le\operatorname{poly}_{r,H}(n,A,1/\sigma).
\]
For rational $H$, this gives $\NCQUBO(H)\in\SmoothedPReal$.
\end{theorem}

For positive semidefinite $H$, exact optimization over $\{0,1\}^n$ is
already polynomial in the worst case, by vertex enumeration
(Proposition~\ref{prop:psd}).  The new case is indefinite $H$.  For
rational indefinite $H$, the theorem gives $\IQUBO(H)\in\SmoothedPReal$.

Exactness is Proposition~\ref{prop:dp-exact}, so only the running time needs
proof.  Exhaustive filtering costs the square of the number of candidates.
Each update draws its candidates from at most two predecessor frontiers, so
by $(a+b)^2\le2(a^2+b^2)$ its filtering cost is at most twice the sum of
their squared sizes.  The running time is therefore at most a constant
times $\sum(1+F)^2$, where $F$ ranges over the sizes of the frontiers
$P_t$, or $P_{t,h}$, of all cones.  There are polynomially many such
frontiers.  So it suffices to bound the second moment of each by a
polynomial, and we do so in two steps.  Section~\ref{sec:br} states the
published bound that we use.  Section~\ref{sec:split} explains why factor
noise does not satisfy its hypothesis directly, and how we repair the
mismatch.

\subsection{The imported frontier bound}\label{sec:br}

The probabilistic input is a published theorem on smoothed Pareto sets.  It
assumes that all scalar coefficients are mutually independent.  Throughout,
we number the theorems and lemmas of \citet{brunsch-roeglin-2015} as in
their full version, \href{https://arxiv.org/abs/1111.1546}{arXiv:1111.1546}.

\begin{theorem}[\citet{brunsch-roeglin-2015}, Theorem~4]\label{thm:br}
For an integer $K\ge1$, let $S\subseteq\{0,\ldots,K\}^n$ carry $d$ random
linear objectives and one deterministic injective objective $g:S\to\R$.
Assume that all scalar coefficients of the random objectives are mutually
independent, supported in $[-1,1]$, and have quasiconcave densities bounded
by $\phi$.  Let $N_g$ count the Pareto-optimal solutions for these $d+1$
objectives.  Then for fixed $d$ and every positive integer $s$,
\begin{equation}\label{eq:br-moment}
 \E N_g^s\le K^{(s+1)^2(d+1)^2}\,O\bigl((n^{2d}\phi^d)^s\bigr),
\end{equation}
with constants depending only on $d$ and $s$.
\end{theorem}

We need a bound on a slightly different count.  Let $F$ be the number of
distinct Pareto-optimal vectors for the $d$ random objectives alone.  Fix any
injective ranking $g$ of $S$, and represent each coincident random-objective
vector by its $g$-maximal solution.  A representative of a Pareto-optimal
random vector remains Pareto optimal after we append $g$.  Hence
$F\le N_g$ pointwise, and \eqref{eq:br-moment} bounds every fixed moment of
$F$.  We apply the bound with $K=1$, $d=r$, and $s=2$, because exhaustive
filtering is quadratic in frontier size.

\subsection{From factor noise to independent coefficients}\label{sec:split}

In the frontiers of Section~\ref{sec:cones}, the random objectives are the
coordinates of the transformed aggregates.  For the cone $K_j$, the
transformed columns are $U_i^{(j)}=B_j^{-1}V_i$, and the Gaussian part of
each has the covariance $\Sigma_j=\sigma^2B_j^{-1}B_j^{-\top}$, which is not
diagonal in general.  The coordinates of one transformed column are then
correlated, and Theorem~\ref{thm:br} does not apply.  The proof of Theorem~\ref{thm:main}
removes the correlation in three steps.  First, we split each column's noise
as
\begin{equation}\label{eq:covariance-split}
 N(0,\Sigma_j)=Z_i+R_i,
 \qquad Z_i\sim N(0,\delta_jI_r),
 \qquad R_i\sim N(0,\Sigma_j-\delta_jI_r),
\end{equation}
with $\delta_j=\frac12\lambda_{\min}(\Sigma_j)>0$.  We choose these components
independently across columns, with $Z_i$ independent of $R_i$ in each
column.  Conditional on the residuals $R_i$, the $nr$ scalar coordinates of
the $Z_i$ remain mutually independent.  Second, we truncate every
standardized coordinate at $C\sqrt n$, for a constant $C$ to be chosen.
The truncated conditional densities are quasiconcave and bounded, and a
common rescaling puts their supports in $[-1,1]$.  Theorem~\ref{thm:br}
therefore applies conditionally to every frontier that the program
computes.  Third, the truncation fails with probability $e^{-\Omega(n)}$,
and on that event the work is at most $O_r(n^2\,4^n)$.  Choosing $C$ large
makes the product bounded.  Appendix~\ref{app:smoothing-proofs} gives the
details, together with a bound on every fixed moment of the work.

The frontier moment bound is the imported probabilistic result.  Our
probabilistic contribution is the interface, covariance splitting and
truncation, that brings the Gaussian factor model within its hypotheses.
Appendix~\ref{app:uniform-box-proof} gives a second proof of
Theorem~\ref{thm:main}, through independent uniform boxes.

\subsection{Extensions of the real-RAM bound}

Three extensions hold with the same algorithm.  First, suppose
$V_i=a_i+Q_i+\sigma G_i$, with random offsets $Q_i$ independent of the
$G_i$ and $\E(1+\max_i\|Q_i\|)^p$ polynomially bounded for each fixed $p$.
Conditional on the offsets, Theorem~\ref{thm:main} applies with centers
$a_i+Q_i$, and averaging its polynomial bound over the offsets gives the
same conclusion.  Second, we can drop the Gaussian component altogether.  Suppose the columns are independent, each
supported in $[-B,B]^r$ with joint density at most $L$.  The coordinates of a
single column may depend on each other arbitrarily.  The expected running
time is still polynomial in $n$, $B$, and $L$
(Theorem~\ref{thm:block-runtime} in Appendix~\ref{app:blocks}).  Third, the
method handles bounded integer variables $0\le x_i\le U_i$.  The running
time is polynomial in $n$ and $U=\max_iU_i$, but not in $\log U$
(Remark~\ref{rem:pseudopoly}).

Theorem~\ref{thm:main} leaves two questions, and the next two sections take
them in turn.  Its noise model perturbs every coordinate of every column, so
Section~\ref{sec:directions} asks which coordinates the noise must reach.  Its
polynomial depends on $H$ through the apertures of the cones, so
Section~\ref{sec:shrinking} asks how small the positive eigenvalue can be.

\section{Directional noise in the two models}\label{sec:directions}

The noise model of Theorem~\ref{thm:main} perturbs every coordinate of every
column.  This
section asks how little randomness suffices and where it must enter.  We fix
a unit vector $e\in\R^r$ and perturb each column along $e$ only, so that
\begin{equation}\label{eq:one-direction-model}
 V_i=a_i+\sigma G_ie,
 \qquad G_i\stackrel{\mathrm{iid}}\sim N(0,1).
\end{equation}
Call $e$ a positive, flat, or negative direction according to the sign of
$e^\top He$.  The answer depends on this sign.  One positive direction
suffices, while flat and negative directions alone can fail.

Sections~\ref{sec:near-winners}--\ref{sec:flat-margin} work with continuous
Gaussian inputs and unit-cost real arithmetic. They prove the near-winner
bound and the algorithms for positive directions and flat directions with
a margin. Sections~\ref{sec:conventions}--\ref{sec:witness-lists} address
the finite-input conventions, conditional Turing hardness on rounded inputs,
and the limits of prescribed-witness reductions at rank two.
The following example holds the centers fixed and changes only the
direction of the noise.

\begin{example}[One center, two noise directions]\label{ex:same-center}
Let $H=\operatorname{diag}(1,-1)$, and take one anchor column with center
$(1,0)$ and $m$ item columns with center $0$.
\begin{enumerate}
\item With noise on the positive axis, the columns are $(c_0,0)$ and
$(c_i,0)$, with $c_0=1+\sigma G_0$ and $c_i=\sigma G_i$.  With $a$ the bit of
the anchor, the objective is $(c_0a+\sum_ic_ix_i)^2$.  The optimal selection is
whichever of the all-positive and all-negative selections has the larger absolute
subtotal. A linear scan finds it on every realization.
\item With noise on the negative axis and $\sigma=1$, the columns are
$(1,g_0)$ and $(0,g_i)$, and the objective is
$a^2-(g_0a+\sum_ig_ix_i)^2$.  Let $\rho$ be the smallest residual
$|g_0+\sum_ig_ix_i|$ over all $x$.  If $\rho<1$, every exact maximizer uses
the anchor and attains $\rho$, so exact maximizers solve a Gaussian
closest-subset-sum problem.  At $\rho=1$ the empty string ties with them, and
for $\rho>1$ it wins. The conditional Turing lower bound for rounded
inputs from this example is Theorem~\ref{thm:rank-two-negative}.
\end{enumerate}
\end{example}

The positive-axis case is easy, because the negative coordinate is
identically zero.  Theorem~\ref{thm:one-direction} shows that exact
maximization in expected polynomial time survives bounded deterministic
coordinates in every other direction.

\subsection{Counting near-winners}\label{sec:near-winners}

The algorithm of Section~\ref{sec:one-positive} groups strings into bins by
their rounded deterministic coordinates.  Within a bin the objective is
nearly a convex function of the noisy coordinate plus a linear term.  If it
were exactly such a function, a maximizer would also maximize a linear
score, with slope equal to the tangent slope at the maximizer.  The
algorithm does not know that slope, so it tries a grid of slopes.  At the
nearest grid slope, and after the small error from the bin width, a true
maximizer is guaranteed only to score within a small tolerance of the best.
The algorithm therefore keeps, for each slope and bin, a list of the strings
within that tolerance.  The total length of these lists bounds the main part
of its running time.

How many strings can fall within a tolerance of the best?  The tool is an
elementary bound.  Suppose each item carries an
independent Gaussian reward, and count the strings whose score is within
$\delta$ of the best.  We must fix the family of strings and the deterministic
part of the score before drawing the rewards.

\begin{lemma}[Near-winner count]\label{lem:near-winners}
Let $\mathcal S\subseteq\{0,1\}^m$ be nonempty and let
$b:\mathcal S\to\R$ be fixed.  Let $u_i=\mu_i+sZ_i$ with fixed $\mu_i$,
$s>0$, and independent standard normal $Z_i$.  For $\delta\ge0$ let
$N_\delta$ count the $x\in\mathcal S$ with
$b(x)+u^\top x\ge\max_{y\in\mathcal S}(b(y)+u^\top y)-\delta$.  Then
\[
 \E N_\delta\le\bigl[2\Phi(\delta/s)\bigr]^m
 \le\exp\!\Bigl(\sqrt{2/\pi}\,\frac{m\delta}s\Bigr),
\]
where $\Phi$ is the standard normal distribution function.  In particular
$\E N_\delta\le e^{\sqrt{2/\pi}}<2.23$ when $\delta/s\le1/m$.
\end{lemma}

The idea is to shift the rewards toward a near-winner.  A small shift makes
the near-winner the unique winner and changes the Gaussian density by a
controlled factor.  Figure~\ref{fig:near-winners} draws the argument for two
items.  The near-winner regions overlap, but shifting each toward its own
string makes them disjoint.  Disjointness bounds the expected count.

\begin{proof}
For $x\in\{0,1\}^m$ put $v_x=2x-\mathbf1$, so that
$v_x^\top(x-y)=d_H(x,y)$, the Hamming distance.  Suppose $x$ is within
$\delta$ of the best score at $u$.  At $w=u+\delta v_x$, its advantage over
every $y\ne x$ increases by $\delta d_H(x,y)\ge\delta$.  Hence $x$ is the unique
winner at $w$, except on the null event that some difference
$b(x)-b(y)+u^\top(x-y)$ equals $-\delta$ exactly.  Let $p$ be the density of
$u$.  Changing variables from $u$ to $w$ gives
\[
 \E N_\delta\le\sum_x\int\mathbf1\{x\text{ wins at }w\}\,p(w-\delta v_x)\,dw,
\]
and the Gaussian density ratio satisfies
\[
 \frac{p(w-\delta v_x)}{p(w)}
 =\exp\Bigl(\frac{\delta v_x^\top(w-\mu)}{s^2}-\frac{m\delta^2}{2s^2}\Bigr)
 \le\exp\Bigl(\frac{\delta\|w-\mu\|_1}{s^2}-\frac{m\delta^2}{2s^2}\Bigr).
\]
Winner events at a fixed $w$ are disjoint, so the sum of indicators is at
most one.  Integrating the last bound against $p$ and using independence
gives $\prod_i\E\exp(a|Z_i|-a^2/2)$ with $a=\delta/s$.  Since
$\E e^{a|Z|}=2e^{a^2/2}\Phi(a)$, the product equals $[2\Phi(a)]^m$.  The
second inequality uses $2\Phi(a)\le1+\sqrt{2/\pi}\,a\le e^{\sqrt{2/\pi}a}$
for $a\ge0$.
\end{proof}

\pgfplotsset{nwpanel/.style={panel, width=5.6cm, height=5.6cm,
  xmin=-1.7, xmax=1.9, ymin=-1.7, ymax=1.9,
  xtick={-1,0,1}, ytick={-1,0,1}, xlabel={$u_1$}, ylabel={$u_2$}}}
\begin{figure}[tbp]
\centering
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[nwpanel]
 \addplot[fill=qgray, fill opacity=0.22, draw=qgray, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-1.700000 -1.700000\\
0.050000 -1.700000\\
0.050000 0.250000\\
-1.700000 0.250000\\
-1.700000 -1.700000\\
};
 \addplot[fill=qcone, fill opacity=0.22, draw=qcone, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-0.650000 -1.700000\\
1.900000 -1.700000\\
1.900000 0.850000\\
0.300000 0.850000\\
-0.650000 -0.100000\\
-0.650000 -1.700000\\
};
 \addplot[fill=qaccent, fill opacity=0.22, draw=qaccent, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
0.650000 1.900000\\
-1.700000 1.900000\\
-1.700000 -0.450000\\
-0.300000 -0.450000\\
0.650000 0.500000\\
0.650000 1.900000\\
};
 \addplot[fill=qgreen, fill opacity=0.22, draw=qgreen, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
1.900000 0.150000\\
1.900000 1.900000\\
-0.050000 1.900000\\
-0.050000 0.150000\\
1.900000 0.150000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-1.700000 -1.700000\\
-0.300000 -1.700000\\
-0.300000 -0.100000\\
-1.700000 -0.100000\\
-1.700000 -1.700000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-0.300000 -1.700000\\
1.900000 -1.700000\\
1.900000 0.500000\\
0.300000 0.500000\\
-0.300000 -0.100000\\
-0.300000 -1.700000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
0.300000 1.900000\\
-1.700000 1.900000\\
-1.700000 -0.100000\\
-0.300000 -0.100000\\
0.300000 0.500000\\
0.300000 1.900000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
1.900000 0.500000\\
1.900000 1.900000\\
0.300000 1.900000\\
0.300000 0.500000\\
1.900000 0.500000\\
};
 \node[qgray!80!black, font=\small] at (axis cs:-1.05,-0.95) {$00$};
 \node[qcone!80!black, font=\small] at (axis cs:1.05,-0.75) {$10$};
 \node[qaccent!80!black, font=\small] at (axis cs:-0.75,1.05) {$01$};
 \node[qgreen!80!black, font=\small] at (axis cs:1.15,1.25) {$11$};
\end{axis}
\end{tikzpicture}
\caption{Near-winner regions overlap}
\label{fig:near-winners-a}
\end{subfigure}\hfill
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[nwpanel]
 \addplot[fill=qgray, fill opacity=0.22, draw=qgray, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-2.050000 -2.050000\\
-0.300000 -2.050000\\
-0.300000 -0.100000\\
-2.050000 -0.100000\\
-2.050000 -2.050000\\
};
 \addplot[fill=qcone, fill opacity=0.22, draw=qcone, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-0.300000 -2.050000\\
2.250000 -2.050000\\
2.250000 0.500000\\
0.650000 0.500000\\
-0.300000 -0.450000\\
-0.300000 -2.050000\\
};
 \addplot[fill=qaccent, fill opacity=0.22, draw=qaccent, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
0.300000 2.250000\\
-2.050000 2.250000\\
-2.050000 -0.100000\\
-0.650000 -0.100000\\
0.300000 0.850000\\
0.300000 2.250000\\
};
 \addplot[fill=qgreen, fill opacity=0.22, draw=qgreen, thick] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
2.250000 0.500000\\
2.250000 2.250000\\
0.300000 2.250000\\
0.300000 0.500000\\
2.250000 0.500000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-1.700000 -1.700000\\
-0.300000 -1.700000\\
-0.300000 -0.100000\\
-1.700000 -0.100000\\
-1.700000 -1.700000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
-0.300000 -1.700000\\
1.900000 -1.700000\\
1.900000 0.500000\\
0.300000 0.500000\\
-0.300000 -0.100000\\
-0.300000 -1.700000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
0.300000 1.900000\\
-1.700000 1.900000\\
-1.700000 -0.100000\\
-0.300000 -0.100000\\
0.300000 0.500000\\
0.300000 1.900000\\
};
 \addplot[black!70, thin] table[x=u1,y=u2,row sep=\\] {
u1 u2\\
1.900000 0.500000\\
1.900000 1.900000\\
0.300000 1.900000\\
0.300000 0.500000\\
1.900000 0.500000\\
};
 \node[qgray!80!black, font=\small] at (axis cs:-1.05,-0.95) {$00$};
 \node[qcone!80!black, font=\small] at (axis cs:1.05,-0.75) {$10$};
 \node[qaccent!80!black, font=\small] at (axis cs:-0.75,1.05) {$01$};
 \node[qgreen!80!black, font=\small] at (axis cs:1.15,1.25) {$11$};
\end{axis}
\end{tikzpicture}
\caption{Shifted by $\delta(2x-\mathbf1)$, they are disjoint}
\label{fig:near-winners-b}
\end{subfigure}
\caption{The proof of Lemma~\ref{lem:near-winners} for two items and four
strings, with deterministic scores $b(00)=0$, $b(10)=0.3$, $b(01)=0.1$,
$b(11)=-0.2$ and $\delta=0.35$.  A reward vector $u$ gives string $x$ the score $b(x)+u^\top x$.  Thin black lines bound the regions where each
string is the unique winner.  (a)~The near-winner region of $x$ is the set of $u$ at which
$x$ is within $\delta$ of the best score.  These regions overlap, since one
$u$ can make several strings nearly best.  (b)~Shifting the near-winner
region of $x$ by $\delta(2x-\mathbf1)$ moves it into the winner region of $x$,
with possible ties on its boundary.  The shift raises
the advantage of
$x$ over each other string $y$ by $\delta\,d_H(x,y)\ge\delta$.  The proof adds
up the Gaussian probabilities of the near-winner regions.  Because the
shifted regions are disjoint, the sum is at most one, up to the change of
density that the shift causes.}
\label{fig:near-winners}
\end{figure}

\subsection{Real-RAM optimization with one positive direction}\label{sec:one-positive}

We now apply the lemma when the noise lies along one positive direction.  To
simplify notation, we first take that direction to be an eigenvector of $H$.
Remark~\ref{rem:other-directions} removes this restriction.  Let $e$ be a
unit eigenvector of $H$ with eigenvalue $\lambda>0$.  Use orthonormal
coordinates $(y,w)\in\R\times\R^d$, with $d=r-1$ and first axis
$e$.  Then $H=\operatorname{diag}(\lambda,H_\perp)$, where $H_\perp$ is
symmetric with arbitrary signature.  Write the columns and objective as
\begin{equation}\label{eq:one-direction-objective}
 V_i=(\mu_i+\sigma G_i,\ w_i),
 \qquad
 F(x)=\lambda Y(x)^2+\omega Y(x)+W(x)^\top H_\perp W(x)+c^\top x+\kappa,
\end{equation}
where $Y(x)=\sum_i(\mu_i+\sigma G_i)x_i$ and $W(x)=\sum_iw_ix_i$, with
deterministic $\mu_i\in\R$ and $w_i\in[-1,1]^d$.  Here $\omega$ is the
coefficient of the affine term $\ell$ along $e$.  The affine term along the
transverse coordinates is deterministic, so we absorb it into the arbitrary
deterministic vector $c$.

\begin{theorem}[One noisy positive direction in real arithmetic]\label{thm:one-direction}
Fix $d$, and suppose bounds $M\ge\max_i|\mu_i|$ and
$\Lambda\ge\|H_\perp\|_{\mathrm{op}}$ are given.  There is an algorithm that
returns a maximizer of $F$ on every realization.  Its expected unit-cost
real-arithmetic running time is polynomial in $n$, $1+M/\sigma$, and
$1+\Lambda/(\lambda\sigma^2)$, uniformly in $\omega$, $c$, and $\kappa$.
\end{theorem}

We can now name the pieces of Section~\ref{sec:near-winners}.  A bin is a
set of strings with the same rounding of $W(x)$, so the transverse quadratic
is nearly constant on it.  Up to that small error and an additive constant,
$F$ on a bin is the convex function $\lambda Y^2+\omega Y$ of the noisy sum
plus the linear term $c^\top x$.  A maximizer $x^\star$ of this idealized
objective also maximizes the linear score $c^\top x+tY(x)$ at the tangent
slope $t=2\lambda Y(x^\star)+\omega$.  Figure~\ref{fig:bin-slope} shows this
slope and the tolerance band.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=2.8cm,y=1.55cm,font=\small,>={Stealth[length=2.2mm]}]
 \begin{scope}
  \clip (-1.7,-0.9) rectangle (3.1,2.75);
  \fill[qcone,opacity=.14]
    (0.45,{1.795+0.9*0.95}) -- (3.1,{1.795-0.9*1.7})
    -- (3.1,{1.795-0.9*1.7-0.3}) -- (0.45,{1.795+0.9*0.95-0.3}) -- cycle;
  \draw[qgray,dashed,thick,domain=-1.6:2.75,samples=80]
    plot ({\x},{2.2-0.5*(\x-0.5)*(\x-0.5)});
  \draw[qcone,thick] (0.45,{1.795+0.9*0.95}) -- (3.1,{1.795-0.9*1.7});
 \end{scope}
 \draw[->,qgray] (-1.7,-0.9) -- (3.25,-0.9) node[below left] {$Y(x)$};
 \draw[->,qgray] (-1.7,-0.9) -- (-1.7,2.9) node[left] {$c^\top x$};
 \foreach \p in {(-1.2,0.3),(-1.2,-0.4),(-0.6,1.1),(-0.6,0.2),(-0.1,1.5),
   (-0.1,0.6),(-0.1,-0.5),(0.4,1.7),(0.4,0.9),(0.9,1.55),(0.9,0.1),
   (1.2,0.8),(1.7,1.05),(1.7,-0.3),(2.2,0.4),(2.6,-0.5)}
   \fill[qgray!80] \p circle[radius=1.6pt];
 \fill[qcone] (1.2,1.9) circle[radius=2pt];
 \fill[qaccent] (1.4,1.795) circle[radius=2.6pt];
 \node[qaccent!85!black,right] at (1.45,1.92) {$x^\star$};
 \node[qgray,anchor=south] (lvl) at (-1.15,2.3) {$F=F(x^\star)$};
 \draw[qgray,thin] (lvl.south) -- (-0.8,1.4);
 \node[qcone,anchor=south west] at (1.9,1.62) {$c^\top x+tY(x)=\text{const}$};
 \draw[decorate,decoration={brace,amplitude=3pt,mirror},qcone]
   (3.14,{1.795-0.9*1.7-0.3}) -- (3.14,{1.795-0.9*1.7})
   node[midway,right=4pt] {$\eta$};
\end{tikzpicture}
\caption{One bin of the algorithm of Theorem~\ref{thm:one-direction}.  Each dot
is a string in the bin, plotted at $(Y(x),c^\top x)$.  Up to a small
transverse error, $F=\lambda Y^2+\omega Y+c^\top x$ plus a constant.  In the schematic
with a constant transverse term, the level set through a
bin maximizer $x^\star$ is a downward parabola (dashed), and every string
lies on or below it.
The tangent line at $x^\star$ has slope $-t$ with $t=2\lambda Y(x^\star)+\omega$,
and every string lies on or below this line too, so $x^\star$ maximizes the
linear score $c^\top x+tY(x)$.  The algorithm does not know $t$, so it tries a
grid of slopes.  With the transverse error restored, $x^\star$ is within $\eta$
of the best linear score at the grid slope nearest $t$.  For each slope the
algorithm therefore keeps the strings in a band of
width $\eta$ below the best line (shaded).  Lemma~\ref{lem:near-winners}
bounds the expected number of strings in the band.}
\label{fig:bin-slope}
\end{figure}

Appendix~\ref{app:one-direction} gives the proof.  Put $\delta=\sigma/n$.
The bins are fine enough that the transverse quadratic varies by at most
$\lambda\delta^2/4$ within a bin.  The slopes form a grid of spacing
$\lambda\delta$, with slopes near zero replaced by $\pm\lambda\delta/2$, so
every slope used has absolute value at least $\lambda\delta/2$.  For each
slope, a dynamic program over item prefixes keeps, in each bin, the prefixes
whose linear score is within $\eta=\lambda\delta^2/2$ of the best.  Because
the slope is at least $\lambda\delta/2$ in absolute value, this tolerance is
at most $1/n$ times the standard deviation of the score's item coefficients.
Lemma~\ref{lem:near-winners}, with tolerance $\eta$ in place of $\delta$,
therefore bounds every expected list size by $e^{\sqrt{2/\pi}}<2.23$.  The same proof covers singular Gaussian noise with
a component along $e$ (Remark~\ref{rem:other-directions}).

\subsection{Real-RAM optimization with a flat direction and a margin}\label{sec:flat-margin}

The same algorithm works along a flat direction, as long as the multiplier of the
noise stays away from zero on every string.  Suppose $e^\top He=0$.  In orthonormal coordinates
with first axis $e$, write
$H=\bigl(\begin{smallmatrix}0&b^\top\\b&H_\perp\end{smallmatrix}\bigr)$ and
$\ell=(\omega,\ell_\perp)$.  The objective becomes
\[
 F(x)=\alpha(W(x))\,Y(x)+W(x)^\top H_\perp W(x)+c^\top x+\kappa,
 \qquad \alpha(w)=\omega+2b^\top w,
\]
with $Y$ and $W$ as in \eqref{eq:one-direction-objective}.  The noise reaches
the objective only through the multiplier $\alpha$, which may depend on the
string.  If $He=0$ then $b=0$, and if also $\omega=0$ the noise is
invisible.

\begin{theorem}[Flat direction with a multiplier margin in real arithmetic]
\label{thm:flat-margin}
Fix $d$ and use the normalization $0<\sigma\le1$ of
\eqref{eq:smoothing-model}. Suppose a supplied $\gamma>0$ satisfies $|\alpha(W(x))|\ge\gamma$
for every $x$, and bounds $M\ge\max_i|\mu_i|$ and
$\Lambda\ge\|H_\perp\|_{\mathrm{op}}$ are given.  There is an algorithm that is
exact on every realization.  Its expected unit-cost real-arithmetic running time is
polynomial in $n$, $1+M/\sigma$, $1+\|b\|$, $1+\Lambda$, and
$1/(\gamma\sigma)$.
\end{theorem}

The proof reuses the bins and prefix lists of
Theorem~\ref{thm:one-direction}.  On a fine enough bin the multiplier is
nearly constant, and the margin keeps it away from zero.  The algorithm then
uses the bin's multiplier as the slope, and Lemma~\ref{lem:near-winners}
again bounds the lists (Appendix~\ref{app:flat}).

A margin is not necessary.  For example, fix a deterministic linear subtotal
$U(x)$ and maximize $U(x)Y(x)$.  The noisy axis is flat, and the multiplier
$U$ may vanish on many strings, yet the problem is easy.  The empty string
scores zero, so the optimum is never negative, and if it is zero the empty
string attains it.  A positive optimum has both factors positive or both
negative, and increasing the magnitude of either factor while holding the
other fixed strictly improves it.  A maximizer therefore lies on the Pareto
frontier of $(U,Y)$ or of $(-U,-Y)$.  The dynamic program of
Section~\ref{sec:cones} computes these frontiers over item prefixes, and the
first-moment bound of \citet{brunsch-roeglin-2015} bounds the expected size
of each prefix frontier.

The margin is one way to make the noise reach every competing string.
Without it, the noise can miss the choices that encode a hard problem.
Section~\ref{sec:obstructions} makes this precise for flat and negative
directions, after Section~\ref{sec:conventions} fixes the conventions and
assumptions that hardness needs.

\subsection{Rounded input conventions and hardness assumptions}\label{sec:conventions}

The algorithms above count exact real-arithmetic operations.  For the
hardness results we count Turing-machine steps on rounded inputs.
Section~\ref{sec:model} rounds every coordinate of every column.  The
hardness constructions of this section instead round each unit Gaussian to
a stated number of fractional bits before it enters a column.  To turn a
hypothesized exact solver into a search algorithm, a reduction must say how
it obtains its inputs and how long it runs each solver call.  We fix these
conventions first and then state the two hardness assumptions.
Section~\ref{sec:concave} uses the same finite-input conventions and the lattice assumption.

\paragraph{Conventions for reductions.}
There are two, the sampler convention and the clock convention.  The
sampler convention says how a reduction obtains its inputs.  An algorithm
can sample rounded normal variables exactly in expected polynomial time, or
a polynomial-time sampler can produce a law within negligible total
variation of the rounded normal law. The convention includes law transfer.
For a Turing call we compare distributions on the same rounded encoding.
Closeness in total variation of two real laws implies closeness after rounding.
It also includes finite-input access, which concerns search reductions, where
the input is already drawn.  The reduction then has polynomial-time access
to the rounded coordinates of that same instance at any requested polynomial
precision, with negligible failure probability, and it tests its output
against the original coordinates.  The clock convention says how long the
reduction runs each solver call.  It caps each call at a polynomial multiple
of a polynomial upper bound on the solver's expected running time
(Lemma~\ref{lem:las-vegas-rp} in Appendix~\ref{app:rp}).

\paragraph{Hardness assumptions.}
The hardness results assume one of two hypotheses.  The first is
$\mathrm{NP}\ne\mathrm{RP}$.  The second is the subexponential lattice
assumption of Vafa and Vaikuntanathan.

\begin{assumption}[Lattice hardness]\label{ass:vv}
Assumption~2 of \citet{vafa-vaikuntanathan-2025} holds.
\end{assumption}

We use one consequence of this assumption.  Informally, finding a signed
subset of $N$ Gaussians whose sum nearly cancels is hard.  The required
precision is far finer than the typical size $\sqrt N$ of such a sum, but far
coarser than the best cancellation that exists.  Formally, the consequence
comes from Corollary~3 of \citet{vafa-vaikuntanathan-2025}.  We use it in the
ternary form that their Section~3.2 states and their Section~4 extends to
number partitioning.  For every fixed $\delta>0$, no polynomial-time
algorithm, given $g\sim N(0,I_N)$, outputs with nonnegligible probability a
nonzero $y\in\{-1,0,1\}^N$ satisfying
\begin{equation}\label{eq:vv-threshold}
 |g^\top y|\le2^{-(\log_2N)^{3+\delta}}\sqrt N.
\end{equation}
Their reduction supplies an input law negligibly close to $N(0,I_N)$.  The
sampler convention above therefore lets us apply \eqref{eq:vv-threshold} to
rounded inputs.  We use the consequence as a black box and prove no new
lattice result.

\subsection{Conditional rounded hardness for flat and negative noise}\label{sec:obstructions}

This subsection gives three obstructions.  The first two,
Propositions~\ref{prop:flat-switch} and~\ref{prop:negative-padding}, use
$\mathrm{NP}\ne\mathrm{RP}$ under the preceding conventions.  They embed an arbitrary
Subset Sum instance with
an anchor bit.  On a yes-instance, each construction gives an event of
inverse-polynomial probability on which every maximizing string decodes to a
witness.  Under the clock convention, an exact algorithm with polynomial
expected running time therefore finds a witness with inverse-polynomial
probability, and checking the witness takes polynomial time
(Lemma~\ref{lem:las-vegas-rp}).
These constructions round each unit Gaussian to $2N+10$ fractional bits,
where $N$ is the total item count.  The third obstruction,
Theorem~\ref{thm:rank-two-negative}, works at rank two and uses the lattice
assumption.  We begin with a flat direction.

\begin{proposition}[A flat direction that misses the hard choices]
\label{prop:flat-switch}
There are a fixed full-rank indefinite form $H$ on $\R^4$ and a unit vector
$e$ such that $e^\top He=0$ and $He\ne0$, with the following property.  Put one
independent unit Gaussian per item along $e$, and let all other column
coordinates be deterministic and bounded by one.  An always-exact algorithm
with expected polynomial running time on inputs rounded to $2N+10$
fractional bits then
implies $\mathrm{NP}=\mathrm{RP}$.  The conclusion persists after adding a
small nonzero affine term along $e$ that makes the multiplier nonzero on
every string.
\end{proposition}

The construction adds a switch bit $h$ to a Subset Sum core.  The noise
enters only through a term $hS/J$.  Here $S$ is the sum of the selected
Gaussians, and $J$ is a large power of two.  In the basic construction the noise enters
only when the switch is on.  Switching on costs a constant in the deterministic part,
so on an event of probability at least $3/4$ every maximizer switches off.  The remaining score is the
noiseless Subset Sum objective.  The proof is in
Appendix~\ref{app:flat}.

Negative directions fail for a different reason.  Padding bits can cancel the
noise in a negative coordinate, so the noise cannot mask a deterministic hard
coordinate.

\begin{proposition}[Negative noise with padding]\label{prop:negative-padding}
Let $H=\operatorname{diag}(1,-1,-1)$.  Put one independent unit Gaussian per
item on the third axis only, and let the other coordinates be deterministic
and bounded by one.  An always-exact algorithm with expected polynomial
running time on inputs rounded to $2N+10$ fractional bits implies
$\mathrm{NP}=\mathrm{RP}$.
\end{proposition}

The construction adds about $\log_2D$ padding bits that carry noise but no
deterministic coordinates.  Here $D$ is a power of two that scales the
Subset Sum core, of order the sum of its integers.  The objective subtracts the square of the total selected noise.  Every
non-witness scores at most $1-D^{-2}$ for every draw.  A witness beats this
ceiling when some setting of the padding bits nearly cancels its noise.  A
second-moment count shows that such a setting exists with probability at
least $1/(\pi eN)$.  The proof is in Appendix~\ref{app:negative}.

At rank two the padding argument has no room for a deterministic hard
coordinate.  Merging the residual and the noisy sum into one square lets the
noise cancel a wrong residual as easily as a correct one.  The homogeneous
signature-$(1,1)$ problem nevertheless contains an average-case search problem
that the lattice assumption makes hard.

\begin{theorem}[Conditional rounded hardness with rank-two negative-axis noise]
\label{thm:rank-two-negative}
Let $N=m+1$.  Draw $g_0,\ldots,g_m$ independently from $N(0,1)$, and round
each to $p=2N+10$ fractional bits to obtain $\hat g$.  Maximize over
$(a,x)\in\{0,1\}^N$
\[
 F_{\hat g}(a,x)=a^2-\Bigl(\hat g_0a+\sum_{i=1}^m\hat g_ix_i\Bigr)^2.
\]
The aggregate form is $\operatorname{diag}(1,-1)$, and the deterministic
centers are $(1,0)$ for the anchor and $0$ for the items.  For $m\ge1$ the induced QUBO has one positive and one
negative eigenvalue whenever at least one of $\hat g_1,\ldots,\hat g_m$ is
nonzero.  Under Assumption~\ref{ass:vv} and the sampler
convention, no always-exact Turing algorithm returning a maximizing string
has expected running time polynomial in $N$ on this distribution.
The hardness also holds conditional on the induced QUBO having rank two.
\end{theorem}

The point of the theorem is that the instance has positive curvature, from
the anchor term $a^2$, but no noise along it.

The two factor rows are linearly independent precisely when some non-anchor coefficient
is nonzero.  Before rounding this holds almost surely.  After rounding, the
probability that all $m$ coefficients vanish is
$\Prb\{|G|<2^{-p-1}\}^{m}$ for $G\sim N(0,1)$.

Let $\hat\rho$ be the smallest residual $|\hat g_0+\sum_i\hat g_ix_i|$ over
all $x$.  Whenever $\hat\rho<1$, every maximizer selects the anchor and
attains $\hat\rho$, as in Example~\ref{ex:same-center}.  A second-moment
count shows that the unrounded minimum is at most $2^{-m}$ with probability
at least $1/(16N)$, and rounding moves every residual by at most
$N2^{-p-1}$.  An exact algorithm with polynomial expected running time would
therefore find, with inverse-polynomial probability, a nonzero binary vector
below the threshold \eqref{eq:vv-threshold}, which Assumption~\ref{ass:vv}
forbids.  The proof is in Appendix~\ref{app:negative}.

The same conclusion holds if the deterministic center must itself have rank
two.  Add a dummy bit $b$ with an independent Gaussian coefficient $g_b$.
Replace the positive subtotal $a$ by $a-b/2$, and add $(1+g_b)b$ to the
negative subtotal $g_0a+\sum_ig_ix_i$.  At precision $2N+10$, with $N$ now
counting the dummy bit, every string with $b=1$ has score at most $1/4$.  On
the small-residual event a string with $b=0$ scores strictly above $1/4$, so
every maximizer switches the dummy off.  The two rows of the deterministic
center are linearly independent.  After rounding, any nonzero coefficient
$\hat g_i$ with $1\le i\le m$ still certifies that the induced QUBO has rank
two.  As in the theorem, the time cap applies whether the expected running
time is bounded on the full distribution or conditional on rank two.

\subsection{Rank two and prescribed witnesses}\label{sec:witness-lists}

Can the rank-three reduction be repeated at rank two?
Proposition~\ref{prop:negative-padding} encodes an arbitrary Subset Sum
instance and reads its witness from designated bits of a maximizing string.
For the bounded rank-two model below, we can use the deterministic data to
list every designated word, meaning an assignment of the designated bits,
that occurs in a maximizer with sufficiently
large probability. The corollary uses this list to rule out a reduction of
the same prescribed-witness form unless $\mathrm{NP}=\mathrm{RP}$.

\begin{theorem}[Polynomial witness lists at rank two]
\label{thm:witness-list}
Let $N$ be the number of items, $n\le N$ of them designated, and write a
string as $w=(x,z)$ with designated bits $x$.  Consider
\[
 F(w)=(u^\top w)^2-(s^\top w)^2,
 \qquad s_i=\mu_i+G_i,
 \qquad G_i\stackrel{\mathrm{iid}}\sim N(0,1),
 \qquad |\mu_i|\le1,
\]
with $u$ and $\mu$ fixed before the draws.  Each Gaussian may optionally be
rounded to $2N+10$ fractional bits.  Given $u$, $\mu$, the designated indices,
and $0<\eta\le1$, one can deterministically list a set of words containing
every $x$ for which
$\Prb\{\text{some global maximizer has designated bits }x\}\ge\eta$.  The
listing takes time polynomial in $N$, $1/\eta$, and the data length.
\end{theorem}

The proof is in Appendix~\ref{app:witness}.  It counts the improving rearrangements
of a word, the permutations that can only increase its signed positive
subtotal.  The probability that some maximizer has these designated bits is
at most a negative power of that count.  The list uses no
optimization oracle and no noise realization.

\begin{corollary}\label{cor:no-witness-reduction}
Suppose a polynomial-time randomized construction maps Subset Sum instances
to the distribution of Theorem~\ref{thm:witness-list}.  Suppose further that,
for every yes-instance with a unique witness, some global maximizer's
designated bits equal that witness with probability at least an inverse
polynomial.  Then $\mathrm{NP}=\mathrm{RP}$.
\end{corollary}

\begin{proof}
List the candidate words of Theorem~\ref{thm:witness-list}, and check each
against the instance.  The procedure needs no rank-two solver.  For randomized
constructions, let $\eta$ be the inverse-polynomial success bound of the
hypothesis.  A set of coin outcomes of probability at least $\eta/2$ has
conditional success at least $\eta/2$.  The isolating lemma of
\citet{mulmuley-vazirani-vazirani-1987} reduces general Subset Sum to the
unique-witness case.  With independent uniform integer weights $r_i\in\{1,\ldots,2n\}$, the
minimum of $r^\top x$ over solutions is unique with probability at least
$1/2$.  For a Subset Sum instance with integers $u_1,\ldots,u_n$ and target
$T$, the weights $Mu_i+r_i$ with targets $MT+j$, for $M=2n^2+1$ and $0\le j<M$, then
isolate it.
\end{proof}

The corollary does not exclude every reduction.  A reduction could spread its
success over superpolynomially many unlikely encodings, decode a property of
the optimal value, or call the solver adaptively.  Whether bounded rank-two
instances with noise only on the negative axis encode arbitrary Subset Sum
remains open.

This answers the first question left by Theorem~\ref{thm:main}.  One
positive direction is enough.  Along a flat direction a multiplier margin suffices, but without one the
noise can miss the hard choices.  Negative directions alone can fail.  Section~\ref{sec:shrinking} takes up the second question, how small the
positive eigenvalue can be.

\section{Continuous frontiers and real-RAM runtime}\label{sec:shrinking}

We return to the second question left by Theorem~\ref{thm:main}.  Its
polynomial depends on $H$, so we now let the positive eigenvalue depend on $n$
and track the cone method quantitatively.  The model case is
\[
 H_\lambda=\operatorname{diag}(\lambda,-1),
 \qquad \lambda>0,
 \qquad s_\lambda=\min\{1,\sqrt\lambda\}.
\]
Its inertia is constant.  Its positive region $\{v:\lambda v_1^2>v_2^2\}$,
however, is a double wedge of half-angle $\arctan\sqrt\lambda$, which closes
as $\lambda\to0$.  For $\lambda\le1$ this half-angle lies between
$\frac\pi4s_\lambda$ and $s_\lambda$, so $s_\lambda$ measures the aperture.
The question is how this aperture compares with the resolution of the $2^n$
subset sums.

We first show that the cone method stays expected-polynomial while $\lambda$
is inverse-polynomial and $A/\sigma$ is polynomially bounded
(Section~\ref{sec:poly-res}).  We then take centered Gaussian columns and ask
how fast the frontier of one planar cone grows as $\lambda$ shrinks.  An exact
probability representation and upper and lower bounds that agree to
exponential order give its growth rate, which we call the frontier entropy,
and a formula for that rate, which we call the entropy law
(Sections~\ref{sec:one-cone} and~\ref{sec:entropy}).  At still smaller
$\lambda$, every subset sum is maximal with high probability.  We extend the
entropy law to every fixed inertia (Section~\ref{sec:fixed-inertia}) and turn
it into running times for two filters (Section~\ref{sec:runtime}).  All of
these results concern the cone method alone.  Section~\ref{sec:does-not-say}
says what they leave open, and Section~\ref{sec:concave} turns to every exact
algorithm.

\subsection{Quantitative cones and polynomial resolution}\label{sec:poly-res}

The cones of Section~\ref{sec:cones} depend on $H$ through a positive basis
chosen by a continuity argument.  For $H_\lambda$ we choose the cones
explicitly, so that we can track their dependence on $\lambda$.  Three cones
suffice.  Two are thin cones around the directions $(1,\pm\sqrt\lambda/4)$
when $\lambda\le1$, and the third is a thin cone around $(-1,0)$.  For $0<\lambda\le1$ put
$s=\sqrt\lambda$ and $\varrho=s/4$, and define
\begin{gather*}
 B_1=\begin{pmatrix}1&1\\\varrho-\frac s{100}&\varrho+\frac s{100}\end{pmatrix},\qquad
 B_2=\begin{pmatrix}1&1\\-\varrho-\frac s{100}&-\varrho+\frac s{100}\end{pmatrix},\\
 B_3=\begin{pmatrix}-1&-1\\-\frac s{100}&\frac s{100}\end{pmatrix},
 \qquad K_j=B_j\R_+^2.
\end{gather*}
For $\lambda>1$ use the matrices constructed at $\lambda=1$.  We write
$\theta_j$ for the angular width of $K_j$.

\begin{lemma}[Three quantitative cones]\label{lem:three-cones}
For every $\lambda>0$, the cones $K_1,K_2,K_3$ have the following four
properties.
\begin{enumerate}
\item Every nonzero $v\in K_j$ has $v^\top H_\lambda v>0$.
\item For every nonzero linear functional $g$, some $K_j$ has $g^\top v>0$
for all nonzero $v\in K_j$.
\item Uniformly in $j$, in the Euclidean operator norm, $\|B_j\|\le2$,
$|\det B_j|=s_\lambda/50$, and $\|B_j^{-1}\|\le100/s_\lambda$.
\item The angular widths satisfy $s_\lambda/100\le\theta_j\le s_\lambda/50$.
\end{enumerate}
\end{lemma}

The proof checks the explicit matrices
(Appendix~\ref{app:shrinking-proofs}).  Against every unit functional, one of
the three central directions $(1,\pm\varrho)$ and $(-1,0)$ has margin at
least $s_\lambda/16$.  Each cone is thin enough to stay inside the positive
region and to keep the functional positive on all of its nonzero vectors.

The number of cones stays three.  As $\lambda$ decreases to zero, the determinants and
apertures are of order $\sqrt\lambda$, and the inverse matrices $B_j^{-1}$ have norm of
order $1/\sqrt\lambda$.  The positive direction does not disappear
algebraically.  Its numerical resolution deteriorates.

\begin{theorem}[Polynomial resolution in real arithmetic]\label{thm:poly-resolution}
Work in the Gaussian factor model with $H=H_\lambda$, and use the cones of
Lemma~\ref{lem:three-cones}.  There is a universal constant $C$ such that the
cone method has expected real-arithmetic running time
\[
 \E T\le Cn^{10}\Bigl(\frac{1+A/\sigma+\sqrt n}{s_\lambda}\Bigr)^4+C,
\]
for unrestricted and exact-cardinality optimization.  In particular,
suppose $\lambda_n\ge n^{-C_0}$ and $A/\sigma\le n^{C_1}$.  The expected
running time is then polynomial in $n$, uniformly along the sequence
$H_{\lambda_n}$.
\end{theorem}

The proof repeats that of Theorem~\ref{thm:main} with explicit constants
(Appendix~\ref{app:shrinking-proofs}).  The coordinate changes have norm
$O(1/s_\lambda)$, which enters the density bound $\phi$ of
Theorem~\ref{thm:br}.  In dimension $d=2$, Theorem~\ref{thm:br} bounds the
second moment of each frontier by $O(n^8\phi^4)$, which gives the fourth
power.  For rational $\lambda$ supplied in binary,
Proposition~\ref{prop:rounded} gives a uniform bit bound on rounded columns,
polynomial also in $1/s_\lambda$.  Section~\ref{sec:phase} uses it to compare
two complexity regimes at a common precision.

\subsection{The frontier of one cone}\label{sec:one-cone}

Theorem~\ref{thm:poly-resolution} is only an upper bound.  To see whether the
cone method slows down as $\lambda$ shrinks, we study the expected size of one
frontier for centered Gaussian columns.  We give three facts about it.  The first
is an exact formula, the second an upper bound, and the third a count of the
points that a linear functional can select.

Until the end of Section~\ref{sec:entropy}, the columns are centered and
planar.  That is, $G_1,\ldots,G_n$ are independent $N(0,I_2)$ vectors, and
$Z(x)=\sum_ix_iG_i$.  For a closed pointed cone $K$, say that $y$ dominates
$x$ if $Z(y)-Z(x)\in K\setminus\{0\}$.  Call $x$ \emph{$K$-maximal}, or
simply maximal, if no $y$ dominates it, and let $N_K$ be the number of
$K$-maximal $x\in\{0,1\}^n$.  Subset sums are distinct almost
surely.  The final frontier of the cone method for the cone $K$ therefore has
exactly $N_K$ elements.  So $N_K$ is a lower bound on the work of any
implementation that materializes that frontier.

\begin{proposition}[Avoidance representation]\label{prop:avoidance}
For every cone $K$,
\[
 \E N_K=2^n\,\Prb\Bigl\{\sum_{i\in I}G_i\notin K
 \text{ for every nonempty }I\subseteq[n]\Bigr\}.
\]
If $K$ has angular width $\theta$, then
$\E N_K\ge\bigl[2^n-(4^n-2^n)\theta/(2\pi)\bigr]_+$.
\end{proposition}

\begin{proof}
For fixed $x$, put $U_i=(1-2x_i)G_i$.  These are again independent standard
Gaussian vectors.  Moves from $x$ to other strings are exactly the nonempty
subset sums of the $U_i$.  So $x$ is maximal exactly when none of these sums
lies in $K$.  The probability of this event does not depend on $x$, and
summing it over the $2^n$ strings gives the formula.  For the lower
estimate, let $D_K$ count ordered distinct pairs with $Z(y)-Z(x)\in K$.  Each
difference is an isotropic nondegenerate Gaussian vector, so
$\E D_K=(4^n-2^n)\theta/(2\pi)$.  Every nonmaximal string contributes at least
one pair, so $N_K\ge2^n-D_K$.
\end{proof}

Figure~\ref{fig:one-label} shows, for one string and nine Gaussian columns,
the event whose probability the proposition computes.  At $\lambda=1$, the
cone contains $140$ of the string's $511$ moves, so the string is dominated.
At $\lambda=10^{-2}$ only $4$ moves lie in the cone, and the string is still
dominated.  At $\lambda=10^{-4}$ none do, so the string is maximal.  The cone catches
fewer moves because its aperture shrinks like $\sqrt\lambda$, while the moves
themselves do not change.

\input{figures/one-label}

\begin{proposition}[Upper bound]\label{prop:upper}
For $n\ge1$ and $0<\theta\le\theta_0<\pi$, the frontier size satisfies
$\E N_K\le C\min\{2^n,n^2/\theta\}$, with $C$
depending only on $\theta_0$.
\end{proposition}

This estimate also follows from the bicriteria theorem of
\citet{beier-et-al-2023}.  Appendix~\ref{app:shrinking-proofs} gives a direct
proof by a record argument.  Conditioning on one coordinate of every column
fixes an order in which to inspect the subsets.  In that order, a maximal
subset must set a new record low of a fixed linear combination of its two
coordinates, and the proof bounds the expected number of such records.

The exponential growth established below comes from maximal strings that no
linear functional selects.  Call a $K$-maximal string $x$ \emph{supported}
if, for some $w$ in the interior of the dual cone
$K^*=\{w:w^\top v\ge0\text{ for all }v\in K\}$, it is the unique maximizer of
$w^\top Z(\cdot)$ over $\{0,1\}^n$.  Let $N_K^{\mathrm{supp}}$ be the number
of supported strings.

\begin{proposition}[Supported frontier]\label{prop:supported}
For a fixed planar cone of width $\theta\in(0,\pi)$,
$\E N_K^{\mathrm{supp}}=1+n(1-\theta/\pi)$.
\end{proposition}

\begin{proof}
For $w$ in the interior of $K^*$ off the lines $\{w:w^\top G_i=0\}$, the unique
maximizing string satisfies $x_i=\mathbf1\{w^\top G_i>0\}$.  It is $K$-maximal because
$w^\top v>0$ for
every nonzero $v\in K$.  The unit vectors of the dual cone form an arc of
angular width $\pi-\theta$.  As $w$ sweeps the arc, the maximizer changes
exactly when $w$ crosses a line $\{w:w^\top G_i=0\}$.  Each such line has
uniformly distributed orientation, so it meets the open arc with probability
$(\pi-\theta)/\pi$.
Almost surely no two crossings coincide.  Each crossing produces a new
supported point, and linearity of expectation gives the formula.
\end{proof}

\subsection{The transverse net and the entropy law}\label{sec:entropy}

The matching lower bound on $\E N_K$ uses the geometry of the maximal strings.
Rotating the plane does not change the law of the columns, so we may rotate a
cone of width $\theta<\pi$ into the canonical form
$K_\eta=\{(-t,u):t\ge0,|u|\le\eta t\}$, with $\eta=\tan(\theta/2)$.  Write
$G_i=(\xi_i,\zeta_i)$, $\xi_x=\sum_ix_i\xi_i$, and $\zeta_x=\sum_ix_i\zeta_i$.
We call $\xi_x$ the axial coordinate of $x$ and $\zeta_x$ its transverse
coordinate.  Then $y$ dominates $x$ exactly when $Z(y)\ne Z(x)$,
$\xi_y\le\xi_x$, and $|\zeta_y-\zeta_x|\le\eta(\xi_x-\xi_y)$.  In words, a
string can dominate $x$ only if its axial coordinate is smaller and its
transverse coordinate lies within $\eta$ times the axial gap of $\zeta_x$.

\begin{lemma}[Transverse net]\label{lem:net}
Every $x$ is either maximal or dominated by a maximal $m$, and in both cases
$|\zeta_m-\zeta_x|\le\eta\sum_i|\xi_i|$.  Thus the transverse coordinates of
the maximal strings form an $\eta\sum_i|\xi_i|$-net of
$\{\zeta_x:x\in\{0,1\}^n\}$.
\end{lemma}

\begin{proof}
The order is a partial order on a finite set, because $K_\eta$ is a pointed
convex cone.  Following strict domination from $x$ must therefore stop at a
maximal $m$.  If $m$ dominates $x$, then
$|\zeta_m-\zeta_x|\le\eta(\xi_x-\xi_m)\le\eta(\max_y\xi_y-\min_y\xi_y)
=\eta\sum_i|\xi_i|$.
\end{proof}

Figure~\ref{fig:v-envelope} draws the domination condition as a lower
envelope.  Almost surely, $x$ is maximal exactly when the V-shaped function
$t\mapsto\xi_x+|t-\zeta_x|/\eta$ is the unique smallest of all such functions
at $t=\zeta_x$.  Call the vertex $(\zeta_x,\xi_x)$ of a maximal string's V a
\emph{site} of the envelope.  In this language, the net lemma says that every
attained transverse coordinate is within $\eta\sum_i|\xi_i|$ of the
transverse coordinate of a site.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=2.25cm,y=1.45cm,font=\small,>={Stealth[length=2.2mm]}]
 \def\vmax{2.55}
 \begin{scope}
  \clip (-0.45,-0.02) rectangle (5.65,\vmax);
  \draw[qcone,very thick,domain=-0.45:5.65,samples=601] plot ({\x},
    {min(1.0+2*abs(\x-0.3),0.4+2*abs(\x-1.4),0.9+2*abs(\x-3.2),
         0.2+2*abs(\x-4.3),1.5+2*abs(\x-5.0))});
 \end{scope}
 \foreach \z/\x in {0.3/1.0,1.4/0.4,3.2/0.9,4.3/0.2,5.0/1.5}
   \fill[qaccent] (\z,\x) circle[radius=2.2pt];
 \foreach \z/\x in {2.1/2.2,0.9/2.0,3.7/1.8}
   \draw[qgray,fill=white] (\z,\x) circle[radius=2pt];
 \draw[->,qgray,thick] (3.7,1.72) -- (3.7,1.47);
 \node[qgray,anchor=south,font=\footnotesize] (dom) at (3.7,2.7) {dominated, since its vertex lies above another string's V};
 \draw[qgray,thin] (dom.south) -- (3.7,1.88);
 \draw[->,qgray] (-0.45,-0.3) -- (5.8,-0.3) node[right] {$t$};
 \foreach \z in {0.3,1.4,3.2,4.3,5.0}
   \fill[qaccent] (\z,-0.3) circle[radius=1.6pt];
 \foreach \z in {2.1,0.9,3.7}
   \draw[qgray,fill=white] (\z,-0.3) circle[radius=1.4pt];
 \node[below,qgray] at (2.6,-0.36) {transverse coordinates $\zeta_x$};
\end{tikzpicture}
\caption{The domination condition behind Lemma~\ref{lem:net}, drawn as a lower envelope.
Each string $x$ contributes the V-shaped function
$t\mapsto\xi_x+|t-\zeta_x|/\eta$, with vertex at $(\zeta_x,\xi_x)$.  Almost surely, a
string is maximal exactly when its V alone attains the lower envelope at its vertex
(solid dots).
Dominated strings (open dots) sit above another string's V.  Because the V's
are steep when the aperture $\eta$ is small, every vertex lies close to a
site of the envelope in the transverse coordinate.  The maximal strings
therefore form a net of the transverse subset sums.  When those sums become dense, many sites
survive, and the frontier grows.}
\label{fig:v-envelope}
\end{figure}

\begin{theorem}[Frontier envelope and entropy]\label{thm:entropy}
Let $K_n$ be deterministic planar cones of widths $\theta_n\in(0,\theta_0]$
with $\theta_0<\pi$, and let $N_n=N_{K_n}$.  There are constants $c,C>0$,
depending only on $\theta_0$, such that for $n\ge1$,
\[
 c\min\Bigl\{2^n,\frac1{\theta_n\sqrt n}\Bigr\}
 \le\E N_n\le
 C\min\Bigl\{2^n,\frac{n^2}{\theta_n}\Bigr\}.
\]
Consequently, if $-n^{-1}\log\theta_n\to\beta\in[0,\infty]$, then
\[
 \lim_{n\to\infty}\frac1n\log\E N_n=\min\{\beta,\log2\}.
\]
For each cone of Lemma~\ref{lem:three-cones} with
$\lambda_n=e^{-\alpha n+o(n)}$ and $\alpha\ge0$, the limit is
$\min\{\alpha/2,\log2\}$.
\end{theorem}

The lower bound counts occupied intervals.  By Lemma~\ref{lem:net}, the
transverse coordinates of the maximal strings always form a net of the
transverse subset sums.  With probability at least one half, the axial spread
$\sum_i|\xi_i|$ is at most $2n$, and then the net radius is $O(\theta_nn)$.
Cut the transverse line into intervals of that length, and call an interval
occupied if it contains some $\zeta_x$.  Every occupied interval contains a
point within the net radius of a maximal string, and the neighborhood of that
radius around a maximal string meets at most three intervals.  So, on that
event, there are at least a third as many maximal strings as occupied
intervals.  A second-moment
count of colliding pairs bounds the number of occupied intervals from below.
The proof is in Appendix~\ref{app:shrinking-proofs}.

We call the limit in Theorem~\ref{thm:entropy} the \emph{frontier entropy} of
the cones $K_n$, and the formula $\min\{\beta,\log2\}$ for it the
\emph{entropy law}.  Positive frontier entropy therefore appears only when the
positive eigenvalue is exponentially small.  For the planar family with
$\lambda_n=e^{-\alpha n+o(n)}$, the frontier entropy equals $\alpha/2$ until it
reaches the full Boolean rate $\log2$ at $\alpha=\log4$, and it stays there
for larger $\alpha$ (Figure~\ref{fig:entropy}).  By
Proposition~\ref{prop:supported}, all of this entropy comes from nonsupported
maximal strings.  Each site of the envelope covers a transverse interval of
length only $O(\theta_nn)$.  Once the transverse subset sums occupy many such
intervals, many sites must survive.

Figure~\ref{fig:interp-clouds} shows the transition in simulated subset-sum
clouds.  For ten centered Gaussian columns, the number of maximal points rises
from $19$ to $952$ of $1024$ as $\lambda$ falls from $1$ to $10^{-7}$.
Averaged over $60$ clouds, the fraction of maximal points first reaches one
half at $\log_{10}(1/\lambda)=2.5$, $3.75$, $5.0$, and $6.0$ for
$n=6,8,10,12$, on a grid of step $0.25$.  The
crossing moves about $0.58$ per unit of $n$, close to the slope
$\log_{10}4\approx0.60$ of the saturation scale $\lambda=4^{-n}$.  The bottom
row of Figure~\ref{fig:pareto-run} shows the same effect step by step inside
one cone.  At $\lambda=10^{-6}$ the frontier doubles at almost every item.

\input{figures/interp-clouds}

At still smaller curvature the frontier is, with high probability, not only
large but complete.  Every subset sum then survives in every
improvement-cone order.

\begin{theorem}[Complete antichain]\label{thm:antichain}
With probability at least $1-\frac2\pi3^n\sqrt\lambda$, no two distinct
subset sums of centered unit Gaussian columns differ by a vector of positive
$H_\lambda$-curvature.  On this event every subset sum is maximal in every
improvement-cone order.  In particular, suppose
$\lambda_n\le9^{-(1+\varepsilon)n}$ for a fixed $\varepsilon>0$.  Then all
$2^n$ subset sums are maximal with probability at least
$1-\frac2\pi3^{-\varepsilon n}$.
\end{theorem}

\begin{proof}
Fix a nonzero $\Delta\in\{-1,0,1\}^n$.  The two coordinates of
$\sum_i\Delta_iG_i$ are independent centered Gaussians with equal variance.
Their ratio is therefore standard Cauchy, and
$\Prb\{(\sum_i\Delta_iG_i)^\top H_\lambda(\sum_i\Delta_iG_i)>0\}
=\frac2\pi\arctan\sqrt\lambda\le\frac2\pi\sqrt\lambda$.
A union bound over fewer than $3^n$ signed patterns proves the first claim.
Every nonzero step in an improvement cone has positive curvature.  On
the event, therefore, no difference of distinct subset sums lies in any such
cone.
\end{proof}

Entropy saturation at $\alpha=\log4$ says only that $\E N_n=2^{n-o(n)}$.  The
complete-antichain guarantee beyond $\alpha=\log9$ says that, with high
probability, every subset sum is maximal.  Whether this already holds for
$\alpha$ between $\log4$ and $\log9$ is open.

\subsection{Fixed inertia}\label{sec:fixed-inertia}

The planar entropy law extends to every fixed inertia.  Let $p,q\ge1$ be fixed, and
write
\[
 H_n=\operatorname{diag}(a_{1n},\ldots,a_{pn},-b_{1n},\ldots,-b_{qn}),
 \qquad a_{in},b_{kn}>0,
\]
in an orthonormal eigenbasis.  Put $a_n=\max_ia_{in}$,
$s_{kn}=\min\{1,\sqrt{a_n/b_{kn}}\}$, and $S_n=\prod_{k=1}^qs_{kn}$.  The
quantity $S_n$ replaces the aperture.  Each negative direction that
is stronger than the strongest positive direction contributes a factor
$s_{kn}<1$ to $S_n$.

\begin{theorem}[Fixed-inertia frontier law]\label{thm:fixed-inertia}
There are a fixed number $M=M(p,q)$ and, for each $n$, a deterministic family
of full-dimensional simplicial improvement cones $K_{1n},\ldots,K_{Mn}$ for
$H_n$.  Every nonzero linear functional is positive on one of these cones,
and the family has the following properties.  Let $N_{jn}$ be the number of
$K_{jn}$-maximal subset sums of independent $N(0,I_{p+q})$ columns, and let
$J_n=\{k:s_{kn}n\le1\}$.
\begin{enumerate}
\item There are constants $c,C>0$ and $D=D(p,q)$, uniform in $j$ and $n$,
with
\[
 c\min\Bigl\{2^n,\frac1{n^{|J_n|/2}\prod_{k\in J_n}s_{kn}}\Bigr\}
 \le\E N_{jn}\le C\min\Bigl\{2^n,\frac{n^D}{S_n}\Bigr\}.
\]
\item If $-n^{-1}\log S_n\to\beta\in[0,\infty]$, then
$n^{-1}\log\E N_{jn}\to\min\{\beta,\log2\}$.
\item For $H_n=\operatorname{diag}(\lambda_nI_p,-I_q)$ with
$\lambda_n=e^{-\alpha n+o(n)}$ and $\alpha\ge0$, the limit is
$\min\{q\alpha/2,\log2\}$.  For
$a_{in}=e^{-\alpha_in+o(n)}$ and $b_{kn}=e^{-\gamma_kn+o(n)}$ it is
$\min\{\beta,\log2\}$ with
$\beta=\frac12\sum_k(\min_i\alpha_i-\gamma_k)_+$.
\item The Gaussian positive solid angle satisfies
$cS_n\le\Prb\{G^\top H_nG>0\}\le CS_n$, and with probability at least
$1-C3^nS_n$ every subset sum is maximal for every improvement-cone order.
\item The supported frontier is bounded by
$2\sum_{j=0}^{p+q-1}\binom{n-1}j=O(n^{p+q-1})$, so positive entropy is carried
by nonsupported states.
\item In the factor model with centers of norm at most $A_n$ and noise
$\sigma_n$, the cone method is expected-polynomial whenever
$S_n^{-1}$ and $A_n/\sigma_n$ are polynomially bounded.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:inertia}, and it has the same two halves as
the planar case.  A multidimensional transverse net gives the lower bound.  A coordinatewise Brunsch--R\"oglin argument gives the upper bound, with one
factor $s_{kn}^{-1}$ per negative direction, for every moment.  For the signed
cones used in Lean, a direct Gaussian shift also gives the first moment.

Among the positive eigenvalues, only the largest enters the rate. When
$H_n=\operatorname{diag}(\lambda_n I_p,-I_q)$, all $q$ negative directions narrow the
positive region at the same rate, so each contributes $\alpha/2$ to the unsaturated
exponent (Figure~\ref{fig:entropy}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{axis}[panel,
  width=13.5cm, height=5.2cm,
  xmin=0, xmax=2.6, ymin=0, ymax=0.86,
  xlabel={decay rate $\alpha$, where $\lambda_n=e^{-\alpha n+o(n)}$},
  ylabel={frontier entropy},
  xtick={0,0.4621,0.6931,1.3863,2.1972},
  xticklabels={$0$,$\tfrac{\log4}3$,$\tfrac{\log4}2$,$\log4$,$\log9$},
  ytick={0,0.6931}, yticklabels={$0$,$\log2$},
  legend style={draw=none,fill=white,fill opacity=0.85,text opacity=1,at={(0.80,0.32)},anchor=east},
  legend cell align=left,
  clip=false,
]
 \fill[qhard] (axis cs:2.1972,0) rectangle (axis cs:2.6,0.86);
 \node[qaccent!80!black,align=center,font=\footnotesize]
   at (axis cs:2.40,0.36) {complete\\[-2pt]antichain\\[-2pt]w.h.p.\\[-2pt](planar case)};
 \draw[qgray!60,dashed] (axis cs:0,0.6931) -- (axis cs:2.6,0.6931);
 \addplot[qcone,very thick,domain=0:2.6,samples=300] {min(x/2,ln(2))};
 \addplot[qaccent,very thick,domain=0:2.6,samples=300] {min(x,ln(2))};
 \addplot[black!55,very thick,domain=0:2.6,samples=300] {min(1.5*x,ln(2))};
 \legend{$q=1$,$q=2$,$q=3$}
\end{axis}
\end{tikzpicture}
\caption{The exact frontier entropy of the cone method,
$\lim_n n^{-1}\log\E N_n=\min\{q\alpha/2,\log2\}$, for
$H_n=\operatorname{diag}(\lambda_nI_p,-I_q)$ with $\lambda_n=e^{-\alpha n+o(n)}$
(Theorem~\ref{thm:fixed-inertia}).  The rate rises linearly with slope $q/2$
and saturates at the full Boolean rate when $\alpha=(\log4)/q$.  The number $p$
of positive directions does not enter.  For the planar case $p=q=1$, the shaded region
$\alpha>\log9$ is where Theorem~\ref{thm:antichain} proves that every subset
sum is maximal with high probability.  Whether every subset sum is already maximal with high probability for
$\alpha$ between $\log4$ and $\log9$ is open.}
\label{fig:entropy}
\end{figure}

\subsection{Runtime exponents and moments}\label{sec:runtime}

The size of the final frontier is a lower bound on the work of any
implementation that writes it down.  For the running time itself we fix two
filters.  The exhaustive filter compares all pairs of candidates, so
filtering $Q$ candidates costs $\Theta(Q^2)$.  The classical
fixed-dimensional maxima algorithm of \citet{kung-luccio-preparata-1975}
costs $O(Q(\log Q)^{\max\{1,p+q-2\}})$.
Both running times add these costs over the prefix frontiers, the frontiers
after each item.  Figure~\ref{fig:accumulation} shows how those frontiers grow.  In the
plotted sample averages, the frontier at $\lambda=1$ stays far below the
$2^m$ line, while at $\lambda=10^{-6}$ it nearly doubles with every item.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{axis}[panel,
  width=13.5cm, height=5.2cm, ymode=log,
  xmin=1, xmax=12, ymin=1.5, ymax=6000,
  xlabel={items processed $m$},
  ylabel={mean frontier size},
  legend style={draw=none, font=\scriptsize, at={(0.5,-0.24)}, anchor=north, legend columns=5, /tikz/every even column/.append style={column sep=6pt}},
  legend cell align=left]
 \addplot[black!45, dashed] table[x=t,y=all,row sep=\\] {
t l0 l2 l4 l6 all\\
1 1.950000 2.000000 2.000000 2.000000 2.000000\\
2 3.640000 3.940000 4.000000 4.000000 4.000000\\
3 6.610000 7.730000 7.990000 8.000000 8.000000\\
4 10.730000 15.010000 15.930000 15.990000 16.000000\\
5 16.350000 28.050000 31.650000 31.980000 32.000000\\
6 22.310000 49.530000 61.880000 63.900000 64.000000\\
7 29.380000 82.020000 120.250000 127.630000 128.000000\\
8 37.630000 125.550000 228.600000 253.250000 256.000000\\
9 47.390000 179.150000 409.000000 500.480000 512.000000\\
10 57.650000 240.650000 686.670000 974.890000 1024.000000\\
11 68.760000 308.310000 1048.360000 1851.280000 2048.000000\\
12 82.870000 382.020000 1514.590000 3384.190000 4096.000000\\
};
 \addplot[qcone, thick, mark=*, mark size=1pt] table[x=t,y=l6,row sep=\\] {
t l0 l2 l4 l6 all\\
1 1.950000 2.000000 2.000000 2.000000 2.000000\\
2 3.640000 3.940000 4.000000 4.000000 4.000000\\
3 6.610000 7.730000 7.990000 8.000000 8.000000\\
4 10.730000 15.010000 15.930000 15.990000 16.000000\\
5 16.350000 28.050000 31.650000 31.980000 32.000000\\
6 22.310000 49.530000 61.880000 63.900000 64.000000\\
7 29.380000 82.020000 120.250000 127.630000 128.000000\\
8 37.630000 125.550000 228.600000 253.250000 256.000000\\
9 47.390000 179.150000 409.000000 500.480000 512.000000\\
10 57.650000 240.650000 686.670000 974.890000 1024.000000\\
11 68.760000 308.310000 1048.360000 1851.280000 2048.000000\\
12 82.870000 382.020000 1514.590000 3384.190000 4096.000000\\
};
 \addplot[qcone!60, thick, mark=*, mark size=1pt] table[x=t,y=l4,row sep=\\] {
t l0 l2 l4 l6 all\\
1 1.950000 2.000000 2.000000 2.000000 2.000000\\
2 3.640000 3.940000 4.000000 4.000000 4.000000\\
3 6.610000 7.730000 7.990000 8.000000 8.000000\\
4 10.730000 15.010000 15.930000 15.990000 16.000000\\
5 16.350000 28.050000 31.650000 31.980000 32.000000\\
6 22.310000 49.530000 61.880000 63.900000 64.000000\\
7 29.380000 82.020000 120.250000 127.630000 128.000000\\
8 37.630000 125.550000 228.600000 253.250000 256.000000\\
9 47.390000 179.150000 409.000000 500.480000 512.000000\\
10 57.650000 240.650000 686.670000 974.890000 1024.000000\\
11 68.760000 308.310000 1048.360000 1851.280000 2048.000000\\
12 82.870000 382.020000 1514.590000 3384.190000 4096.000000\\
};
 \addplot[qaccent!70, thick, mark=*, mark size=1pt] table[x=t,y=l2,row sep=\\] {
t l0 l2 l4 l6 all\\
1 1.950000 2.000000 2.000000 2.000000 2.000000\\
2 3.640000 3.940000 4.000000 4.000000 4.000000\\
3 6.610000 7.730000 7.990000 8.000000 8.000000\\
4 10.730000 15.010000 15.930000 15.990000 16.000000\\
5 16.350000 28.050000 31.650000 31.980000 32.000000\\
6 22.310000 49.530000 61.880000 63.900000 64.000000\\
7 29.380000 82.020000 120.250000 127.630000 128.000000\\
8 37.630000 125.550000 228.600000 253.250000 256.000000\\
9 47.390000 179.150000 409.000000 500.480000 512.000000\\
10 57.650000 240.650000 686.670000 974.890000 1024.000000\\
11 68.760000 308.310000 1048.360000 1851.280000 2048.000000\\
12 82.870000 382.020000 1514.590000 3384.190000 4096.000000\\
};
 \addplot[qaccent, thick, mark=*, mark size=1pt] table[x=t,y=l0,row sep=\\] {
t l0 l2 l4 l6 all\\
1 1.950000 2.000000 2.000000 2.000000 2.000000\\
2 3.640000 3.940000 4.000000 4.000000 4.000000\\
3 6.610000 7.730000 7.990000 8.000000 8.000000\\
4 10.730000 15.010000 15.930000 15.990000 16.000000\\
5 16.350000 28.050000 31.650000 31.980000 32.000000\\
6 22.310000 49.530000 61.880000 63.900000 64.000000\\
7 29.380000 82.020000 120.250000 127.630000 128.000000\\
8 37.630000 125.550000 228.600000 253.250000 256.000000\\
9 47.390000 179.150000 409.000000 500.480000 512.000000\\
10 57.650000 240.650000 686.670000 974.890000 1024.000000\\
11 68.760000 308.310000 1048.360000 1851.280000 2048.000000\\
12 82.870000 382.020000 1514.590000 3384.190000 4096.000000\\
};
 \legend{all $2^m$ subset sums,$\lambda=10^{-6}$,$\lambda=10^{-4}$,$\lambda=10^{-2}$,$\lambda=1$}
\end{axis}
\end{tikzpicture}
\caption{The prefix frontiers that the running-time bounds of
Theorem~\ref{thm:runtime-laws} add up.  Each curve is the mean frontier size
of one cone after $m$ items, over $100$ draws of twelve centered Gaussian
columns.  The cones are the display family of Figure~\ref{fig:pareto-run}.  With
$\lambda=1$ the frontier bends away from the $2^m$ line and reaches about $83$
labels after twelve items.  As $\lambda$ shrinks, it follows the $2^m$ line for longer.  At
$\lambda=10^{-6}$ it holds about $3{,}384$ of the $4{,}096$ subset sums.  Exhaustive
filtering costs time quadratic in the number of candidates at each step, and
maxima filtering costs time nearly linear in it. These costs give the two
runtime exponents in Theorem~\ref{thm:runtime-laws}.}
\label{fig:accumulation}
\end{figure}

\begin{theorem}[Real-RAM runtime laws]\label{thm:runtime-laws}
Work in the centered unrestricted model of Theorem~\ref{thm:fixed-inertia}.
Let $T_n^{\mathrm{pair}}$ and $T_n^{\max}$ count unit-cost real-RAM
operations of the cone method with exhaustive and with classical maxima filtering.  Put
$L_n=\min\{n\log2,\log S_n^{-1}\}$.  For every fixed $s>0$,
\[
 \log\E\bigl(T_n^{\mathrm{pair}}\bigr)^s=2sL_n+O_{p,q,s}(\log n),
 \qquad
 \log\E\bigl(T_n^{\max}\bigr)^s=sL_n+O_{p,q,s}(\log n).
\]
If $-n^{-1}\log S_n\to\beta\in[0,\infty]$ and $h=\min\{\beta,\log2\}$, then
\[
 \frac1n\log N_{jn}\xrightarrow{\Prb}h,
 \qquad
 \frac1n\log T_n^{\max}\xrightarrow{\Prb}h,
 \qquad
 \frac1n\log T_n^{\mathrm{pair}}\xrightarrow{\Prb}2h,
\]
and the same limits hold for $n^{-1}\E\log$ of each quantity.
\end{theorem}

For the lower bounds, the last step reads at least as many candidates as
survive in the final frontier, and exhaustive filtering also compares every
pair of them.  For the upper bounds, we add the cost of each step over the
prefix frontiers.  The moment and typical-size bounds of
Appendix~\ref{app:inertia} for the prefix frontiers then give both laws.  The
proof is in Appendix~\ref{app:shrinking-proofs}.

The factor two comes from exhaustive filtering, not from the geometry.  The
maxima filter achieves the frontier entropy as its runtime exponent.  The
same argument should extend to an exact-cardinality layer with
$k_n/n\to\rho\in(0,1)$.  There the binary entropy
$-\rho\log\rho-(1-\rho)\log(1-\rho)$ would replace $\log2$.  In the
second-moment count of the lower bound, pairs of strings in the layer at
Hamming distance $2t$, counted by Vandermonde's identity, would replace pairs
of strings in the cube at each Hamming distance.  We do not prove this
extension here.

\subsection{What the entropy law does not say}\label{sec:does-not-say}

The entropy law describes one algorithm.  An exponentially large cone
frontier forces exponential work only on an algorithm that materializes the
frontier.  A different exact algorithm could certify optimality without materializing
it.  The positive
eigenvalue never disappears for $\lambda_n>0$, and the inertia is constant
throughout.  What changes is whether positive curvature is visible at the
resolution of the subset-sum cloud.

Section~\ref{sec:concave} turns from the cone method to every exact
algorithm.  Under Assumption~\ref{ass:vv} and the stated precision and
sampling assumptions, on rounded inputs in the Turing model, it rules out
expected polynomial bit time at the concave endpoint.  It does the same once
the positive term is too small to change which squared residual wins.

\section{Turing bit complexity on rounded Gaussian inputs}\label{sec:concave}

All optimization bounds in this section concern the objective on the
supplied rounded columns. The upper bound counts bit operations of an
exact Turing algorithm. The conditional lower bounds concern every
always-exact Turing algorithm on the stated rounded distributions.

\paragraph{Rounded bit upper bound.}
For rational data and fixed $H$ with a positive eigenvalue,
Proposition~\ref{prop:rounded} in Appendix~\ref{app:rounded} gives an exact Turing algorithm on columns
rounded to $b\ge6n+\lceil\log_2(1/\sigma)\rceil$ fractional bits.  For fixed
$r$ and $H$, its expected bit cost is polynomial in $n$, $b$, $A$,
$1/\sigma$, and the length of the deterministic input.  The precision bound
is independent of the cone angles.  Narrowing a cone enlarges both the
rounding error and the Gaussian standard deviation of a comparison.  Their
ratio, which governs the probability that the comparison changes sign,
stays bounded however narrow the cone.

\paragraph{Conditional rounded lower bounds.}
For $H=\operatorname{diag}(\lambda,-1)$ at $\lambda=0$, the problem is
Subset Sum with a fixed target. Under
Assumption~\ref{ass:vv} and the finite-input conventions of
Section~\ref{sec:conventions}, an expected-polynomial exact Turing optimizer
would yield a polynomial-time search algorithm for a ternary discrepancy
witness at threshold \eqref{eq:vv-threshold}.
Section~\ref{sec:fixed-target} gives the small-residual estimates and joins
two fixed-target solutions into such a witness. Section~\ref{sec:endpoint}
proves the concave lower bound. Section~\ref{sec:below-resolution} extends it
to positive curvature too small to change which residual wins.
Section~\ref{sec:phase} compares the bit upper bound and the conditional
lower bound at a common precision.

\subsection{Fixed-target subset sum}\label{sec:fixed-target}

For $a\in\R^m$ and a fixed target $\tau\ne0$, put
\[
 R_m(a;\tau)=\min_{x\in\{0,1\}^m}|a^\top x-\tau|.
\]
A subset minimizes $|a^\top x-\tau|$ exactly when it maximizes the rank-one
concave objective $-(a^\top x-\tau)^2$.  The target is deterministic and
independent of $a$.  We require $\tau\ne0$ because at target zero the empty
subset is optimal.

\begin{lemma}[Exponentially accurate fixed-target subsets]
\label{lem:random-subset-sum}
There are constants $c_0,c_1>0$ such that, for $a\sim N(0,I_m)$ and all large
$m$,
\[
 \Prb\bigl\{R_m(a;1/4)\le e^{-c_0m}\bigr\}\ge1-2e^{-c_1m}.
\]
\end{lemma}

The proof imports the random-subset-sum theorem of \citet{lueker-1998}, in
the normalized form of \citet{da-cunha-et-al-2023}, for uniform variables on
$[-1,1]$.  A standard Gaussian is a mixture that picks a uniform variable on
$[-1,1]$ with a fixed positive probability.  With high probability a constant
fraction of the $a_i$ come from the uniform component, and those alone reach
$1/4$ to exponential accuracy.  The proof is in Appendix~\ref{app:random-subset-sum}, which also
gives a second proof from Lueker's corollary for bounded laws.  The second
proof is the one checked in Lean, with that corollary as an external input.
The appendix also gives the weaker Gaussian-shift estimate used in the proof
of Theorem~\ref{thm:window} and in the Lean proof of
Theorem~\ref{thm:concave-endpoint}.

Figure~\ref{fig:npp} shows how small these residuals are in simulation.  In
the draw of $14$ Gaussian coefficients in panel~(a), $15$ of the $2^{14}$
subset sums lie within $0.004$ of $1/4$, and the best misses by $2.0\times10^{-4}$.  Over $8\le m\le22$, the mean of
$\log_2R_m(a;1/4)$ falls by about $0.92$ per item.

\pgfplotsset{npppanel/.style={panel, width=5.6cm, height=4.2cm,
  legend style={draw=none, font=\scriptsize}, legend cell align=left}}
\begin{figure}[tbp]
\centering
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[npppanel,
  xmin=-4.3, xmax=4.3, ymin=0, ymax=4.6,
  xtick={-4,-2,0,2,4}, ytick={0,1,2,3,4},
  xlabel={offset $a^\top x-\tfrac14$ \ $(\times10^{-3})$},
  ylabel={residual \ $(\times10^{-3})$}]
 \addplot[qgray!60, dashed, domain=-4.3:4.3, samples=3] {abs(x)};
 \addplot[only marks, mark=*, mark size=1.6pt, qcone, keep if={best}{0}]
   table[x expr=(\thisrow{sum}-0.25)*1000, y expr=abs(\thisrow{sum}-0.25)*1000,row sep=\\] {
sum best\\
0.246480 0\\
0.246679 0\\
0.247460 0\\
0.247488 0\\
0.247981 0\\
0.248048 0\\
0.249037 0\\
0.249798 1\\
0.250326 0\\
0.250944 0\\
0.251012 0\\
0.252155 0\\
0.252354 0\\
0.253041 0\\
0.253569 0\\
};
 \addplot[only marks, mark=*, mark size=2.6pt, qaccent, keep if={best}{1}]
   table[x expr=(\thisrow{sum}-0.25)*1000, y expr=abs(\thisrow{sum}-0.25)*1000,row sep=\\] {
sum best\\
0.246480 0\\
0.246679 0\\
0.247460 0\\
0.247488 0\\
0.247981 0\\
0.248048 0\\
0.249037 0\\
0.249798 1\\
0.250326 0\\
0.250944 0\\
0.251012 0\\
0.252155 0\\
0.252354 0\\
0.253041 0\\
0.253569 0\\
};
 \node[qaccent!85!black, font=\scriptsize, anchor=south, align=center] (best) at (axis cs:0,2.55) {best residual\\$2.0\times10^{-4}$};
 \draw[qaccent!85!black, thin] (best.south) -- (axis cs:-0.2,0.38);
\end{axis}
\end{tikzpicture}
\caption{The $15$ sums within $0.004$ of the target}
\label{fig:npp-a}
\end{subfigure}\hfill
\begin{subfigure}[t]{0.48\linewidth}
\centering
\begin{tikzpicture}
\begin{axis}[npppanel,
  xmin=1, xmax=23, ymin=-24, ymax=0,
  xlabel={number of items $m$}, ylabel={$\log_2 R_m(a;1/4)$},
  legend style={at={(0.03,0.03)}, anchor=south west}]
 \addplot[name path=hi, draw=none, forget plot] table[x=m,y=q75,row sep=\\] {
m mean_log2 q25 q75 spacing_log2\\
2 -2.608715 -2.821411 -2.000000 -1.500000\\
3 -3.058636 -3.950421 -2.000000 -2.207519\\
4 -4.401468 -5.392252 -2.829987 -3.000000\\
5 -4.091931 -5.056449 -2.677522 -3.839036\\
6 -5.511041 -6.557294 -3.975490 -4.707519\\
7 -6.414785 -7.489838 -5.345040 -5.596323\\
8 -7.057847 -8.203635 -5.635948 -6.500000\\
9 -7.857944 -8.918678 -6.603505 -7.415037\\
10 -9.365502 -10.281886 -8.331953 -8.339036\\
11 -10.526525 -11.439072 -9.260637 -9.270284\\
12 -11.275944 -12.829909 -9.657150 -10.207519\\
13 -11.535628 -12.512950 -10.337077 -11.149780\\
14 -12.734179 -13.469945 -11.290602 -12.096323\\
15 -13.660941 -14.663240 -12.392673 -13.046555\\
16 -14.356974 -15.492541 -13.109918 -14.000000\\
17 -15.602767 -16.906210 -14.566683 -14.956269\\
18 -16.754212 -17.932795 -15.393723 -15.915037\\
19 -17.528549 -18.509122 -16.288977 -16.876036\\
20 -18.072057 -19.053077 -16.900940 -17.839036\\
21 -19.175862 -20.141244 -17.892934 -18.803841\\
22 -20.146515 -21.111343 -19.215643 -19.770284\\
};
 \addplot[name path=lo, draw=none, forget plot] table[x=m,y=q25,row sep=\\] {
m mean_log2 q25 q75 spacing_log2\\
2 -2.608715 -2.821411 -2.000000 -1.500000\\
3 -3.058636 -3.950421 -2.000000 -2.207519\\
4 -4.401468 -5.392252 -2.829987 -3.000000\\
5 -4.091931 -5.056449 -2.677522 -3.839036\\
6 -5.511041 -6.557294 -3.975490 -4.707519\\
7 -6.414785 -7.489838 -5.345040 -5.596323\\
8 -7.057847 -8.203635 -5.635948 -6.500000\\
9 -7.857944 -8.918678 -6.603505 -7.415037\\
10 -9.365502 -10.281886 -8.331953 -8.339036\\
11 -10.526525 -11.439072 -9.260637 -9.270284\\
12 -11.275944 -12.829909 -9.657150 -10.207519\\
13 -11.535628 -12.512950 -10.337077 -11.149780\\
14 -12.734179 -13.469945 -11.290602 -12.096323\\
15 -13.660941 -14.663240 -12.392673 -13.046555\\
16 -14.356974 -15.492541 -13.109918 -14.000000\\
17 -15.602767 -16.906210 -14.566683 -14.956269\\
18 -16.754212 -17.932795 -15.393723 -15.915037\\
19 -17.528549 -18.509122 -16.288977 -16.876036\\
20 -18.072057 -19.053077 -16.900940 -17.839036\\
21 -19.175862 -20.141244 -17.892934 -18.803841\\
22 -20.146515 -21.111343 -19.215643 -19.770284\\
};
 \addplot[qcone!25, forget plot] fill between[of=hi and lo];
 \addplot[qcone, thick, mark=*, mark size=1.1pt] table[x=m,y=mean_log2,row sep=\\] {
m mean_log2 q25 q75 spacing_log2\\
2 -2.608715 -2.821411 -2.000000 -1.500000\\
3 -3.058636 -3.950421 -2.000000 -2.207519\\
4 -4.401468 -5.392252 -2.829987 -3.000000\\
5 -4.091931 -5.056449 -2.677522 -3.839036\\
6 -5.511041 -6.557294 -3.975490 -4.707519\\
7 -6.414785 -7.489838 -5.345040 -5.596323\\
8 -7.057847 -8.203635 -5.635948 -6.500000\\
9 -7.857944 -8.918678 -6.603505 -7.415037\\
10 -9.365502 -10.281886 -8.331953 -8.339036\\
11 -10.526525 -11.439072 -9.260637 -9.270284\\
12 -11.275944 -12.829909 -9.657150 -10.207519\\
13 -11.535628 -12.512950 -10.337077 -11.149780\\
14 -12.734179 -13.469945 -11.290602 -12.096323\\
15 -13.660941 -14.663240 -12.392673 -13.046555\\
16 -14.356974 -15.492541 -13.109918 -14.000000\\
17 -15.602767 -16.906210 -14.566683 -14.956269\\
18 -16.754212 -17.932795 -15.393723 -15.915037\\
19 -17.528549 -18.509122 -16.288977 -16.876036\\
20 -18.072057 -19.053077 -16.900940 -17.839036\\
21 -19.175862 -20.141244 -17.892934 -18.803841\\
22 -20.146515 -21.111343 -19.215643 -19.770284\\
};
 \addplot[qaccent, dashed, thick] table[x=m,y=spacing_log2,row sep=\\] {
m mean_log2 q25 q75 spacing_log2\\
2 -2.608715 -2.821411 -2.000000 -1.500000\\
3 -3.058636 -3.950421 -2.000000 -2.207519\\
4 -4.401468 -5.392252 -2.829987 -3.000000\\
5 -4.091931 -5.056449 -2.677522 -3.839036\\
6 -5.511041 -6.557294 -3.975490 -4.707519\\
7 -6.414785 -7.489838 -5.345040 -5.596323\\
8 -7.057847 -8.203635 -5.635948 -6.500000\\
9 -7.857944 -8.918678 -6.603505 -7.415037\\
10 -9.365502 -10.281886 -8.331953 -8.339036\\
11 -10.526525 -11.439072 -9.260637 -9.270284\\
12 -11.275944 -12.829909 -9.657150 -10.207519\\
13 -11.535628 -12.512950 -10.337077 -11.149780\\
14 -12.734179 -13.469945 -11.290602 -12.096323\\
15 -13.660941 -14.663240 -12.392673 -13.046555\\
16 -14.356974 -15.492541 -13.109918 -14.000000\\
17 -15.602767 -16.906210 -14.566683 -14.956269\\
18 -16.754212 -17.932795 -15.393723 -15.915037\\
19 -17.528549 -18.509122 -16.288977 -16.876036\\
20 -18.072057 -19.053077 -16.900940 -17.839036\\
21 -19.175862 -20.141244 -17.892934 -18.803841\\
22 -20.146515 -21.111343 -19.215643 -19.770284\\
};
 \legend{mean over draws,$\log_2(\sqrt m\,2^{-m})$}
\end{axis}
\end{tikzpicture}
\caption{The best residual shrinks exponentially}
\label{fig:npp-b}
\end{subfigure}
\caption{The concave endpoint as fixed-target subset sum
(Section~\ref{sec:concave}).  (a)~For one draw of $14$ standard Gaussians,
$15$ of the $2^{14}$ subset sums lie within $0.004$ of the target $1/4$.  The plot places each sum at its offset from the
target and its residual $|a^\top x-1/4|$, so every point lies on the dashed
graph of the absolute value.  The closest sum (large orange dot) misses by
$2.0\times10^{-4}$.  (b)~The best residual $R_m(a;1/4)$ against $m$.  The
curve is the mean of $\log_2R_m$ over $40$ draws per $m$ ($15$ for
$m\ge19$), with the interquartile band.  It tracks the spacing heuristic
$\sqrt m\,2^{-m}$, and a fit for $m\ge8$ gives slope $-0.92$ in $\log_2$.
Lemma~\ref{lem:random-subset-sum} proves an exponentially small residual.
Theorem~\ref{thm:concave-endpoint} shows that, under
Assumption~\ref{ass:vv}, no Turing algorithm exact on every rounded input minimizes the
residual in expected polynomial bit time for the stated distribution and precision.}
\label{fig:npp}
\end{figure}

Number partitioning asks for a small signed combination with no target.
Written as subset sum, it acquires a target that depends on the data.  The
next lemma removes that dependence.  Two independent calls with the same fixed
target produce a small signed combination.

\begin{lemma}[Two-copy bridge]\label{lem:two-copy}
Let $a,a'\in\R^m$ and $b\ge1$.  Let $x$ and $x'$ minimize
$|\rnd_b(a)^\top x-\tau|$ and $|\rnd_b(a')^\top x'-\tau|$.  Suppose
$R_m(a;\tau),R_m(a';\tau)\le\eta$ and $\eta+m2^{-b}<|\tau|$.  Then
$y=(x,-x')\in\{-1,0,1\}^{2m}$ is nonzero, and
\[
 |(a,a')^\top y|\le2\eta+2m2^{-b}.
\]
\end{lemma}

\begin{proof}
Rounding changes every subset sum by at most $m2^{-b-1}$.  The rounded
minimizer $x$ therefore satisfies
$|a^\top x-\tau|\le R_m(a;\tau)+m2^{-b}\le\eta+m2^{-b}<|\tau|$, so $x$ is not
empty.  The same holds for $x'$.  The triangle inequality gives
$|(a,a')^\top y|=|a^\top x-a'^\top x'|\le|a^\top x-\tau|+|a'^\top x'-\tau|
\le2\eta+2m2^{-b}$.
\end{proof}

\subsection{The concave endpoint}\label{sec:endpoint}

We now combine the two lemmas.  The rounding must be fine enough that the
error $2m2^{-b}$ of the two-copy bridge stays below the threshold
\eqref{eq:vv-threshold} for $N=2m$ items.  This requirement leads to the
following condition.  Say that a precision schedule $b_m$ is
\emph{admissible} if $b_m\le m^{O(1)}$ and there is a fixed $\delta>0$ with
\begin{equation}\label{eq:admissible}
 b_m\ge(\log_2(2m))^{3+\delta}+\log_2(2m)+1
\end{equation}
for all large $m$.  The lower bound in \eqref{eq:admissible} guarantees
that $2m2^{-b_m}$ is at most half the threshold \eqref{eq:vv-threshold} with
$N=2m$.  The upper bound keeps the precision polynomial in $m$. Gaussian tails control
the additional bits for the integer parts.  Linear schedules
$b_m=\lceil Cm\rceil$ with $C>0$ are admissible.  So are polylogarithmic schedules such as
$b_m=\lceil(\log_2(2m))^4\rceil+\lceil\log_2(2m)\rceil+1$.

\begin{theorem}[Conditional hardness at the rounded concave endpoint]\label{thm:concave-endpoint}
Let $b_m$ be admissible.  Draw $G_1,\ldots,G_m$ independently from $N(0,1)$,
and form the integer instance
\[
 A_i=\bigl\lfloor2^{b_m}G_i\bigr\rceil,
 \qquad T_m=2^{b_m-2}.
\]
Under Assumption~\ref{ass:vv} and the sampler convention, no Turing
algorithm that is exact on every integer input has expected running time
polynomial in $m$ on this distribution for $\min_x|A^\top x-T_m|$.
Equivalently, none does for maximizing the integer rank-one concave objective
$-(A^\top x-T_m)^2$.
\end{theorem}

The proof turns an exact optimizer into a solver for the ternary Gaussian discrepancy
search of \eqref{eq:vv-threshold}.  It
calls the optimizer on two halves of a Gaussian input, joins the answers with
Lemma~\ref{lem:two-copy}, and checks that the discrepancy falls below the
threshold~\eqref{eq:vv-threshold}.

\begin{proof}
\emph{Reduction.}  Dividing by $2^{b_m}$ shows that the integer problem has the same minimizers
as the rounded instance with coefficients $\rnd_{b_m}(G_i)$ and target $1/4$.
Take an input $g\in\R^N$ with $N=2m$ for the search
problem~\eqref{eq:vv-threshold}.  Split it into halves $a,a'$, round each, and
run the hypothetical algorithm on both.  By Lemma~\ref{lem:random-subset-sum},
except with probability $4e^{-c_1m}$, both continuous residuals are at most
$e^{-c_0m}$.  Lemma~\ref{lem:two-copy} then gives a nonzero ternary $y$ with
$|g^\top y|\le2e^{-c_0m}+2m2^{-b_m}$.  By \eqref{eq:admissible},
the rounding term satisfies $2m2^{-b_m}\le\frac12\,2^{-(\log_2N)^{3+\delta}}$, and the exponential term is
eventually smaller still.  So $y$ meets the threshold \eqref{eq:vv-threshold}.

\emph{Running time.}  Suppose the algorithm's expected running time were
$P(m)$.  Cap each of the two calls at $8P(m)$ steps.  By Markov's inequality,
some call reaches its cap with probability at most $1/4$.  The capped
procedure therefore runs in polynomial time and, on Gaussian input, succeeds
with probability at least $1/2$ for large $m$.  The input law of
\citet{vafa-vaikuntanathan-2025} is negligibly close to Gaussian, and rounding
does not increase total variation.  The capped procedure has bounded running
time, so transferring it between the two laws costs only a negligible amount
of success probability.  It therefore contradicts \eqref{eq:vv-threshold}.

\emph{Unknown precision and odd length.}  If the precision schedule is not
supplied or efficiently computable, fix an integer $D$ such that
$2\le b_m\le m^D$ eventually.  Draw $1+\lfloor\log_2(m^D)\rfloor$ fair bits
and use the resulting integer as the precision for both calls.  Guesses below
two may return failure.  The correct guess retains inverse-polynomial success,
which already contradicts \eqref{eq:vv-threshold}.  For odd $N$, apply the
even-length reduction to the first $N-1$ coordinates and append a zero to its
output.  The discrepancy bound just obtained has slack for this change since
$(\log_2 N)^{3+\delta}-(\log_2(N-1))^{3+\delta}=o(1)$.
\end{proof}

\begin{corollary}[No uniform smoothed bound at the concave endpoint]
\label{cor:concave-smoothed}
Under the same hypotheses, no exact Turing algorithm has a smoothed
expected-polynomial running time for rounded rank-one fixed-target concave
objectives under Gaussian factor perturbation, uniformly over centers.
\end{corollary}

\begin{proof}
Such a bound would apply to center zero, unit noise, and an admissible
precision schedule.  That setting is exactly the distribution of
Theorem~\ref{thm:concave-endpoint}.
\end{proof}

The obstruction is conditional, and it concerns one explicit input
distribution.  It says nothing about approximate optimization at a coarser
additive scale.  It also does not
classify every smoothing model for concave objectives.

\subsection{Curvature below the input resolution}\label{sec:below-resolution}

Now restore a positive eigenvalue.  Suppose the positive term varies by less
than the smallest possible change of the squared residual.  Then it cannot
affect which residual an exact maximizer chooses, and the problem is as hard
as the concave endpoint.  Figure~\ref{fig:resolution} shows the mechanism.

\begin{theorem}[Conditional rounded hardness below the resolution]\label{thm:window}
Let $b_n$ be admissible, and let $\nu_n$ be a polynomially bounded
nonnegative integer schedule with
\begin{equation}\label{eq:window-condition}
 \nu_n\ge2b_n+4\log_2n+3.
\end{equation}
Draw independent $G_i,G'_i\sim N(0,1)$ for $i\le n$.  Put
$A_i=\lfloor2^{b_n}G_i\rceil$, $B_i=\lfloor2^{b_n}G'_i\rceil$, and
$T_n=2^{b_n-2}$, and maximize the integer objective
\[
 \Psi(x)=(B^\top x)^2-2^{\nu_n}(A^\top x-T_n)^2.
\]
Dividing by $2^{\nu_n+2b_n}$ turns this objective into the rounded instance
with
centered Gaussian columns
\[
 V_i=\bigl(\rnd_{b_n}(G'_i),\ \rnd_{b_n}(G_i)\bigr)
 \quad\text{and objective}\quad
 2^{-\nu_n}z_1^2-(z_2-1/4)^2.
\]
This instance has $H=\operatorname{diag}(\lambda_n,-1)$ with
$\lambda_n=2^{-\nu_n}$ and a fixed affine term.  Under Assumption~\ref{ass:vv} and the sampler convention,
no Turing algorithm that is exact on every integer input has expected running
time polynomial in $n$ on this distribution.
\end{theorem}

\begin{proof}
\emph{Invisible curvature.}  Let $E_B$ be the event $\|B\|_1^2<2^{\nu_n}$,
which an algorithm can test in polynomial time when given $\nu_n$.  The polynomial bound
on $\nu_n$ also pays for writing the $\nu_n+1$ bits of the integer
coefficient $2^{\nu_n}$.  We claim that on $E_B$ every
maximizer of $\Psi$ minimizes $|A^\top x-T_n|$.  Let $R^*$ be the minimum
residual, attained at $x^*$, so that $\Psi(x^*)\ge-2^{\nu_n}R^{*2}$.  Residuals
are integers, so any $x$ with a larger residual has residual at least $R^*+1$.
Since $(B^\top x)^2\le\|B\|_1^2<2^{\nu_n}$,
\[
 \Psi(x)<2^{\nu_n}-2^{\nu_n}(R^*+1)^2\le-2^{\nu_n}R^{*2}\le\Psi(x^*).
\]

\emph{The event is likely.}  The event $\max_i|G'_i|\le n$ fails with
probability at most $2ne^{-n^2/2}$.  On it,
$\|B\|_1\le n(2^{b_n}n+1)\le2n^22^{b_n}$, so
$\|B\|_1^2\le4n^42^{2b_n}<2^{\nu_n}$ by \eqref{eq:window-condition}.  Hence
$\Prb(E_B)\ge3/4$ for all sufficiently large $n$.

\emph{Reduction.} Split a ternary-search input into two halves of length
$n$, as in Theorem~\ref{thm:concave-endpoint}. Round both at the same
precision and use a single independent row $B$ in both calls. Under the
ideal Gaussian law, each pair of rows has the optimizer's input
distribution. The two halves independently admit exponentially small
continuous residuals with joint probability at least $c n^{-4}$ for an
absolute $c>0$ (the Gaussian shift in Appendix~\ref{app:random-subset-sum}
suffices). Independently, $E_B$ holds with probability at least $3/4$.
On their intersection, each optimizer call that finishes returns a
minimum-residual subset, whatever its choice among ties.
Lemma~\ref{lem:two-copy} then joins the two answers into a valid ternary
witness at the threshold used in Theorem~\ref{thm:concave-endpoint}.

If a single call had mean time at most $P(n)$ under its Gaussian input distribution, cap
each call at
$4n^4P(n)/c$. Markov's inequality bounds the probability that either
call times out by $c/(2n^4)$. Thus the capped search succeeds with
probability at least $c/(4n^4)$. The Markov bound uses only the
unconditional mean of each call, so it holds even though the two calls share
$B$. By the law transfer of the sampler convention, replacing the source and
auxiliary row laws by their finite-input versions costs at most the sum of
their total-variation errors. An expected-polynomial sampler can itself be capped
with inverse-polynomial error smaller than this success bound.
Guess $(b_n,\nu_n)$ once for both halves from polynomial-size ranges
containing the true pair. The correct guess still gives inverse-polynomial
success overall, contrary to Assumption~\ref{ass:vv}.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.3cm,y=1cm,font=\small,>={Stealth[length=2.2mm]}]
 \draw[->,qgray] (-9.7,0) -- (0.75,0) node[right] {$\Psi(x)/2^{\nu_n}$};
 \foreach \r/\lab in {1/{R^*},2/{R^*+1},3/{R^*+2}} {
   \fill[qcone,opacity=.22] ({-\r*\r},0.08) rectangle ({-\r*\r+1},0.62);
   \draw[qcone] ({-\r*\r},0.08) rectangle ({-\r*\r+1},0.62);
   \draw[qgray] ({-\r*\r},0) -- ({-\r*\r},-0.1)
     node[below] {$-(\lab)^2$};
   \node[qcone,above] at ({-\r*\r+0.5},0.62) {residual $\lab$};
 }
 \draw[qgray] (0,0) -- (0,-0.1) node[below] {$0$};
 \fill[qaccent] (-0.35,0.35) circle[radius=2.4pt];
 \draw[<->,qgray] (-3,0.35) -- (-1,0.35) node[midway,above=1pt,font=\footnotesize] {gap $2R^*$};
 \draw[<->,qgray] (-8,0.35) -- (-4,0.35) node[midway,above=1pt,font=\footnotesize] {gap $2R^*\!+\!2$};
 \draw[decorate,decoration={brace,amplitude=4pt,mirror},qaccent!85!black]
   (-1,-0.75) -- (0,-0.75) node[midway,below=5pt,align=center,font=\footnotesize]
   {positive term\\[-1pt]$(B^\top x)^2/2^{\nu_n}<1$};
\end{tikzpicture}
\caption{Why positive curvature below the resolution is invisible
(Theorem~\ref{thm:window}).  A string $x$ with residual $R=|A^\top x-T_n|$ has
$\Psi(x)/2^{\nu_n}\in[-R^2,-R^2+1)$, because the positive term contributes less
than one unit on the event $E_B$.  The bands are half-open and lie in order.  The band for residual $R+1$ ends
at least $2R$ below the start of the band for $R$, and its open right endpoint equals
the lower endpoint of the next band only when $R=0$.  Every value in the top band
therefore exceeds every value in a lower band.  Every maximizer lies in the top band and attains
the minimum residual $R^*$, so it solves the concave fixed-target problem.  The dot marks a maximizer, and the picture uses
$R^*=1$.}
\label{fig:resolution}
\end{figure}

\begin{corollary}[Exponentially and quasi-polynomially small curvature]
\label{cor:window-rates}
Under Assumption~\ref{ass:vv} and the sampler convention, the problem of
Theorem~\ref{thm:window} has no expected-polynomial exact Turing algorithm in
either of the following cases.
\begin{enumerate}
\item \emph{Linear precision.}  $\lambda_n=2^{-\nu_n}$ with polynomially
bounded integer $\nu_n\ge\gamma n$
for a fixed $\gamma>0$, on inputs rounded to $b_n=\lceil Cn\rceil$ bits with
$0<C<\gamma/2$.
\item \emph{Polylogarithmic precision.}  $\lambda_n=2^{-\nu_n}$ with
$\nu_n=\lceil3(\log_2(2n))^4\rceil$, on inputs rounded to
$b_n=\lceil(\log_2(2n))^4\rceil+\lceil\log_2(2n)\rceil+1$ bits.
\end{enumerate}
\end{corollary}

\begin{proof}
Both precision schedules are admissible, with $\delta=1$ in the second case.
In the first case, $\nu_n\ge\gamma n\ge2\lceil Cn\rceil+4\log_2n+3$ for large
$n$, because $C<\gamma/2$.  In the second case,
$2b_n+4\log_2n+3=2(\log_2(2n))^4+O(\log n)\le\nu_n$ for large $n$.
\end{proof}

At the polylogarithmic precision above, all rounded integer coefficients
have quasi-polynomial magnitude with high probability, by a Gaussian tail
bound. On this event, a dynamic program that records the two integer subset
sums runs in quasi-polynomial time.

\Needspace{17\baselineskip}
\subsection{Turing complexity at a common precision}\label{sec:phase}

Both bounds below concern exact optimization on the same rounded planar
problem. They use the same Gaussian column law, rounding precision, target,
and binary input format. Only the supplied curvature parameter varies.
The upper bound uses Proposition~\ref{prop:rounded}. The lower bound uses
the finite-input reduction and assumptions of Theorem~\ref{thm:window}.

\begin{corollary}[Two Turing complexity regimes at a common precision]
\label{cor:common-precision}
Fix an integer $C\ge6$ and $b_n=Cn$.  Give a Turing algorithm the rational
parameter $\lambda_n>0$ in binary and the columns obtained by rounding
$n$ independent $N(0,I_2)$ vectors to $b_n$ fractional bits.  Write
$z(x)$ for their subset sum.  The task is to return a maximizer over
$\{0,1\}^n$ of
\[
 \lambda_n z_1(x)^2-\bigl(z_2(x)-1/4\bigr)^2 .
\]
\begin{enumerate}
\item \emph{Rounded bit upper bound.}
If $\lambda_n\ge n^{-d}$ for a fixed $d\ge0$ and its encoding has
polynomial length in $n$, some deterministic algorithm exact on every rounded
input uses a polynomial expected number of bit operations.
\item \emph{Conditional rounded lower bound.}
Suppose $\lambda_n=2^{-\nu_n}$, where $\nu_n$ is polynomially bounded,
polynomial-time computable, and $\nu_n\ge2b_n+4\log_2 n+3$ for all large
$n$.  Under Assumption~\ref{ass:vv} and the sampler convention of
Section~\ref{sec:conventions}, no Turing algorithm exact on every rounded
input has polynomial expected running time on this distribution.
\end{enumerate}
\end{corollary}

\begin{proof}
In the first case, the center bound $A$ and noise level $\sigma$ of
Proposition~\ref{prop:rounded} equal $1$, the description length of the
rational data is polynomial in $n$ by the encoding hypothesis, and
$1/s_{\lambda_n}\le n^{d/2}$.
Proposition~\ref{prop:rounded} applies at the stated $b_n$.
In the second case $b_n=Cn$ satisfies \eqref{eq:admissible}.
Multiplying the objective by $2^{\nu_n+2b_n}$ gives the integer objective
$\Psi$ of Theorem~\ref{thm:window}, with the same maximizers.  Converting
its integer columns to dyadics shifts a binary point per coordinate.
The expected conversion cost is polynomial in $n$ by Gaussian tails and
the polynomial bound on $\nu_n$.  An optimizer exact on every rounded input with
polynomial expected bit time would therefore contradict Theorem~\ref{thm:window}.
\end{proof}

For example, keep $b_n=6n$.  With the same rounded columns,
$\lambda_n=n^{-2}$ admits expected polynomial bit time, and
$\lambda_n=2^{-13n}$ satisfies the hardness condition for all large $n$.
On the event $E_B$ from the proof of Theorem~\ref{thm:window}, the entire positive term is
smaller than the gap to the next squared integer residual.

\begin{table}[!htb]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{>{\raggedright}p{0.23\linewidth}>{\raggedright}p{0.32\linewidth}>{\raggedright\arraybackslash}p{0.35\linewidth}}
\toprule
Positive eigenvalue $\lambda_n$ &
Continuous columns (frontiers and real-RAM cone work) &
Rounded columns, $b_n=6n$ (exact Turing bit time)\\
\midrule
$\lambda_n\ge n^{-O(1)}$, including fixed $\lambda>0$ &
expected-polynomial work (Thm.~\ref{thm:poly-resolution}) &
expected-polynomial bit time (Cor.~\ref{cor:common-precision})\\
$\lambda_n=n^{-\omega(1)}$ with $\log(1/\lambda_n)=o(n)$ &
superpolynomial expected frontier, exponential rate zero (Thm.~\ref{thm:entropy}) &
open at this precision\\
$\lambda_n=e^{-\alpha n+o(n)}$, $\alpha>0$ &
frontier rate $\min\{\alpha/2,\log2\}$ (Thm.~\ref{thm:entropy}) &
conditional hardness for $\lambda_n=2^{-\nu_n}$ when
$\nu_n\ge12n+4\log_2n+3$ (Cor.~\ref{cor:common-precision}); open at this
precision for $\alpha<12\log2$\\
$\lambda_n=0$ & no improvement cones &
conditional hardness (Thm.~\ref{thm:concave-endpoint})\\
\bottomrule
\end{tabular}
\caption{The centered planar Gaussian model with target $1/4$.
The middle column concerns the specified cone method on continuous columns.
In the last column, the expected bit upper bound and the positive-curvature
conditional lower bound are the two parts of
Corollary~\ref{cor:common-precision}. At $\lambda_n=0$ the reduction of
Theorem~\ref{thm:concave-endpoint} can supply the unused first row
independently. Both conditional entries use Assumption~\ref{ass:vv} and
the finite-input conventions of Section~\ref{sec:conventions}.}
\label{tab:phase}
\end{table}

Corollary~\ref{cor:window-rates} gives hardness for a quasi-polynomially
small $\lambda_n$ at polylogarithmic precision.  At $b_n=6n$ that curvature
falls outside \eqref{eq:window-condition}, so the intermediate curvatures of
Table~\ref{tab:phase} remain open.

The lower bounds are also limited in strength.  On rounded inputs they exclude
only polynomial expected bit time, and an exponential lower bound would be
stronger.  For continuous columns it remains open whether every exact
algorithm requires exponential expected work at any scale where the frontier
entropy is positive.

\section{Related work}\label{sec:related}

Section~\ref{sec:intro-new} named the closest earlier theorem and the tools we
import.  This section places them among five lines of work and says how each
line meets our problem.  Fixed-rank quadratic optimization supplies the
worst case.  Smoothed analysis of exact nonlinear optimization contains the
closest earlier theorem.  Smoothed Pareto sets supply the probabilistic
input, and positive bases and Pareto programs supply the deterministic tools.
Subset Sum and number partitioning supply the hardness side.

\paragraph{Fixed-rank quadratic optimization.}
\citet{cela-klinz-meyer-2006} give pseudopolynomial algorithms for
constant-rank quadratic 0--1 programming, with explicit dependence on integral
factor magnitudes, and record weak NP-hardness at rank one through Subset Sum.
Proposition~\ref{prop:hard} adds the mixed-inertia baseline of this paper.
Positive-semidefinite fixed-rank maximization is solvable in polynomial time
by enumerating the vertices of the zonotope or of an equivalent arrangement
\citep{allemand-et-al-2001,ferrez-et-al-2005,karystinos-liavas-2010}.
Convex combinatorial optimization gives related projected-vertex algorithms
when edge directions are available \citep{onn-rothblum-2004}, and
\citet{scott-geunes-2025} treat fixed-rank quasiconcave minimization through
normal fans.  For an indefinite form, a maximizer need not be a vertex of the
zonotope, so vertex enumeration alone can miss it, as the three-column
example at the start of Section~\ref{sec:cones} shows.

Fixed-rank bipartite binary quadratic optimization is solvable in polynomial
time when its two blocks are independent \citep{punnen-et-al-2015}.
\citet{del-pia-2025} proves strong polynomiality for a factorized model with a
fixed number of blocks.  We found no reduction of the shared-variable
aggregate model to either result.  The natural attempt duplicates the $n$
variables and links each variable to its copy by an equality.  A quadratic
penalty for these $n$ equalities couples the two copies through a matrix of
rank $n$, so the rank is no longer fixed.  Recent preprints on the
rank-collapse principle and on QUBO with a fixed cardinality constraint stay
in the positive-semidefinite class
\citep{soltanalian-mousavi-2026,le-koch-2026}.  At unbounded rank, positive
semidefiniteness does not imply tractability.  Maximizing a graph Laplacian
quadratic over Boolean vectors is Max-Cut \citep{goemans-williamson-1995},
which is NP-hard \citep{garey-johnson-1979}.

\paragraph{Smoothed analysis of exact nonlinear optimization.}
The closest earlier smoothed-optimization theorem we found is that of
\citet{kelner-nikolova-2007}, and Section~\ref{sec:intro-new} gave the two
ways our setting differs from it.  The first difference decides the method.
A quasiconcave function attains its minimum over a polytope at a vertex.  When
the function has constant rank, it factors through a projection to a space of
constant dimension, so it suffices to search the vertices of the projected
polytope.  For indefinite $H$, the function $-f$ is generally not
quasiconcave, and a maximizer can lie off the vertices of the zonotope.  This
is why Section~\ref{sec:cones} replaces vertices by Pareto frontiers.  The
second difference is the kind of randomness.  Their perturbation acts on the
rank subspace, a point of a Grassmannian, whereas ours is independent Gaussian
noise on each factor column around an adversarial center.
\citet{blaeser-manthey-2015} develop smoothed polynomial time as a complexity
notion, and Definition~\ref{def:smoothed-p} adapts it to unit-cost real
arithmetic for one fixed form.

\paragraph{Smoothed Pareto sets.}
Our probabilistic input is the fixed-moment frontier theorem of
\citet{brunsch-roeglin-2015}, together with the sharper bicriteria integer
bound of \citet{beier-et-al-2023}.  The Brunsch--R\"oglin theorem has
predecessors in \citet{roeglin-teng-2009} and \citet{moitra-odonnell-2012}.
The framework does not solve the quadratic problem directly, for two reasons.
First, Brunsch and R\"oglin permit an arbitrary objective as one coordinate
of the dominance order.  With $f$ as that coordinate, adding an item changes
the coordinate by an amount that depends on the current aggregate, so the
item-by-item dynamic program has no additive update.  Second, the framework's
corollary for polynomial objectives perturbs monomial weights independently,
whereas all entries of $V^\top HV$ depend on the shared columns.
Lemma~\ref{lem:escape-cones} removes the first obstacle by replacing $f$ with
linear cone coordinates.  The covariance split \eqref{eq:covariance-split}
and truncation remove the second, by putting the Gaussian factor noise into
the independent-coefficient model of Brunsch and R\"oglin.  R\"oglin's
dissertation already contains a change-of-variables small-ball lemma for
random vectors with bounded joint densities \citep{roeglin-2008}, which
Appendix~\ref{app:blocks} adapts.

\paragraph{Positive bases, cone orders, and Pareto programs.}
Positive spanning sets go back at least to \citet{davis-1954}.
Derivative-free optimization uses them, with the cosine measure, to
guarantee an acute direction for every nonzero gradient
\citep{conn-et-al-2009,regis-2016}.  Cone-induced partial orders are standard
in vector optimization \citep{jahn-2004}, and label-setting Pareto dynamic
programs with dominance pruning are a common tool for multiobjective
knapsack problems \citep[see, e.g.,][]{bazgan-et-al-2009}.  Classical maxima
filtering is due to \citet{kung-luccio-preparata-1975}.

\paragraph{Subset Sum and number partitioning.}
Random subset sums can approach a fixed target to exponential accuracy
\citep{lueker-1998,da-cunha-et-al-2023}.  Random number partitioning has a
sharp phase transition \citep{borgs-chayes-pittel-2001,mertens-1998},
overlap-gap and low-degree obstructions for restricted classes of algorithms
\citep{gamarnik-kizildag-2023,mallarapu-sellke-2025}, and lattice-based
average-case hardness at the discrepancy scale \eqref{eq:vv-threshold}
\citep{vafa-vaikuntanathan-2025}.  We use the random-subset-sum theorem and
the lattice-based hardness as black boxes.

\section{Limitations and open problems}\label{sec:open}

The common-precision comparison leaves open how complexity depends on curvature between
its two regimes.  This section first states the limits of the models and of
the positive results, then says what Lean checks, and ends on that question
as its last open problem.

\paragraph{Models of computation.}
Corollary~\ref{cor:common-precision} gives an upper bound and a conditional
lower bound on the same rounded planar problem at linear precision.  It does
not locate where the complexity changes between the two bounds, and the last
open problem below returns to that gap.  The entropy and runtime laws
of Section~\ref{sec:shrinking} concern continuous Gaussian columns and the
two specified Pareto filters.  Extending those quantitative laws to rounded
columns would require controlling the frontier sizes at the chosen mesh.

\paragraph{Scope of the positive results.}
The expected-polynomial smoothing guarantees apply in fixed aggregate dimension with
independence across columns and polynomial bounds on the relevant scale parameters.  If
the running time $T$ satisfies $\E T\le P(n)$ for a polynomial $P$, Markov's
inequality gives
$\Prb(T>n^cP(n))\le n^{-c}$ for every fixed $c>0$ and $n\ge1$.  The
expectation bound alone leaves open whether $T=O(P(n))$ with high
probability.  We have not optimized the polynomial bounds.  The positive
results cover bounded integer variables only pseudopolynomially in
the box size (Remark~\ref{rem:pseudopoly}).

\paragraph{Formal verification.}
Appendix~\ref{app:verification} describes the Lean formalization, its
external hypotheses, and the companion files.

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{Rank-two encodings.}  Decide whether bounded rank-two instances
with noise only on the negative axis encode arbitrary Subset Sum by a
reduction that Corollary~\ref{cor:no-witness-reduction} does not exclude.
\item \emph{Complete antichains.}  Close the gap between entropy saturation
at $\alpha=\log4$ and the complete-antichain guarantee beyond $\alpha=\log9$.
\item \emph{Exact-cardinality layers.}  Prove the entropy law for layers with
$k_n/n\to\rho\in(0,1)$, with the binary entropy in place of $\log2$
(Section~\ref{sec:runtime}).
\item \emph{Fluctuations.}  Determine the centered fluctuations and the
polynomial prefactors of the frontier size and running time, and decide whether
the normalized logarithms satisfy a large-deviation principle.
\item \emph{Growing rank and inertia.}  Extend the results that use the
cone count, the witness bounds, or the aperture product to rank and inertia
that grow with $n$.  All three depend on fixed dimension, so each would need
a rank-dependent replacement.
\item \emph{Shared noise.}  Our results do not cover noise shared across
items, such as a perturbation of $H$ alone.
\item \emph{The middle window.} Fix linear precision $b_n=Cn$ for an
integer $C\ge6$. On centered Gaussian columns rounded at this precision,
Corollary~\ref{cor:common-precision} gives expected polynomial bit time
when $\lambda_n\ge n^{-d}$ for fixed $d$, and conditional hardness when
$\lambda_n=2^{-\nu_n}$ with $\nu_n\ge2Cn+4\log_2n+3$, under its encoding
and sampling hypotheses. Decide the complexity of exact optimization in the
window between these bounds, including superpolynomially small curvature
above the hardness range (Table~\ref{tab:phase}).

Separately, at admissible polylogarithmic precision
$b_n=\Theta((\log n)^{3+\delta})$, Theorem~\ref{thm:window} gives
conditional hardness at $\lambda_n=2^{-\Theta((\log n)^{3+\delta})}$ for
the schedules satisfying \eqref{eq:window-condition}. The rounded upper
bound of Proposition~\ref{prop:rounded} requires $b\ge6n$ for these
columns. On continuous centered Gaussian columns with
$\lambda_n=e^{-\alpha n+o(n)}$ and $\alpha>0$, can an exact
real-arithmetic algorithm beat the cone method's exponent
$\min\{\alpha/2,\log2\}$?
\end{enumerate}

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Continuous work moments and rounded bit complexity}\label{app:smoothing-proofs}

This appendix proves the continuous work bounds from
Section~\ref{sec:smoothing} and the rounded bit upper bound used in
Section~\ref{sec:concave}.
Appendix~\ref{app:main-proof} proves Theorem~\ref{thm:main} by covariance
splitting and extends the bound to every fixed moment of the work.
Appendix~\ref{app:uniform-box-proof} proves the theorem a second way, from the
uniform case of Theorem~\ref{thm:br} alone.  Appendix~\ref{app:rounded} proves
Proposition~\ref{prop:rounded}, the bit-cost bound for rounded inputs.

\subsection{Proof of Theorem~\ref{thm:main}}\label{app:main-proof}

The proof follows the three steps outlined in Section~\ref{sec:split}.  We
split each column's noise, truncate it on a likely event on which
Theorem~\ref{thm:br} applies conditionally to every frontier, and pay for the
unlikely complement with the exponential worst case.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Splitting.}  Fix one of the at most $r+1$ cones.  A transformed column
$U_i^{(j)}=B_j^{-1}V_i$ has Gaussian part with covariance
$\Sigma_j=\sigma^2B_j^{-1}B_j^{-\top}\succ0$, and its coordinates are in
general correlated.  Let $\delta_j=\frac12\lambda_{\min}(\Sigma_j)>0$.
Independently across columns, split each column's noise as in
\eqref{eq:covariance-split}, with every $Z_i$ independent of every $R_i$.
Conditional on all residuals $R_i$, the $nr$ scalar coordinates of the $Z_i$
are mutually independent.  This is the independence that
Theorem~\ref{thm:br} requires and that the coordinates of $B_j^{-1}G_i$ lack.

\emph{Truncation.}  Call the realization good if every nondegenerate
standardized coordinate of every $Z_i$ and $R_i$ has absolute value at most
$C\sqrt n$.  There are $O_r(n)$ such coordinates, so
\begin{equation}\label{eq:bad-event}
 \Prb(\text{bad})\le C_Hn\,e^{-C^2n/2}.
\end{equation}
Condition on residuals satisfying their truncation, and condition each scalar
$Z$-coordinate on its own interval.  These conditions factorize, so mutual
independence survives.  Each conditional density is a truncated Gaussian.  It
is therefore quasiconcave and bounded by $C_H/\sigma$.  Each scalar
coefficient is the sum of a transformed center coordinate, a fixed residual
coordinate, and a truncated Gaussian coordinate, so its magnitude is at most
$M=C_H(A+\sigma\sqrt n+1)$.  Divide every objective coordinate by $M$.
Positive coordinatewise scaling preserves dominance.  It puts all coefficients
in $[-1,1]$ and gives the density bound $\phi\le C_HM/\sigma$.

\emph{Frontier bounds.}  Consider any prefix family or count layer.  Its
retained labels are the distinct Pareto-optimal vectors of the $r$
transformed aggregate coordinates.  Theorem~\ref{thm:br} with $d=r$, $s=2$,
and $K=1$, together with the comparison $F\le N_g$ of Section~\ref{sec:br},
bounds the conditional second moment of their number by a polynomial in
$n,A,1/\sigma$, uniformly over the conditioned residuals.  Let $F_{j,t}$ and
$F_{j,t,h}$ be the frontier sizes, and write $T^{\mathrm{unres}}_j$ and
$T^{\mathrm{card}}_j$ for the work of the two recurrences in cone~$j$.  On
every realization, candidate generation followed by exhaustive filtering
gives
\begin{align*}
 T^{\mathrm{unres}}_j&\le C_r\sum_{t}(1+F_{j,t-1})^2,\\
 T^{\mathrm{card}}_j&\le C_r\sum_{t,h}
 (1+F_{j,t-1,h}+F_{j,t-1,h-1})^2.
\end{align*}
For each cone, sum over its $n$ unrestricted layers or $O(n^2)$ count
layers and average over the truncated residuals. This bounds the expected
contribution from that cone's good event by a polynomial. There are at most
$r+1$ cones.

\emph{Bad event.}  On the bad event the algorithm still terminates within
$O_r(n^2\,4^n)$ operations.  By \eqref{eq:bad-event}, its expected
contribution is at most $C_Hn\,e^{-C^2n/2}\cdot O_r(n^2\,4^n)$, which is
bounded once $C^2/2>\log4$.
\end{proof}

The same argument bounds every fixed moment of the work.  The rounding
analysis in Appendix~\ref{app:rounded} uses the second moment.

\begin{lemma}[Moments of the work]\label{lem:work-moments}
Under the hypotheses of Theorem~\ref{thm:main}, for every fixed positive
integer $m$,
$\E T^m\le\operatorname{poly}_{r,H,m}(n,A,1/\sigma)$.
\end{lemma}

\begin{proof}
On the good event, raise the filtering bound of the proof of
Theorem~\ref{thm:main} to the $m$th power.  The inequality
$(a_1+\cdots+a_q)^m\le q^{m-1}(a_1^m+\cdots+a_q^m)$ for nonnegative terms,
with $q$ the number of layers, moves the power inside the sum.  Then apply
Theorem~\ref{thm:br} with moment order $2m$.  On the bad event, raise
the exponential worst case to the $m$th power, and enlarge $C$ so that the
Gaussian tail pays for it.
\end{proof}

\subsection{A second proof using uniform boxes}\label{app:uniform-box-proof}

Theorem~\ref{thm:main} can also be proved with only the independent-uniform,
second-moment case of Theorem~\ref{thm:br}.  The idea is to translate the
Gaussian factors by a small random vector built from the cone's generators.
On a large box the translation changes the Gaussian density by at most a
factor of~$e$, and in the cone's coordinates it contributes independent
uniform coefficients.  Lean checks both this proof and the
covariance-splitting proof of Appendix~\ref{app:main-proof}; this one imports
only the uniform case.

Fix a cone with generator matrix $B$ and use the
supremum norm and its induced operator norm. Put $\Gamma=\Gamma_0+n+A+1/\sigma$,
where $\Gamma_0$ exceeds $10$, $r$, and the norms of all cone matrices and
their inverses. Write $x\in\R^{nr}$ for the array of independent
standard Gaussian factor coordinates, with density $p$. For one prefix
family or count layer, let $Q(x)$ be the squared number of Pareto-optimal
selections after appending the injective ranking $g$ of
Section~\ref{sec:br}.  As in that section, the $g$-maximal selection
attaining each distinct maximal aggregate is Pareto optimal for the enlarged
objective family, so $Q$ bounds the squared frontier size even when several
selections share an aggregate.

Let $y$ have independent uniform coordinates on $[0,1]$. Group the
coordinates by column and set $v_i=\Gamma^{-5}By_i$. Then
$\|v\|_\infty\le\Gamma^{-4}$. For $\|x\|_\infty\le4\Gamma$, expanding the
Gaussian exponent gives
\[
 \log\frac{p(x)}{p(x-v)}
   =-x^\top v+\tfrac12\|v\|_2^2
   \le nr(4\Gamma+1)\Gamma^{-4}\le1.
\]
Substitute $x=z+v$ and average over $y$.  Because $\|v\|_\infty\le1$, the
new variable $z$ lies in the box $\|z\|_\infty\le4\Gamma+1$, and Tonelli's
theorem gives
\[
 \int_{\|x\|_\infty\le4\Gamma} Q(x)p(x)\,dx
 \le e\int_{\|z\|_\infty\le4\Gamma+1}p(z)\,\E_y Q(z+v)\,dz .
\]

For fixed $z$ in the larger box, each transformed column equals
$B^{-1}(a_i+\sigma z_i)+\sigma\Gamma^{-5}y_i$. Its scalar coefficients
are independent uniforms of width $\delta=\sigma\Gamma^{-5}$, with left
endpoints of magnitude at most $8\Gamma^2$. Division by $8\Gamma^2+\delta$
preserves all Pareto comparisons and gives densities bounded by
$1+8\Gamma^2/\delta$ on $[-1,1]$. Theorem~\ref{thm:br} now bounds the inner
expectation by a polynomial in $\Gamma$, uniformly over $z$.

On the complementary event, $Q\le4^n$. The Gaussian moment-generating
function at $1$ and $-1$ gives
$\Prb(\|x\|_\infty>4\Gamma)\le2nr\exp(1/2-4\Gamma)$, so the complement
contributes at most $2nr$. Summing
the resulting second-moment bounds over the parent frontiers pays for
every ordered candidate comparison in either recurrence.

\subsection{Turing bit complexity after rounding}\label{app:rounded}

We now work in the rounded model of Section~\ref{sec:model}.  The algorithm
receives the rounded instance, whose columns are $\rnd_b(V_i)$, with
$\rnd_b$ applied to each coordinate of $V_i=a_i+\sigma G_i$.  We count the
bit operations of a Turing machine on it.  Let $D$ denote the binary
description length of the deterministic rational data, including the form
and affine term.

\begin{proposition}[Turing bit complexity on rounded inputs]\label{prop:rounded}
Fix $r$ and a rational $H$ with a positive eigenvalue.  For
$b\ge 6n+\lceil\log_2(1/\sigma)\rceil$, the cone method solves the rounded
instance exactly over the cube or an exact-cardinality layer in expected
$\operatorname{poly}_{r,H}(n,b,D,A,1/\sigma)$ bit operations.
For $H_\lambda=\operatorname{diag}(\lambda,-1)$ with rational $\lambda>0$
given as input, the bound is
$\operatorname{poly}(n,b,D,A,1/\sigma,1/s_\lambda)$, where
$s_\lambda=\min\{1,\sqrt{\lambda}\}$ and the polynomial is independent of
$\lambda$.
\end{proposition}

\begin{proof}
The proof fixes rational cones and then takes three steps.  Rounding at this
precision rarely changes the sign of a dominance comparison, however narrow
the cone.  The work on the continuous columns has a polynomially bounded
second moment.  When no sign changes, the rounded run repeats the continuous
run, and Cauchy--Schwarz combines its work with the bit cost of each
operation.

\emph{Rational cones.}
For fixed $H$, choose linearly independent rational generators inside the
open $\eta$-neighborhoods used in the proof of
Lemma~\ref{lem:escape-cones}; such generators exist because rational vectors
are dense.  Fix the resulting cone matrices.  That proof does not use the
unit length of the generators, so the rational cones still have the
property stated in the lemma.  In the planar
case choose the least integer $k\ge0$ with $2^{-2k}\le\lambda$ and put
$t=2^{-k}$.  Then $s_\lambda/2<t\le s_\lambda$.  Comparisons with the
numerator and denominator of $\lambda$ find $k$ in polynomial bit time in
$D$.  Use the rational matrices of Lemma~\ref{lem:three-cones} at parameter
$t^2$.  By Lemma~\ref{lem:three-cones}, every nonzero linear functional is
positive on all nonzero vectors of one of these cones.  Every nonzero vector
$v$ in them satisfies $v^\top H_{t^2}v>0$, and hence $v^\top H_\lambda v>0$
because $\lambda\ge t^2$.  Their entries and inverse entries have $O(1+k)$
bits.

\emph{Comparison signs.}
Fix a nonzero row $u$ of one of these inverse cone matrices and a nonzero
difference $\Delta\in\{-1,0,1\}^n$ of two selections.  Write
$h=\|\Delta\|_0$ for its number of nonzero entries.  Before rounding,
$u^\top V\Delta$ is Gaussian with standard deviation
$\sigma\sqrt h\,\|u\|_2$.  Since $\rnd_b$ changes each coordinate by at most
$2^{-b-1}$, coordinatewise rounding moves it by at most $2^{-b-1}h\|u\|_1$.  The sign can change, or a
new tie appear, only if $u^\top V\Delta$ lies within this displacement of
zero.  Twice the displacement times the maximum Gaussian density therefore
bounds the probability of such a change by
\[
 \frac{2^{-b}\sqrt h}{\sigma\sqrt{2\pi}}\,
 \frac{\|u\|_1}{\|u\|_2}
 \le \frac{2^{-b}\sqrt{rh}}{\sigma\sqrt{2\pi}} .
\]
Thus the scale of $u$ cancels even for a narrow cone.  A difference of two
prefix selections, padded with zeros to length $n$, has the same form, so
the bound covers every prefix and every count layer.  A union bound over
fewer than $3^n$ differences and at most $r(r+1)$ rows gives
\begin{equation}\label{eq:rounded-signs}
 \Prb(\text{some comparison sign changes})
 \le C_r\sqrt n\,3^n2^{-b}/\sigma .
\end{equation}

\emph{Continuous work.}
Let $W$ count candidate records and ordered candidate pairs in all layers of
exhaustive filtering on the continuous columns, including a unit of work per
layer.  For fixed $H$, Lemma~\ref{lem:work-moments} bounds $\E W^2$.  Its
proof applies to these cones, because it uses only that the cone matrices
are fixed and nonsingular, and $W$ is at most a constant times the running
time.  For the
planar rational cones, the proof of Theorem~\ref{thm:poly-resolution} gives
a conditional density bound $C(1+A/\sigma+\sqrt n)/t$ on its truncation
event.  Apply Theorem~\ref{thm:br} with moment order four to each frontier.
For the layer costs $w_1,\ldots,w_q$, each bounded by a constant times the
square of one plus the sizes of its parent frontiers, use
$(w_1+\cdots+w_q)^2\le q(w_1^2+\cdots+w_q^2)$, with $q=O(n^2)$.  This bounds
$\E W^2$ by a polynomial in $n,A,1/\sigma,1/t$ on that event.  The
complement costs at most $O(n^4 16^n)$ in squared work, which the Gaussian
tail absorbs on increasing the truncation constant.  The count $W$ depends
on the input only through the cone matrices and the columns, so the same
count is defined on the rounded columns.

\emph{Bit cost on the rounded input.}
Write $\widehat W$ for the same count after rounding.  When all comparison signs agree,
the two programs make the same dominance
and equality decisions and process the same number of records in every
layer. Hence $\widehat W=W$.  On every input $\widehat W\le C_r n^2 4^n$.
Bounding $\widehat W^2$ by $C_r^2n^416^n$ on the event in
\eqref{eq:rounded-signs}, and using $2^{-b}\le2^{-6n}\sigma$, gives
\[
 \E\widehat W^2
 \le \E W^2+C_r n^{9/2}48^n2^{-b}/\sigma
 \le \E W^2+C_r n^{9/2}(3/4)^n .
\]
Exactness on every input follows separately from
Proposition~\ref{prop:dp-exact}, applied to the rounded columns.  The
algorithm's terminal comparison evaluates the original rational objective on
those columns, so it remains exact when rounding creates ties.

Store each label as an integer aggregate in units of $2^{-b}$ and a witness
of at most $n$ bits.  Clear the denominators of each cone row once before
testing dominance.  Let $L$ be the maximum bit length of an integer part of
a rounded coordinate.  The entries of an aggregate have
$O(b+L+\log(n+1))$ bits.  Row comparisons and terminal quadratic scores
then cost polynomially many bit operations in $n,b,D,L$ and the cone
description length.  We implement exhaustive filtering on tapes by
scanning a copy of the candidate list once per candidate, with the same
polynomial overhead per pair.  Since $\sigma\le1$, the Gaussian tail gives
polynomial bounds in $n$ and $1+\log(1+A)$ for every fixed moment of $L$.
Cauchy--Schwarz bounds the expected product of this bit overhead and
$\widehat W$ by the stated polynomials.
\end{proof}

\section{Independent vector blocks and integer boxes}\label{app:blocks}

This appendix removes the Gaussian component from Theorem~\ref{thm:main} and
extends the cone method to bounded integer variables.
Only whole columns need to be independent.  The coordinates of one column may
depend on each other arbitrarily, provided the column has bounded support and
a bounded joint density.

For integer variables $0\le x_i\le U_i$, the cone method keeps the layers of
Section~\ref{sec:dp} and branches on every digit $b=0,\ldots,U_t$ of the next
variable.  Write $\mathsf B_j$ for the generator matrix of cone $j$, called
$B_j$ in Section~\ref{sec:dp}, since the letter $B$ now bounds the support.
With $P_0=P_{0,0}=\{0\}$ and empty undefined layers, the recurrences become
\[
 P_t=\Max\Bigl(\bigcup_{b=0}^{U_t}\bigl(P_{t-1}+b\mathsf B_j^{-1}V_t\bigr)\Bigr),
 \qquad
 P_{t,h}=\Max\Bigl(\bigcup_{b=0}^{U_t}\bigl(P_{t-1,h-b}+b\mathsf B_j^{-1}V_t\bigr)\Bigr).
\]
For $U_t=1$ they are \eqref{eq:dp-binary} and \eqref{eq:dp-cardinality}.
Exhaustive filtering implements $\Max$ by comparing every pair of candidates,
as before.

\begin{theorem}[Bounded-density factor smoothing]\label{thm:block-runtime}
Fix $r$ and $H$ with $\lambda_{\max}(H)>0$, and $B,L>0$.  Suppose the columns
$V_1,\ldots,V_n$ are independent, each supported in $[-B,B]^r$ with joint
density at most $L$.  The cone method is exact on every
realization, and its expected running time is polynomial in $n,B,L$ for
unrestricted and exact-cardinality binary optimization, and polynomial in
$n,U,B,L$ for integer variables $0\le x_i\le U_i\le U$, with or without
a prescribed total $\sum_i x_i$. Work is counted in unit-cost real arithmetic.
\end{theorem}

Theorem~\ref{thm:br} needs all scalar coefficients to be independent, so it
does not apply when the coordinates of a column are dependent.
The proof composes the Brunsch--R\"oglin witness certificates with a density
bound for complete blocks, in three steps.  Lemma~\ref{lem:block-density}
bounds the probability that an integer change of variables of independent
blocks sends some outputs into a small box chosen from the others.
Lemma~\ref{lem:block-certificates} shows that the Brunsch--R\"oglin
certificates touch the coefficients only in whole columns.
Theorem~\ref{thm:block-pareto} combines
the two into a moment bound, from which Theorem~\ref{thm:block-runtime}
follows.  The appendix ends with the Gaussian extension to integer boxes and
an example in which the cone method's frontier grows linearly in the box size.

For the first step, let $p,d,K\ge1$ and $0\le k\le pd$ be integers.  Let
$X_1,\ldots,X_p$ be independent random vectors in $\R^d$, each supported in
$[-B,B]^d$ with joint density at most $L$, and concatenate them as
$X\in\R^{pd}$.  Let $\mathsf A\in\Z^{pd\times pd}$ be nonsingular with entries
of absolute value at most $K$, and write $\mathsf AX=(Y,Z)$ with
$Z\in\R^k$.

\begin{lemma}[Adaptive block-density bound]\label{lem:block-density}
For $\varepsilon>0$, let $\mathcal C(y)$ be an axis-parallel $k$-box of
side $\varepsilon$ whose lower corner is a measurable function of $y$. Then
\[
 \Prb\{Z\in\mathcal C(Y)\}\le L^p(2pdKB)^{pd-k}\varepsilon^k.
\]
\end{lemma}

\begin{proof}
We adapt the change-of-variables estimate of
\citet[Lemma~B.3.1]{roeglin-2008} to boxes that move with $y$.
The density of $X$ is a product of $p$ block densities and is at most $L^p$.
An invertible integer matrix has $|\det\mathsf A|\ge1$, so $\mathsf AX$ also
has density at most $L^p$, and each of its coordinates lies in
$[-pdKB,pdKB]$.  Integrate first over the box $\mathcal C(y)$ and then over
$y$.  For each fixed $y$, the box has volume $\varepsilon^k$ wherever its
lower corner lies, so the inner integral is at most $L^p\varepsilon^k$.  The
vector $y$ ranges over a cube of side $2pdKB$ in $\R^{pd-k}$, which gives the
bound.  The same bound holds if the
corner also uses independent exterior data, by integrating over those data.
\end{proof}

For the second step, we recall how \citet{brunsch-roeglin-2015} bound the
moments of the number of Pareto optima, and we check that their argument
touches the coefficients only in whole columns.  Fix positive integers
$c,d,K$, a feasible set
$\mathcal S\subseteq\{0,\ldots,K\}^n$ with $n\ge c(d+1)$, and put
$p=c(d+1)$ and $\gamma=pd$.

We call the elements of $\{0,\ldots,K\}^n$ \emph{words}.  For $K=1$ they are
the strings of Section~\ref{sec:introduction}.  Call an input
\emph{separated at mesh $\varepsilon$} if, in each of the $d$ random
objectives, any two distinct words take values more than $\varepsilon$ apart.
The argument assigns each ordered $c$-tuple of Pareto optima a certificate,
which is a short record of variable indices and of integers in
$\{0,\ldots,K\}$, called letters.  Given the certificate, an integer change of
coordinates turns the selected coefficients into revealed and hidden outputs.
On a separated input, the revealed outputs and the coefficients outside the
selected columns determine the tuple.  The certificate succeeds only if the
hidden outputs fall in short intervals fixed by the revealed data.

\begin{lemma}[Certificates select complete blocks]
\label{lem:block-certificates}
Every Brunsch--R\"oglin certificate for a $c$-tuple of Pareto optima with $d$
random objectives selects $p$ complete variable indices, and there are at
most $(K+1)^{c^2(d+1)^2}n^{cd}$ certificates. Fix a certificate, its target
boxes and all coefficients outside its selected indices. There is a
nonsingular integer change of coordinates on the $\gamma$ selected
coefficients with entries bounded by $K$. On the separation event, its
$\gamma-cd$ revealed outputs suffice for witness reconstruction. For the
certificate to succeed, the remaining $cd$ outputs must lie in intervals of
length $\varepsilon$ determined by the revealed data.
\end{lemma}

\begin{proof}
As in Section~\ref{sec:br}, numbers refer to the arXiv version of
\citet{brunsch-roeglin-2015}.
Definition~22 adds $d+1$ distinct indices
per call. The last is the least unused index (Definition~12), so only $cd$
indices and $p^2$ letters in $\{0,\ldots,K\}$ need to be recorded
(Lemma~25). Equation~(1) determines each shift from the stage-zero letters
and that call's padding index. Fix the certificate before revealing any coefficients.

We now build, for each objective $j\in[d]$, a nonsingular $p\times p$ integer
matrix $Q'_j$ that maps the selected coefficients of objective $j$ to its
revealed and hidden outputs.
For call $\ell$, let $p^{(\ell,t)}$ denote the selected letters at stage $t$
minus that call's shift. For objective $j\in[d]$, equation~(2) of
\citet{brunsch-roeglin-2015} reveals the columns $p^{(\ell,t)}$ for $t\ge j$
and $p^{(\ell,s)}-p^{(\ell,j-1)}$ for $s<j-1$.
Complete them with $p^{(\ell,0)}$, the returned word's shifted pattern.
Here the proof of Corollary~26 (p.~29) prints $p^{(\ell,j)}$, which would
duplicate a revealed column.  We follow Lemma~20, which uses $p^{(\ell,0)}$.
For $j>1$, the stage-zero difference recovers $p^{(\ell,j-1)}$ once
$p^{(\ell,0)}$ is known. For $j=1$ that column is already the completion.
Thus the completed columns span all the raw stage columns.  By Lemma~19, the
raw stage columns of all calls, taken in creation order, form a triangular
matrix with nonzero diagonal.  The matrix $Q'_j$ of completed columns is
therefore nonsingular.
Its entries, including differences in which the shift cancels, have magnitude
at most $K$.

Group the inputs of $\operatorname{diag}(Q'_1,\ldots,Q'_d)$ by item and
place the $cd$ stage-zero outputs last.  Let $\mathsf A$ be the transpose of
the resulting matrix; transposing converts the source's row-vector convention
to the form $\mathsf AX$ of Lemma~\ref{lem:block-density}.  Lemma~18
reconstructs each word from the exterior coefficients and the revealed
outputs by finite comparisons with fixed
tie-breaking. Its shifted score is the corresponding hidden output plus
the exterior contribution of that word. Subtracting this contribution from
the prescribed box corner gives the required measurable interval. Since the
indices were fixed first, Lemma~\ref{lem:block-density} applies to independent
whole columns.
\end{proof}

\begin{theorem}[Block-smoothed Pareto moments]\label{thm:block-pareto}
Let $\mathcal S\subseteq\{0,\ldots,K\}^n$ and $g:\mathcal S\to\R$ be arbitrary, with $n\ge0$ and $c,d,K\ge1$. Let $V_1,\ldots,V_n$ be independent
random vectors in $\R^d$, supported in $[-B,B]^d$ with joint densities at most
$L$.  Let $N$ count Pareto optima for the $d$ objectives
$x\mapsto\sum_ix_iV_i$ together with $g$.  Then
\[
 \E N^c\le C_{c,d}(K+1)^{c^2(d+1)^2+cd(d+1)}(n+1)^{2cd}(B+1)^{cd(d+1)}
 (L+1)^{c(d+1)}.
\]
\end{theorem}

\begin{proof}
For distinct words $x,y$, equality in any one random objective defines a
proper hyperplane in the coefficient space. The product of the column laws
is absolutely continuous, and there are finitely many comparisons. Thus,
almost surely, the input is separated at mesh $1/h$ for every sufficiently
large integer $h$. On these inputs, breaking ties in $g$ by a fixed word order
makes $g$ injective, as the reconstruction requires, and preserves every
original Pareto optimum.

Set $p=c(d+1)$ and $R=nK\lceil B\rceil$. Suppose $n\ge p$. On an input
separated at mesh $1/h$, the reconstruction in
\citet[Definition~22 and proof of Corollary~23]{brunsch-roeglin-2015}
assigns each ordered $c$-tuple of Pareto optima a certificate and one box per
word. The tuple may repeat a word. To use the normalized grid of that proof,
divide $V$ and the mesh by the same integer $D>B$. All random comparisons
and box indices are preserved, and the new mesh is $1/(Dh)$.
The decoder returns one tuple for each
certificate and box choice, so different tuples receive different choices.
Each coordinate of a shifted word lies between $-K$ and $K$, giving shifted
scores in $[-R,R]$. At mesh $1/h$, at most $2(R+1)h$ intervals of the form
$(j/h,(j+1)/h]$ suffice per coordinate, including both endpoints.

Sum the success indicators over certificates and box choices.  On an input
separated at mesh $1/h$, this sum is at least $N^c$.
Lemma~\ref{lem:block-certificates} bounds the number of certificates by
$(K+1)^{p^2}n^{cd}$, and the grid gives at most $[2(R+1)h]^{cd}$ box choices.
Fix a certificate and a box choice, and condition on the coefficients outside
the selected columns.  They are independent of the selected columns.  By
Lemma~\ref{lem:block-certificates}, success places the $cd$ hidden outputs in
intervals of length $1/h$ determined by the revealed data, so
Lemma~\ref{lem:block-density}, with $k=cd$ and $\varepsilon=1/h$, bounds the
success probability by $L^p(2pdKB)^{cd^2}h^{-cd}$.  The factor $h^{cd}$ from
the grid count cancels.  The variable equal to $N^c$ on inputs separated at
mesh $1/h$, and to $0$ otherwise, is at most $|\mathcal S|^c$.  It equals
$N^c$ for all large $h$ almost surely, so dominated convergence gives
\[
 \E N^c\le (K+1)^{p^2}n^{cd}[2(R+1)]^{cd}L^p(2pdKB)^{cd^2}.
\]
Use $R+1\le(n+1)(K+1)(B+1)$ to obtain the stated exponents, with
$C_{c,d}=2^{cd}(2pd)^{cd^2}$. For $n<p$,
including $n=0$, the deterministic bound $N^c\le(K+1)^{nc}$ suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:block-runtime}]
Exactness holds on every input.  Dominance
persists under each common digit translation, so pruning preserves each
layer's maximal aggregates. The escape-cone argument of
Proposition~\ref{prop:dp-exact} therefore retains every optimizing aggregate
in a terminal frontier.

In the coordinates $\mathsf B_j^{-1}V_i$ of cone $j$, each column is
supported in a cube of half-width at most
$\|\mathsf B_j^{-1}\|_{\infty\to\infty}B$ and has joint
density at most $|\det\mathsf B_j|L$. These bounds also hold after sign reversal,
so Theorem~\ref{thm:block-pareto}, stated for minimization, bounds the
maximal labels used by the program. Each prefix and prescribed-total slice
is a fixed feasible set. Let $M$ be the largest bound that
Theorem~\ref{thm:block-pareto} gives over the cones and prefixes, with $c=2$,
$d=r$, $K=\max\{1,U\}$, and the support and density bounds above.

To fill a layer, the program translates the predecessor frontier by
$b\mathsf B_j^{-1}V_i$ for each digit $b=0,\ldots,U_i$. For a prescribed total $h$, read
the predecessor at $h-b$. An unattainable total has no labels.
Let $N_b$ be the number of labels read and $m=\sum_b N_b$ the number of
records generated, including duplicates. Exhaustive filtering compares at
most $m^2$ ordered pairs. Cauchy--Schwarz gives
$m^2\le(U+1)\sum_b N_b^2$, hence $\E m^2\le(U+1)^2 M$.
This estimate permits dependence among all predecessor frontiers.
Including digit enumeration, record generation and terminal scoring with
predecessor pointers, the expected work per layer is
$O_r(U+1+(U+1)^2(1+M))$.

There are at most $(r+1)(n+1)$ layers without a total and
$(r+1)(n+1)(nU+1)$ with one. Summing their costs gives the claimed
polynomial for fixed $H,r$. Taking $U=1$ gives both binary programs.
\end{proof}

Gaussian columns have unbounded support, so Theorem~\ref{thm:block-runtime}
applies to them only after truncation.  Take $V_i=a_i+\sigma G_i$ as in
\eqref{eq:smoothing-model}, with integer variables $0\le x_i\le U_i\le U$.
Let $W=(U+1)^{2n}$ and set $\zeta=\sqrt{2\log(4(r+1)W)}$.  A given column
falls outside $[-A-\sigma\zeta,A+\sigma\zeta]^r$ with probability at most
$1/(2W)$ by the Gaussian tail bound and a union bound over its $r$
coordinates.
Conditioning each column to lie in this box preserves independence across
items and at most doubles each joint density, giving a bound of
$2\sigma^{-r}$. Theorem~\ref{thm:block-runtime}, with $B=A+\sigma\zeta$ and
$L=2\sigma^{-r}$, bounds the expected work conditional on all columns lying
in the box. The probability that
any column leaves it is at most $n/(2W)$, and even then the work is at most
$\operatorname{poly}_r(n,U)W$, because every frontier has at most $(U+1)^n$
labels.
Thus the expected real-arithmetic work under the original Gaussian law is
$((n+1)(U+1)(A+1)/\sigma)^{O_{r,H}(1)}$ for $0<\sigma\le1$.

\begin{remark}[Pseudopolynomial dependence]\label{rem:pseudopoly}
The dependence on $U$ cannot be improved to $\log U$ by the cone method.  Let
$H=\operatorname{diag}(1,-1)$, take one column with center $a_1=(0,1)^\top$,
and let $0\le x_1\le U$.  Every column $v$ with $|v_1|<|v_2|$ gives negative curvature
on every nonzero feasible step. Hence all $U+1$ aggregates survive in every
positive-curvature cone order. For $v=(\sigma Z_1,1+\sigma Z_2)$ with
independent standard Gaussians $Z_1,Z_2$, the event
$0<Z_1<1<Z_2<2$ ensures $|v_1|<|v_2|$ at every $\sigma\ge0$. Its probability
$\theta>0$ is independent of $U$ and $\sigma$, so the expected size of each
unrestricted terminal frontier is at least $\theta(U+1)$. Writing $x_1$ in
binary would replace one item by several whose columns are proportional copies
of one random column.  These columns are not independent, so the binary case
of Theorem~\ref{thm:block-runtime} does not apply to them.
\end{remark}

\section{Proofs for Section~\ref{sec:directions}}\label{app:directions-proofs}

This appendix proves the results of Section~\ref{sec:directions}.
Appendix~\ref{app:one-direction} proves the algorithm for one positive
direction.  Appendix~\ref{app:rp} turns an exact solver with polynomial
expected running time into an $\mathrm{RP}$ algorithm, and fixes the Subset
Sum core of the reductions.  Appendices~\ref{app:flat}
and~\ref{app:negative} treat flat and negative directions.  The algorithms
count real-arithmetic operations, and the reductions count Turing steps on
rounded inputs.

\subsection{One noisy positive direction}\label{app:one-direction}

We use the notation of \eqref{eq:one-direction-objective}.  The proof builds
the bins, handles a rare fallback, fixes a grid of slopes, and shows that
every optimum is a near-winner for some slope.  It then defines the prefix
lists and bounds their expected size.

\begin{proof}[Proof of Theorem~\ref{thm:one-direction}]
\emph{Bins.}  Put $\delta=\sigma/n$ and
$K=\max\{1,\lceil8d\Lambda n^4/(\lambda\sigma^2)\rceil\}$.  Round each $Kw_i$
to a nearest integer vector $\bar w_i$, breaking ties consistently.  Give a
prefix or string $x$ the bin key $\sum_i\bar w_ix_i\in\Z^d$.  There are at most
$(2nK+1)^d$ keys per prefix length.  Each coordinate of
$W(x)-\sum_i\bar w_ix_i/K$ has magnitude at most $n/(2K)$.  Two strings in the
same bin therefore satisfy $\|W(x)-W(y)\|\le\sqrt d\,n/K$.  Every string
also satisfies $\|W(x)\|\le\sqrt d\,n$, because $w_i\in[-1,1]^d$.  Since
$W(x)^\top H_\perp W(x)-W(y)^\top H_\perp W(y)
=(W(x)-W(y))^\top H_\perp(W(x)+W(y))$, their transverse quadratic values
differ by at most
\[
 \varepsilon=\frac{2d\Lambda n^2}K\le\frac{\lambda\delta^2}4,
\]
where the last inequality follows from the choice of $K$.
If $d=0$, use a single bin and $\varepsilon=0$.  Rounding determines only the
bins.  The algorithm computes every score below on the original data.

\emph{Fallback.}  If some realized $|\mu_i+\sigma G_i|$ exceeds $M+n\sigma$,
enumerate all strings.  This event has probability at most
$2ne^{-n^2/2}$, and enumeration costs $2^n$ times a polynomial in $n$, so
the fallback contributes $O(1)$ to the expected work.
Otherwise $|Y(x)|\le\bar Y:=n(M+n\sigma)$ for every $x$.

\emph{Slopes.}  Put $h=\lambda\delta$.  Start from the deterministic slopes
$\omega+jh$ with $|j|\le\lceil2\lambda\bar Y/h\rceil+1$.  A slope near zero
would leave too little noise in the score for
Lemma~\ref{lem:near-winners}.  Discard the slopes of absolute value below
$h/2$, and add $\pm h/2$.  The retained set has
$O(1+n^2(M/\sigma+n))$ slopes, each of absolute value at least $h/2$.  Let
$\psi(x)=2\lambda Y(x)+\omega$ be the derivative of $F$ with respect to $Y$.
It lies within $h/2$ of a retained slope.  Indeed, its nearest original slope
is within $h/2$.  If that slope was discarded, then $|\psi(x)|<h$, and one of
$\pm h/2$ is within $h/2$.

\emph{Every optimum is a near-winner for some slope.}  Let $x$ be a global
maximizer, and choose a retained slope $t$ with $|\psi(x)-t|\le h/2$.  Let
$y$ be any string in the terminal bin of $x$.  With $\Delta=Y(y)-Y(x)$ and
$L_t(z)=c^\top z+tY(z)$,
\begin{align*}
 0\ge F(y)-F(x)
 &=c^\top(y-x)+\psi(x)\Delta+\lambda\Delta^2
   +\bigl[W^\top H_\perp W\bigr]_x^y\\
 &\ge L_t(y)-L_t(x)-\tfrac h2|\Delta|+\lambda\Delta^2-\varepsilon
 \ \ge\ L_t(y)-L_t(x)-\frac{h^2}{16\lambda}-\varepsilon.
\end{align*}
The last step minimizes $\lambda\Delta^2-\frac h2|\Delta|$ over $\Delta$.
Since $h^2/(16\lambda)+\varepsilon\le5\lambda\delta^2/16$, the maximizer is
within $\eta:=\lambda\delta^2/2$ of the largest value of $L_t$ on its bin.
This inequality is the quantitative form of Figure~\ref{fig:bin-slope}.

\emph{Prefix lists.}  For each retained slope $t$, process items in order.
At prefix length $\tau$ and key $k$, the \emph{group} consists of all
prefixes of length $\tau$ with key $k$.  Its list contains each prefix in the
group whose value of $L_t$ is within $\eta$ of the group's best value.  To
form the next layer, generate both children of every listed prefix and group
them by key.  Keep the children within $\eta$ of the best generated value in
their group.  By induction on $\tau$, the kept children are exactly the lists
of the next layer.  The inductive step rests on one observation.  If a child,
formed by appending one bit to a parent prefix, is within some tolerance of
its group's best value, then the parent was within the same tolerance of its
own group's best.  Otherwise a better prefix in the parent's group, extended
by the same bit, would lie in the child's group and beat the child by more
than that tolerance.  With tolerance zero, the observation shows that each
group's best prefix is generated, so the best generated value is the group's
true best.  With tolerance $\eta$, it shows that every member of the list is
generated.  Finally, the algorithm evaluates $F$ on every terminal string in
every list for every slope, and returns the best.  By the near-winner step
and the exactness of the lists, every global maximizer lies in some terminal
list, so the returned string is a global maximizer.

\emph{Expected work.}  For a fixed slope $t$, prefix length $\tau$, and key
$k$, the family of prefixes with that key is determined before the Gaussian
draws.  The score $L_t$ has independent Gaussian item coefficients
$c_i+t(\mu_i+\sigma G_i)$ with standard deviation $|t|\sigma$.  The
tolerance satisfies
$\eta/(|t|\sigma)\le(\lambda\delta^2/2)/(h\sigma/2)=1/n\le1/\tau$, so
Lemma~\ref{lem:near-winners} with $m=\tau$ bounds the expected list size by
$e^{\sqrt{2/\pi}}$.  On the non-fallback event, the work is at most a
polynomial overhead per key and per generated record.  The lists are defined
on every realization, so their unconditional expected sizes bound the work on
the non-fallback event.  We never condition the Gaussian law.  Summing over
the polynomially many slopes, prefix lengths, and keys gives the claimed
bound.
\end{proof}

One might try to replace the bins by Pareto pruning, as in the product
example of Section~\ref{sec:flat-margin}.  Coordinatewise dominance in the
deterministic coordinates cannot replace them, because such pruning can
retain every string.  Take $w_i=(2^{-i},-2^{-i})$ and add $2^{-n-1}$ to the
second coordinate of $w_1$.  Distinct first-coordinate subset sums differ by
at least $2^{-n}$, and the second coordinate reverses their order.  All $2^n$
subsets are therefore mutually incomparable in the coordinatewise order of
$W$.  The bins avoid this failure because they compare strings only with the
same rounded transverse aggregate.

\begin{remark}[Other positive directions and singular noise]
\label{rem:other-directions}
The eigenvector assumption only simplifies notation.  For a unit $e$ with
$e^\top He=\lambda>0$, write $H=\bigl(\begin{smallmatrix}\lambda&b^\top\\
b&H_\perp\end{smallmatrix}\bigr)$ in orthonormal coordinates with first axis
$e$.  Completing the square replaces $Y$ by $Y+b^\top W/\lambda$ and
$H_\perp$ by $H_\perp-bb^\top/\lambda$.  The substitution changes only
deterministic column means, the transverse quadratic, and deterministic linear
terms.  The scalar noises keep their law, so Theorem~\ref{thm:one-direction}
applies with the new scale bounds.

The same proof also covers independent columns with
arbitrary Gaussian covariances $\Sigma_i\succeq\sigma^2ee^\top$, including
singular ones. Let $v_i$ be the observed column, write
$y_i=e^\top Hv_i/\lambda$, and put $u_i=v_i-y_i e$. Since $e^\top Hu_i=0$,
these are the axial and transverse coordinates of the completed square.
They can be computed directly from the input.

To bound the work, write $v_i$ in law as $r_i+\sigma G_i e$, where the
$r_i$ have the original means and covariances $\Sigma_i-\sigma^2ee^\top$
and are independent of all the $G_i$. Conditional on the $r_i$, every $u_i$
is fixed and $y_i=e^\top Hr_i/\lambda+\sigma G_i$. Each bin is therefore
fixed and Lemma~\ref{lem:near-winners} bounds each prefix list at each fixed
slope. To set the grid before seeing the data, take
$B=R+ns$, where $R$ bounds the absolute coordinate means and $s$ bounds the
marginal standard deviations. Enumerate all strings if any observed entry
exceeds $B$ in absolute value. The marginal Gaussian tail bound, applied to
all $nr$ entries in ambient dimension $r$, gives
$2^n\Prb(\text{fallback})\le 2nr\,e^{1/2}$.
Inside the box, $|y_i|\le B\|He\|_1/\lambda$ and
$\|u_i\|_\infty\le B+|y_i|\|e\|_\infty$. Rescaling the transverse
coordinates by a common deterministic bound yields the polynomial work
estimate of Theorem~\ref{thm:one-direction} at these scales.
\end{remark}

\subsection{From expected-time exact algorithms to RP}\label{app:rp}

Propositions~\ref{prop:flat-switch} and~\ref{prop:negative-padding} encode
arbitrary Subset Sum.  Their common last step is the following.

\begin{lemma}[Las Vegas to RP]\label{lem:las-vegas-rp}
Suppose a randomized polynomial-time map sends each Subset Sum instance $I$
to a rounded instance $\hat I$ with $N\le\operatorname{poly}(|I|)$ items.  Suppose
also that a polynomial-time decoder maps strings to candidate witnesses of
$I$.  Let $P$ and $Q$ be positive polynomial bounds, and assume that for
every yes-instance, with
probability at least $1/Q(N)$ over the map, every exact maximizer of $\hat I$
decodes to a witness.  If an always-exact algorithm has expected running time
at most $P(N)$ on the law of $\hat I$ for every $I$, then Subset Sum is in
$\mathrm{RP}$.  Hence $\mathrm{NP}=\mathrm{RP}$.
\end{lemma}

\begin{proof}
Run the algorithm for $2Q(N)P(N)$ steps.  By Markov's inequality it times
out with probability at most $1/(2Q(N))$.  On a yes-instance it therefore
returns a decodable witness with probability at least $1/(2Q(N))$.  This
step needs no independence between timeout and success.  Check the decoded
witness against $I$ and repeat $O(Q(N))$ times.  A no-instance never passes
the check.  If exact rounded Gaussian sampling is replaced by a sampler
within total variation $1/(4Q(N))$, the success probability of the
time-limited procedure changes by at most that amount and so stays at least
$1/(4Q(N))$.
\end{proof}

The Subset Sum constructions of Propositions~\ref{prop:flat-switch}
and~\ref{prop:negative-padding} share a deterministic core.  Take positive integers
$u_1,\ldots,u_n$ and a target $T$.  Add an anchor bit $a$, let $D$ be the
least power of two at least $8(1+T+\sum_iu_i)$, and set
\begin{equation}\label{eq:subset-sum-core}
 V_\circ(x,a)=\frac{\sum_iu_ix_i-Ta}D,
 \qquad
 F_\circ(x,a)=a^2-V_\circ(x,a)^2.
\end{equation}
Then $|V_\circ|\le1/8$, and $F_\circ=1$ exactly when $a=1$ and $x$ is a
Subset Sum witness.  Every other assignment has $F_\circ\le1-D^{-2}$.  Indeed,
if $a=0$ then $F_\circ\le0$, and if $a=1$ without a witness then
$|\sum_iu_ix_i-T|\ge1$.  Both constructions round each unit Gaussian to
$p=2N+10$ fractional bits, where $N$ is the total item count.

\subsection{Flat directions}\label{app:flat}

This subsection proves the flat-direction algorithm of
Theorem~\ref{thm:flat-margin}, which reuses the bins and prefix lists of
Appendix~\ref{app:one-direction}.  It then proves the flat-direction
obstruction of Proposition~\ref{prop:flat-switch}.

\begin{proof}[Proof of Theorem~\ref{thm:flat-margin}]
Use the fallback of Theorem~\ref{thm:one-direction}, so that
$|Y(x)|\le\bar Y=n(M+n\sigma)$ for all $x$.  Round the transverse columns to
the mesh $1/K$ as before, and let $w'_k=k/K$ for a key $k$.  A string with key
$k$ satisfies $\|W(x)-w'_k\|\le\sqrt d\,n/(2K)$.  The multiplier has
Lipschitz constant $2\|b\|$.  The transverse quadratic has Lipschitz constant
$2\Lambda\sqrt d\,n$ on the box $\|w\|\le\sqrt d\,n$.  A polynomially large
$K$ therefore guarantees, for every string in bin $k$,
\[
 |\alpha(W(x))-\alpha(w'_k)|\le\gamma/2,
 \qquad
 \bigl|W^\top H_\perp W-w_k'^\top H_\perp w'_k\bigr|
 +\bar Y|\alpha(W(x))-\alpha(w'_k)|\le\varepsilon:=\frac{\gamma\sigma}{8n}.
\]
For each terminal key $k$, put $t_k=\alpha(w'_k)$.  If the bin is nonempty,
then $|t_k|\ge\gamma/2$ by the margin, so we skip keys with
$|t_k|<\gamma/2$.  Within bin $k$ the objective $F$ differs from
$w_k'^\top H_\perp w'_k+c^\top x+t_kY(x)+\kappa$ by at most $\varepsilon$.
A maximizer therefore lies within $2\varepsilon$ of the best value of
$c^\top x+t_kY(x)$ on its bin.  For each terminal key, run the prefix-list
procedure of Theorem~\ref{thm:one-direction} with slope $t_k$ and tolerance
$2\varepsilon$.  Then evaluate $F$ on the surviving terminal strings.  The
normalized tolerance is $2\varepsilon/(|t_k|\sigma)\le1/(2n)$, so
Lemma~\ref{lem:near-winners} bounds each expected list by an absolute
constant.  There are polynomially many keys and prefix lengths, so, as in
the proof of Theorem~\ref{thm:one-direction}, the expected work is
polynomial.

For an explicit scale bound, put $B=\max_j|b_j|$ (zero if $d=0$).
For $n\ge1$ the two estimates in the display above hold with
\[
 K=\max\!\left\{1,\left\lceil
 \frac{16 d^2 n^3}{\gamma\sigma}
 \bigl[\Lambda+B\sigma(1+M/\sigma+n)\bigr]\right\rceil\right\}.
\]
Indeed, bounding $b$ and $H_\perp$ entrywise, the multiplier error relative
to the bin center is at most $dBn/K$, and the quadratic error there is at
most $2d^2\Lambda n^2/K$.  Since $B$ enters $K$ only through $B\sigma$, the
same polynomial bound holds for unrestricted $\sigma>0$ with $\sigma\|b\|$
in place of $\|b\|$.  Under the model normalization,
$\sigma\|b\|\le\|b\|$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:flat-switch}]
Add a switch bit $h$ to the core \eqref{eq:subset-sum-core}.  Pad with
$\lceil\log_2D\rceil$ items that have zero deterministic coordinates and
independent noise on the same flat axis.  Let $N$ count all items, and let
$J$ be the least power of two at least $16N$.  The padding makes
$N\ge\log_2D$.  Since $D$ and $J$ are powers of two, every deterministic
entry of the construction has at most $\max\{\log_2D,\log_2J\}\le2N+10$
fractional bits.  Rounding every input entry to $2N+10$ fractional bits
therefore leaves the deterministic core exact, even when the source integers
have large bit length.  Let $S$ be the sum of
the independent unit Gaussian entries of all selected items, including the
anchor and the switch.  Maximize
\[
 a^2-(V_\circ+h)^2+\frac hJ\,S.
\]
In the aggregate coordinates $(S,h/J,V_\circ+h,a)$ the form has
$H_{12}=H_{21}=1/2$, $H_{33}=-1$, $H_{44}=1$, and zeros elsewhere.  This form
is fixed, full rank, and indefinite, with $e_1^\top He_1=0$ and $He_1\ne0$.
The item, anchor, switch, and padding columns are $(G_i,0,u_i/D,0)$,
$(G_a,0,-T/D,1)$, $(G_h,1/J,1,0)$, and $(G_j,0,0,0)$.

Consider the event that the absolute values of all $N$ Gaussian entries sum
to at most $4N$.  On it, every assignment with $h=1$ scores at most
$1-(7/8)^2+4N/J\le31/64$, because $|V_\circ|\le1/8$ and $J\ge16N$.  The assignment with $h=0$,
$a=1$, and $x=0$ scores at least $1-1/64$.  Every maximizer therefore has $h=0$,
where the objective is exactly $F_\circ$.  In a yes-instance, every maximizer
then decodes to a witness.  By
Markov's inequality the event has probability at least $1-\sqrt{2/\pi}/4$.
After rounding, each entry still has mean absolute value below one, so the
event keeps probability at least $3/4$, and Lemma~\ref{lem:las-vegas-rp}
applies.  More explicitly, if $P$ bounds the expected running time,
a cap of $8P$ loses at most $1/8$ in success probability.  A sampler
within $1/8$ total variation of the rounded input law therefore gives
acceptance probability at least $1/2$ on a yes-instance.  Checking the
returned subset against the original integers rules out false positives.

For the affine variant, use $2\log_2 D$ padding items and recompute $N$ and
$J$.  Set $p=2N+10$ and $\theta=2^{-p}$, and add the affine term
$\theta S$ to the objective, so that the multiplier of $S$ becomes
$\theta+h/J$.  Since $2\log_2D\le N$ and
$\log_2 N\le N$, we have $64ND^2\le2^p$.  Thus $\theta S$ changes
each score on the same event by at most $1/(16D^2)$.  The switch stays
off, and every maximizer still maximizes $F_\circ$, since distinct core
scores differ by at least $D^{-2}$.  Both values of the multiplier,
$\theta$ and $\theta+1/J$, are positive, and $\theta$ is represented
exactly on the input grid.
\end{proof}

\subsection{Negative directions}\label{app:negative}

This subsection proves the two negative-direction obstructions.
Proposition~\ref{prop:negative-padding} reduces from Subset Sum, and
Theorem~\ref{thm:rank-two-negative} rests on Assumption~\ref{ass:vv}.

\begin{proof}[Proof of Proposition~\ref{prop:negative-padding}]
Add $m=\lceil\log_2(8D)\rceil$ padding bits $z_1,\ldots,z_m$ with zero
deterministic coordinates, and let $N=n+1+m$.  Let $S(x,a,z)$ be the sum of
the Gaussian entries of the selected items, and maximize
\[
 F_-(x,a,z)=a^2-V_\circ(x,a)^2-S(x,a,z)^2.
\]
Every wrong assignment, meaning $a\ne1$ or $\sum_iu_ix_i\ne T$, scores at most
$1-D^{-2}$ for every draw.

We show that padding can cancel the noise for a fixed witness.  Fix a
witness $x$ and $a=1$ before sampling, and put $\epsilon=1/(8D)$.  Let $C$
count the padding words $z$ with $|S(x,1,z)|\le\epsilon$.  Each such sum is a
centered Gaussian with variance between $1$ and $N$.  The probability that
it lies in $[-\epsilon,\epsilon]$ is therefore between
$2\varphi(1)\epsilon/\sqrt N$ and $\epsilon$, where $\varphi$ is the
standard normal density.  For distinct $z,z'$, condition on all
draws except one padding entry on which the words differ. The word omitting
that entry has a fixed sum. The other word hits its interval with conditional
probability at most $2\epsilon/\sqrt{2\pi}\le\epsilon$, uniformly in its
center. Integrating this bound over the event that the omitting word hits bounds the
joint probability by $\epsilon^2$.
Since $2^m\epsilon\ge1$,
\[
 \E C\ge\frac{2\varphi(1)2^m\epsilon}{\sqrt N},
 \qquad
 \E C^2\le2^m\epsilon+4^m\epsilon^2\le2(2^m\epsilon)^2,
 \qquad
 \Prb(C>0)\ge\frac{(\E C)^2}{\E C^2}\ge\frac1{\pi eN}.
\]
On this event the witness with suitable padding scores at least
$1-1/(64D^2)$.  It beats every wrong assignment, so every maximizer decodes to
a witness.  Rounding moves each selected sum by at most
$N2^{-p-1}$, which is at most $\epsilon$ because
$\epsilon=1/(8D)\ge2^{-m}\ge2^{-N}$. The rounded witness therefore scores at least
$1-1/(16D^2)$, still above the ceiling $1-D^{-2}$ for a wrong assignment.
Since $\pi e<16$, Lemma~\ref{lem:las-vegas-rp} applies with $Q(N)=16N$.
Explicitly, a cap of $64NP$ steps for a solver of mean cost at most $P$ and
a sampler within $1/(64N)$ total variation leave success probability at
least $1/(32N)$. Checking the returned subsets over $32N$ independent trials
accepts a yes-instance with probability at least $1/2$ and always rejects
a no-instance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-two-negative}]
\emph{Maximizers minimize the residual.}  Put
$r(g)=\min_x|g_0+\sum_ig_ix_i|$.  At $a=0$ the best score is $0$, and at $a=1$
it is $1-r(\hat g)^2$.  If $r(\hat g)<1$, every maximizer has $a=1$ and
residual exactly $r(\hat g)$.  Rounding changes every relevant sum by at most
$N2^{-p-1}$, so the returned $x$ satisfies
\[
 \Bigl|g_0+\sum_ig_ix_i\Bigr|\le r(g)+N2^{-p}.
\]

\emph{Probability of a small residual.}  We show that $r(g)\le2^{-m}$ with
probability at least $1/(16N)$.  Put
$\epsilon=2^{-m}$ and let $C$ count the $x$ with $|g^\top(1,x)|\le\epsilon$.
As in Proposition~\ref{prop:negative-padding}, each sum has variance between
$1$ and $N$.  For distinct $x,x'$, the two sum coefficients $(1,x)$ and $(1,x')$ are
linearly independent. Their Gram matrix is the covariance of the two sums
and has positive integer determinant. The joint density is therefore at
most $1/(2\pi)$, so the joint hit probability is at most
$2\epsilon^2/\pi\le\epsilon^2$.  Summing the marginal and joint hit
probabilities over the $2^m$ strings $x$ gives $\E C\ge2\varphi(1)/\sqrt N$
and $\E C^2\le1+1=2$.  The second-moment inequality then gives
$\Prb(C>0)\ge1/(\pi eN)$, which exceeds $1/(16N)$.

\emph{The output beats the threshold.}  On this event the vector $y=(1,x)\in\{0,1\}^N$ is
nonzero and $|g^\top y|\le2^{-m}+N2^{-p}$.  For all large $N$, this bound is
below the threshold \eqref{eq:vv-threshold} with $\delta=1$, since $(\log_2 N)^4=o(N)$.

\emph{Rank loss is rare.}  Let $R$ be the event that the induced QUBO has
rank two.  On $R^c$ all $m$ rounded non-anchor coefficients are zero, and comparing $0$ with $1-\hat g_0^2$
solves the instance.  For $m\ge1$, rank loss requires the first non-anchor
Gaussian to lie within $2^{-p-1}$ of zero.  Its density is below $1/2$,
so $\Prb(R^c)\le2^{-p-1}\le 1/(64N)$.

\emph{Contradiction.}  Suppose an exact solver uses $\mathcal T$ steps and
has mean at most $P(N)$,
either on the full law or conditional on $R$.  In either case
$\E[\mathcal T\mathbf1_R]\le P(N)$.  On $R^c$, return zero. On $R$, cap the call on the rounded input at
$64NP(N)$ steps. Return $(1,x)$ if the solver finishes with anchor bit
$a=1$, and return zero otherwise.
Markov's inequality bounds $\Prb(R\ \text{and}\ \mathcal T>64NP(N))$ by $1/(64N)$.
Subtracting this and the rank-loss probability from $1/(16N)$ leaves
success probability at least $1/(32N)$.  Total variation at most $1/(64N)$
in the source law still leaves at least $1/(64N)$ success on the
Vafa--Vaikuntanathan input.  This inverse-polynomial probability of finding
a nonzero ternary witness contradicts \eqref{eq:vv-threshold}.
\end{proof}

\section{Proof of the witness-list theorem}\label{app:witness}

We prove Theorem~\ref{thm:witness-list}.  The idea is that a likely
designated word has few improving rearrangements.  An improving rearrangement
permutes the bits of the word, each within its mean class, in a way that can
only increase the signed positive subtotal.  Fix a word as the reference and
freeze the positive term at its value for that word.  In the resulting
comparison problem, the reference word wins with the same probability as a
rearranged word wins after the means are permuted.  The permuted means are
close to the original ones, so the likelihood ratio between the two Gaussian
laws costs at most a small power of the number of rearrangements.  The
rearranged words win on disjoint events, so a word with many rearrangements
is unlikely.  Words with few rearrangements form a polynomial list.
Throughout, $u$ is the fixed positive row and $s_i=\mu_i+G_i$.

The proof has four parts, and a fifth subsection describes the route that
Lean checks.  Appendix~\ref{app:encoding} encodes candidate
words so that the words with few rearrangements are easy to list.
Appendix~\ref{app:permutation} bounds the probability of a word under
continuous noise.  Appendix~\ref{app:rounded-noise} transfers the bound to
rounded noise, and Appendix~\ref{app:witness-end} assembles the list.
Appendix~\ref{app:witness-lean} describes the smaller family of
rearrangements and the list encoding used in the Lean proof.

\subsection{An encoding of candidate words}\label{app:encoding}

Partition $[-1,1]$ into eight consecutive intervals of length $1/4$, assigning
each shared endpoint to one adjacent interval by a fixed rule.  Each
designated index belongs to the class of the interval that contains its mean
$\mu_i$.  Fix a sign $\varsigma\in\{-1,1\}$.  Within each class, order the
indices by decreasing $\varsigma u_i$, breaking ties by index, and read the
bits of a word $x$ on that class in this order.  From each class string,
delete the leading ones and the trailing zeros.  What remains
has a unique decomposition into runs $0^{a_1}1^{b_1}\cdots0^{a_t}1^{b_t}$ with
all $a_j,b_j\ge1$.  Define
\[
 K_\varsigma(x)=\prod_{\text{classes}}\ \prod_j\binom{a_j+b_j}{a_j}.
\]
Within a run, $x$ selects the $b_j$ indices with the smallest values of
$\varsigma u_i$.  Replacing its ones by any $b_j$ indices of the same run can
therefore only increase $\varsigma u^\top(x,z)$, for fixed auxiliary bits
$z$.

\begin{lemma}\label{lem:encoding}
The words with $K_\varsigma(x)\le L$ number at most polynomially many in $n$
and $L$, and an algorithm can enumerate them in that time.
\end{lemma}

\begin{proof}
Encode, for each class, the number of leading ones in $O(\log(n+1))$ bits,
and each run by self-delimiting codes for $a_j$ and $b_j$ with a continuation
bit.  The class size determines the trailing zeros.  Because
$\binom{a+b}a\ge a+b\ge2$, a run's code has length
$O(\log_2\binom{a+b}a)$, so the total length is $O(\log(n+1)+\log L)$.
Enumerate all codes of at most that length and keep the valid ones.
\end{proof}

\subsection{A permutation bound for continuous noise}\label{app:permutation}

Fix $\varsigma$ and a word $x_\circ$.  Say that a decision $(x,z)$ has
sign $\varsigma$ if $\varsigma u^\top(x,z)\ge0$.  For continuous noise we
show that some global maximizer with designated word $x_\circ$ has sign
$\varsigma$ with probability at most $K_\varsigma(x_\circ)^{-1/5}$.

In each run put $h=\min\{a,b\}$ and $l=\max\{a,b\}$.  Call eligible all
positions of the less numerous bit and $\lceil l/2\rceil$ positions of the
more numerous bit, chosen consistently, and fix the other positions.  Call
the eligible positions of one run a block, and let $\mathcal O$, the set of
improving rearrangements of $x_\circ$, consist of the words obtained from
$x_\circ$ by permuting bits within each block.  Its size is
\[
 K'=\prod_{\text{runs}}\binom{h+\lceil l/2\rceil}h,
 \quad\text{and}\quad
 \sqrt{K_\varsigma(x_\circ)}\le K'\le2^{5n/6}.
\]
The first inequality follows from $(1+l/(2i))^2\ge1+l/i$ in the product
formula for each binomial coefficient.  For the second, a run with $l\ge2$
has at least $\lfloor l/2\rfloor\ge(a+b)/6$ fixed positions, so it
contributes a factor at most $2^{5(a+b)/6}$.  A run with $a=b=1$ contributes
$2\le2^{5/3}$.  The run lengths sum to at most $n$.  Since all zeros of a run
precede its ones, every $x\in\mathcal O$ satisfies
$\varsigma u^\top(x,z)\ge\varsigma u^\top(x_\circ,z)$ for every $z$.

If $K'=1$, then $K_\varsigma(x_\circ)\le(K')^2=1$ and the bound is trivial.
Assume from now on that $K'>1$.  Let
$\mathcal Z=\{z:\varsigma u^\top(x_\circ,z)\ge0\}$.  If $\mathcal Z$ is
empty, there is nothing to prove.  Consider the comparison problem on
$\mathcal O\times\mathcal Z$ in which every pair $(x,z)$ receives the score
$(u^\top(x_\circ,z))^2-(s^\top(x,z))^2$.  This comparison score never
exceeds the original score of $(x,z)$, because both signed positive subtotals
are nonnegative and the one for $x$ is at least as large.  It equals the
original score when $x=x_\circ$.
Hence an original maximizer $(x_\circ,z)$ with $z\in\mathcal Z$ is also a
maximizer of the comparison problem.  In the comparison problem the positive
term does not depend on $x$.  Since $K'>1$, the word $x_\circ$ has a run and
hence a one, and permuting bits preserves the number of ones.  Every compared
word is therefore nonzero, so two distinct pairs have linearly independent
coefficient vectors, and their scores tie with probability zero.  The winner
is therefore unique almost surely.  Let $E_x$ be the event that the winner
has designated word $x$.  Since the winner is unique, the event in which some
global maximizer with designated word $x_\circ$ has sign $\varsigma$ is
contained in $E_{x_\circ}$ up to a null event.

For each $x\in\mathcal O$, let $\pi$ be a permutation taking $x_\circ$ to $x$
by the fewest swaps within each block.  A block with $k_1$ ones and
$k_0$ zeros needs at most $\min\{k_1,k_0\}$ swaps, and
$\binom{k_1+k_0}{k_1}\ge2^{\min\{k_1,k_0\}}$, so at most $2\log_2K'$
coordinates move.  Swapped indices lie in the same mean class, so their means
differ by at most $1/4$, and $\|\pi\mu-\mu\|^2\le\frac18\log_2K'$.  The
comparison problem is invariant under permuting designated coordinates
together with the words, so $P_\mu(E_{x_\circ})=P_{\pi\mu}(E_x)$, where $P_\nu$
is the product Gaussian law with means $\nu$.  The second moment of the
likelihood ratio of two identity-covariance Gaussians is
$e^{\|\pi\mu-\mu\|^2}$, so Cauchy--Schwarz gives
\[
 P_\mu(E_{x_\circ})\le e^{\|\pi\mu-\mu\|^2/2}\sqrt{P_\mu(E_x)}.
\]
Squaring, summing over the $K'$ disjoint events, and using
$\sum_xP_\mu(E_x)\le1$ gives
\[
 P_\mu(E_{x_\circ})\le(K')^{-1/2+1/(16\log2)}\le(K')^{-2/5}
 \le K_\varsigma(x_\circ)^{-1/5}.
\]
By the containment above, this is the bound announced at the start of this
subsection.

\subsection{Rounded noise}\label{app:rounded-noise}

We now transfer the bound to rounded noise.  Couple the continuous and
rounded laws through the same Gaussians, and apply the comparison problem to
the rounded scores.  Here $c$ and $C\ge1$ denote absolute constants, and $C$
may change from line to line.  If $K'=1$, then $K_\varsigma(x_\circ)=1$ and
the final bound below is trivial.  As in Appendix~\ref{app:permutation},
assume that $K'>1$, so every compared decision is nonzero.  On
$\max_i|G_i|\le N+1$, every continuous negative subtotal has magnitude at
most $B_0=N(N+2)$, and rounding to $2N+10$ fractional bits moves every
squared negative subtotal by at most $cN^32^{-2N-10}$.  If a rounded
comparison winner has designated word $x_\circ$, then either the continuous
winner does too, or two distinct continuous comparison scores lie within
$\epsilon=2cN^32^{-2N-10}$ of each other.

For two distinct nonzero decisions, let $S_1,S_2$ be their continuous
negative subtotals and put $U=S_1-S_2$ and $V=S_1+S_2$.  The covariance
determinant of $(U,V)$ is at least $4$.  Indeed, the two binary vectors have a
nonsingular integer Gram matrix, and the change of variables has determinant
$2$.  The joint density is therefore at most $1/(4\pi)$, uniformly in the
means.  A near tie requires $|UV-q|\le\epsilon$ for a deterministic $q$, and on
$|U|,|V|\le2B_0$ this strip has area at most
$C\epsilon(1+\log^+(4B_0^2/\epsilon))$, uniformly in $q$.  So each pair
contributes at most $C(N+1)^42^{-2N-10}$.  There are at most $(K'2^{N-n})^2$
ordered pairs, and $K'\le2^{5n/6}$, so the total is at most
$C(N+1)^4(K'/2^n)^2\le C(N+1)^4(K')^{-2/5}$.  The probability that some
$|G_i|$ exceeds $N+1$ is at most $2Ne^{-(N+1)^2/2}$, which is also at most
$C(N+1)^4(K')^{-2/5}$.  Adding the continuous bound of
Appendix~\ref{app:permutation}, the near-tie bound and the tail, and using
$(K')^{-2/5}\le K_\varsigma(x_\circ)^{-1/5}$, we obtain, for either noise
convention,
\[
 \Prb\bigl\{\text{some global maximizer of sign }\varsigma\text{ has
 designated word }x_\circ\bigr\}\le C(N+1)^4K_\varsigma(x_\circ)^{-1/5}.
\]

\subsection{Conclusion of the proof}\label{app:witness-end}

Suppose that, with probability at least $\eta$, some global maximizer has
designated word $x_\circ$.  Every decision has at least one sign, so for at
least one $\varsigma$ the probability in the last display is at least
$\eta/2$.  Hence $K_\varsigma(x_\circ)\le[2C(N+1)^4/\eta]^5$.  Enumerating, for
both signs, the words of Lemma~\ref{lem:encoding} with this value of $L$
proves Theorem~\ref{thm:witness-list}.  The list uses neither the noise
realization nor an optimization oracle.

\subsection{The machine-checked list construction}\label{app:witness-lean}

Lean checks Lemma~\ref{lem:encoding} and the eligible-run bounds of
Appendix~\ref{app:permutation}.  For Theorem~\ref{thm:witness-list} itself,
the formal proof takes a simpler route.  It uses a smaller family of
rearrangements, with one mobile bit per run, and it lists words by a
different encoding.  Fix a sign and
one of the eight ordered mean classes.  In each run $0^a1^b$ with $a\ge b$,
either leave the run unchanged or swap its first one with one of the $a$
zeros before it.  When $b>a$, either leave the run unchanged or swap its last
zero with one of the $b$ ones after it.
There are $d_j=1+\max(a_j,b_j)$ choices in run $j$.  Each preserves the
number of ones and can only increase the signed positive subtotal.
Write $D=\prod_j d_j$.  A reference word can be moved to any of these $D$
words using at most one transposition per run.  If there are $k$ runs, the
squared change in means is at most $k/8$, and $2^k\le D$.  The Gaussian
likelihood comparison therefore gives $Dp^4\le1$.  Here $p$ is the
probability that, in the comparison problem built on this family, some
completion of the reference word scores strictly above every completion of
every other word of the family, where a completion is a choice of the bits
outside the runs of the class.  Completions of the same word may tie.

In the rounded comparison, one side of each near tie can be taken to involve
the reference word.  With $M$ admissible completions, at most $DM^2$ pairs
need to be considered.  Distinct words of the family have the same number of
ones in each run, so each selects an index that the other omits.
Condition on all other Gaussians.  The difference and sum of the two
subtotals are an invertible linear image of two independent translated
normals, with absolute Jacobian determinant two.  The strip estimate then
applies uniformly in the conditioned values.  Since $DM\le2^N$, multiplying
the union bound by $D$ still leaves a polynomial bound at $2N+10$ fractional
bits.  Combining the two estimates, Lean proves the following.  If some
global maximizer of sign $\varsigma$ has designated word $x$ with probability
at least $\gamma>0$, then the family built from $x$ in any one class satisfies
\[
 D\le (2/\gamma)^4+
 \frac{2}{\gamma}\bigl(2N+512(N+2)^4\bigr).
\]

Take $L$ to be the ceiling of the right-hand side at $\gamma=\eta/2$.  As in
Appendix~\ref{app:witness-end}, every word that the theorem must list then
has $D\le L$ in each of the eight classes, for at least one sign.  The
verified list enumerates these words, and Lean bounds the cost of each step.
Within one class, store the number of leading ones and encode the two run
lengths minus one by binary strings with length prefixes.  The trailing
zeros follow from the class length.  The verified encoder uses at most
$\log_2(2D^{11})$ bits for the run sequence.  The generator tries at most
$2(N+1)(2L^{11}+1)$ records per class.  It caps the decoded run lengths
before expanding them.  For a code of length $\ell$, Lean bounds the number
of parser calls by $(\ell+1)(2\ell+3)$, including calls that end in
rejection.  Each field uses $O(\ell)$ list operations on integers of
$O(\ell+1)$ bits.  The decoded runs expand to at most $2N\ell$ bits.  Lean
also bounds the number of unions performed in all intermediate products of
the eight class lists.  Taking both signs preserves polynomial time.  For
rational input rows, the only operations on their entries are comparison for
sorting and comparison to the seven rational bin boundaries.

\section{Proofs for Section~\ref{sec:shrinking}}\label{app:shrinking-proofs}

This appendix proves the five results of Section~\ref{sec:shrinking} whose
proofs were deferred.  The first two make the cone method quantitative for
$H_\lambda$.  The next two give the upper bound for one frontier and then the
entropy law.  The last turns frontier moments into running-time laws.

\subsection{Quantitative cones and polynomial resolution}

\begin{proof}[Proof of Lemma~\ref{lem:three-cones}]
Take $0<\lambda\le1$, so that $s=\sqrt\lambda=s_\lambda$.  The central
directions are $c_1=(1,\varrho)$, $c_2=(1,-\varrho)$, and $c_3=(-1,0)$.  For a
unit functional $g=(g_1,g_2)$, the best central direction gives
$\max_jg^\top c_j=\max\{g_1+\varrho|g_2|,-g_1\}$.  This maximum is at least
$\varrho$ if $g_1\ge0$, because then
$g_1+\varrho|g_2|\ge\varrho(g_1+|g_2|)\ge\varrho$.  If $g_1<0$, it is at least
$\varrho/\sqrt{4+\varrho^2}$, the value where the two terms balance.  Each
central direction has norm at most $\sqrt{1+\varrho^2}$, and $\varrho\le1/4$.
After division by these norms, some unit central direction $c_j/\|c_j\|$
therefore has margin $g^\top c_j/\|c_j\|\ge\varrho/4=s/16$.  Every unit vector
of the corresponding cone makes an angle at most $s/100$ with $c_j$, so it
lies within distance $s/100$ of $c_j/\|c_j\|$.  Since $s/100<s/16$, the
functional $g$ is positive on that cone.  Every ray of $K_1$ or $K_2$ has
direction $(1,u)$ with $|u|\le\varrho+s/100=0.26s$.  Every ray of $K_3$ has
direction $(-1,u)$ with $|u|\le s/100$.  In both cases $|u|<s$, so
$(\pm1,u)^\top H_\lambda(\pm1,u)=\lambda-u^2>0$ because $s^2=\lambda$.  Each
$B_j$ has first-row entries of absolute value one and second-row entries of
absolute value at most $0.26s$, so $\|B_j\|\le2$.  Each determinant equals
$\pm s/50$.  Since $\|B^{-1}\|=\|B\|/|\det B|$ for every invertible
two-by-two matrix $B$, it follows that $\|B_j^{-1}\|\le100/s$.  Finally,
$\theta_1=\theta_2=\arctan(\varrho+s/100)-\arctan(\varrho-s/100)$ and
$\theta_3=2\arctan(s/100)$, and the mean-value theorem gives the width bounds.
For $\lambda>1$, every cone for $H_1$ remains positive because
$v^\top H_\lambda v\ge v^\top H_1v$.  The other bounds are unchanged because
$s_\lambda=1=s_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly-resolution}]
Repeat the proof of Theorem~\ref{thm:main} with explicit constants.  For a
fixed cone, $U_i=B_j^{-1}V_i$ has Gaussian part with covariance
$\Sigma=\sigma^2B_j^{-1}B_j^{-\top}$.  Lemma~\ref{lem:three-cones} gives
$c\sigma^2I\preceq\Sigma\preceq C\sigma^2s_\lambda^{-2}I$ and
$\|B_j^{-1}a_i\|\le CA/s_\lambda$.  Split $\Sigma=\delta I+(\Sigma-\delta I)$
with $\delta=\lambda_{\min}(\Sigma)/2\ge c\sigma^2$.  Call the realization good
if every nondegenerate standardized coordinate of the split noise has
absolute value at most $C_{\mathrm{tr}}\sqrt n$, as in the proof of
Theorem~\ref{thm:main}.  On the good event, rescale by
$M\le C(A+\sigma\sqrt n+\sigma)/s_\lambda$.  The conditional densities of the
independent coordinates are then bounded by
$\phi\le C(1+A/\sigma+\sqrt n)/s_\lambda$.  Theorem~\ref{thm:br}, applied with
$d=2$ random objectives, $K=1$ and moment order two, bounds the conditional
second moment of every prefix or count-layer frontier size by $Cn^8\phi^4$.
There are $O(n^2)$ layers and three cones, and exhaustive filtering is
quadratic.  The expected work contributed by the good event is at most
$Cn^{10}\phi^4$.
The complementary event has probability at most $Cne^{-C_{\mathrm{tr}}^2n/2}$.
On that event the work is at most $O(n^24^n)$.  Choose $C_{\mathrm{tr}}$ with
$C_{\mathrm{tr}}^2>2\log4$.  The contribution of the complementary event, at
most $Cn^3e^{-(C_{\mathrm{tr}}^2/2-\log4)n}$, is then bounded by a universal
constant, which is the additive $C$ in the theorem.  If $\lambda_n\ge n^{-C_0}$
and $A/\sigma\le n^{C_1}$, then $1/s_{\lambda_n}\le n^{C_0/2}$, so the bound is
polynomial in $n$.
\end{proof}

\subsection{The upper bound for one cone}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Rotate $K$ into the canonical form $K_\eta$ of Section~\ref{sec:entropy}, with
$\eta=\tan(\theta/2)$, and write $G_i=(\xi_i,\zeta_i)$ in the rotated
coordinates, with $\xi_x=\sum_{i\in x}\xi_i$ and $\zeta_x=\sum_{i\in x}\zeta_i$.
Rotation preserves the law of the columns, so all $\xi_i$ and $\zeta_i$ are
independent standard Gaussians.  The proof orders the subsets by their
transverse coordinate, shows that every maximal subset sets a record, and
bounds the expected number of records by charging each record to an item.

Condition on the transverse coordinates $\zeta_i$ and inspect the subsets in
order of decreasing $\zeta_x$, breaking ties by a fixed order.  Put
$c_i=\xi_i+\zeta_i/\eta$ and $c_x=\sum_{i\in x}c_i$.  Suppose an earlier
subset $y$ has $c_y\le c_x$.  Then $\zeta_y-\zeta_x\le\eta(\xi_x-\xi_y)$, and
$\zeta_y\ge\zeta_x$ because $y$ comes first.  So $y$ dominates $x$ almost
surely.  Thus every maximal subset sets a strict record minimum of $c_x$.
This is the binary record argument underlying the bicriteria bound of
\citet{beier-et-al-2023}.

After the first record, charge each new record to an item $i$ on which it
differs from the previous record.  Fix $i$ and reveal all $\xi_j$ except
$\xi_i$.  Split the ordered list into the subsets that contain $i$ and those
that do not.  Give every subset $x$ the residual subtotal $c_{x\setminus\{i\}}$,
which does not involve $\xi_i$.  Suppose a new record lowers the running
minimum of its group's residual subtotals from $U$ to $v$.  If the record is
charged to $i$, the preceding record belongs to the opposite group.  After
the shift $c_i$ is restored to the group containing $i$, the running minimum
of the opposite group lies between the new and old minima of the record's
group.  Since $c_i$ is $\xi_i$ plus a revealed quantity, this confines $\xi_i$
to an interval of length $U-v$.  The conditional probability of that event is
at most $U-v$, because the standard Gaussian density is at most one.  The
first entry of each group lowers no earlier minimum, so it accounts for at
most one charge.  In each group the residual subtotals lie between $-M_i$ and
$M_i$, where $M_i=\sum_{j\ne i}|c_j|$, so the drops telescope to at most
$2M_i$.  The expected number of charges to $i$, conditional on what was
revealed, is therefore at most $2+4M_i$.

Every record except the first is charged to an item, so the number of
records is at most one plus the number of charges.  Since $\E|\xi_i|\le1$ and
$\E|\zeta_i|\le1$, averaging over everything revealed and summing over $i$
gives
\[
 \E N_K\le 1+2n+4n^2(1+\eta^{-1}).
\]
For $n\ge1$ we have $1+2n+4n^2\le7n^2$.  Since $\theta\le2\eta$ and
$\theta\le\theta_0$, the right side is at most $(7\theta_0+8)n^2/\theta$.
Together with $N_K\le2^n$, this gives the stated bound with
$C=7\theta_0+8$.
\end{proof}

\subsection{The entropy law}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
The upper bound is Proposition~\ref{prop:upper}.  For the lower bound, rotate
$K_n$ into the canonical form $K_{\eta_n}$, with $\eta_n=\tan(\theta_n/2)$,
and let $E=\{\sum_i|\xi_i|\le2n\}$.  Since $\E\sum_i|\xi_i|=n\sqrt{2/\pi}$,
Markov's inequality gives $\Prb(E)\ge1/2$.  The event $E$ is independent of
the transverse coordinates.  On $E$, Lemma~\ref{lem:net} shows that the
transverse coordinates of the maximal strings form an $r_n$-net of all
transverse coordinates, with $r_n=2n\eta_n$.

Partition the transverse axis into half-open intervals of length $r_n$, and
let $Q_n$ be the number of intervals containing some $\zeta_x$.  The closed
$r_n$-neighborhood of the transverse coordinate of a maximal string meets at
most three intervals.  On $E$ every occupied interval meets such a
neighborhood, because the net has radius $r_n$.  Hence $N_n\ge Q_n/3$ on $E$.
Let $m_j$ be the number of strings $x$ with $\zeta_x$ in interval $j$, and let
$P_n$ count ordered pairs of distinct strings whose transverse coordinates
share an interval.  Cauchy--Schwarz gives
\[
 Q_n\ge\frac{(\sum_jm_j)^2}{\sum_jm_j^2}=\frac{4^n}{2^n+P_n}.
\]
For a fixed pair at Hamming distance $k$, the difference
$\zeta_x-\zeta_y$ has law $N(0,k)$.  The
pair therefore shares an interval with probability at most $r_n/\sqrt k$.
There are $2^n\binom nk$ ordered pairs at distance $k$, and
$\sum_{k\ge1}\binom nk k^{-1/2}\le C2^n/\sqrt n$.  Hence
$\E P_n\le Cr_n4^n/\sqrt n$.  The map $p\mapsto1/(2^n+p)$ is convex, so
Jensen's inequality gives
$\E Q_n\ge4^n/(2^n+\E P_n)\ge c\min\{2^n,\sqrt n/r_n\}$.  Since $Q_n$ depends
only on the transverse coordinates,
\[
 \E N_n\ge\tfrac13\E[Q_n\mathbf1_E]=\tfrac13\Prb(E)\,\E Q_n
 \ge c\min\Bigl\{2^n,\frac1{\eta_n\sqrt n}\Bigr\}.
\]

Since $\theta_n\le\theta_0<\pi$, we have $\eta_n\le C\theta_n$, so this bound
is the lower bound of the theorem.  Take logarithms, divide by $n$, and let
$n\to\infty$.  Both normalized bounds converge to $\min\{\beta,\log2\}$, which
proves the limit.  For the explicit cones, Lemma~\ref{lem:three-cones} gives
$\theta_n\asymp s_{\lambda_n}$ and $\theta_n\le1/50$.  Since $\alpha\ge0$, the
rate $-n^{-1}\log s_{\lambda_n}$ tends to $\alpha/2$, so $\beta=\alpha/2$.
\end{proof}

\subsection{Running time}

\begin{proof}[Proof of Theorem~\ref{thm:runtime-laws}]
\emph{Moments.}  Let $F^{(n)}_{j,m}$ be the frontier size of cone $j$ after
$m$ items.  For every fixed $r>0$, Lemma~\ref{lem:frontier-moments} in
Appendix~\ref{app:inertia} gives
$\log\E[(F^{(n)}_{j,m})^r]\le rL_n+O(\log n)$ uniformly over prefixes
$m\le n$, and $\log\E[(F^{(n)}_{j,n-1})^r]\ge rL_n-O(\log n)$.  Subset sums
are distinct almost surely, so the $2F^{(n)}_{j,m-1}$ candidates at step $m$
are distinct.  The maxima filter reads all candidates.  Exhaustive filtering
compares all pairs, so its last step alone costs at least
$\bigl(F^{(n)}_{j,n-1}\bigr)^2$. Thus, for each fixed $j$,
\[
 \bigl(F^{(n)}_{j,n-1}\bigr)^2\lesssim T_n^{\mathrm{pair}}
 \lesssim n\sum_{j',m}\bigl(1+F^{(n)}_{j',m-1}\bigr)^2,
 \qquad
 F^{(n)}_{j,n-1}\lesssim T_n^{\max}
 \lesssim n^{\max\{1,p+q-2\}}\sum_{j',m}\bigl(1+F^{(n)}_{j',m-1}\bigr).
\]
The second upper bound uses the fact that every step has at most $2^n$
candidates, so each logarithm in the cost of the maxima algorithm is $O(n)$.
Raise these bounds to the power $s$.  Use
$(\sum_{\ell\le R}z_\ell)^s\le R^{\max\{s-1,0\}}\sum_\ell z_\ell^s$ over the
polynomially many terms, and apply the moment bounds with $r=2s$ for
exhaustive filtering and $r=s$ for maxima filtering.  These steps prove the
moment laws.

\emph{Typical behavior.}  Lemma~\ref{lem:typical-frontier} gives
$n^{-1}\log F^{(n)}_{j,m}\to h$ in probability for $m=n$ and for $m=n-1$.
The case $m=n$ is the first limit, because $F^{(n)}_{j,n}=N_{jn}$ almost
surely.  The case $m=n-1$, together with the lower halves of the displayed
work bounds, gives the lower tails, at exponent $2h$ for exhaustive filtering
and $h$ for maxima filtering.
Markov's inequality applied to the first moments supplies the upper tails,
since $L_n/n\to h$.  All three normalized logarithms lie between $0$ and a
constant, because $1\le N_{jn}\le2^n$ and the work is at least one and at most
a polynomial times $4^n$.  By bounded convergence, convergence in probability
then implies convergence of expectations.
\end{proof}

\section{Proofs for fixed inertia}\label{app:inertia}

We prove Theorem~\ref{thm:fixed-inertia}, together with
Lemmas~\ref{lem:frontier-moments} and~\ref{lem:typical-frontier}, which the
proof of Theorem~\ref{thm:runtime-laws} uses.  The structure follows the
planar case of Section~\ref{sec:shrinking}.  The idea is to compress a fixed
cone by the factor $s_{kn}$ along the $k$th negative eigendirection.  The
product $S_n$ of these factors then plays the role of the planar aperture.
A transverse net gives the lower bound.  A coordinatewise form of the
Brunsch--R\"oglin witness argument gives the upper bound for every moment.
For the signed cones used in the Lean development, a direct Gaussian shift
also gives the first moment, and a regrouping argument gives every integer
moment.  Appendix~\ref{app:adapted} builds cones adapted to the spectrum, and
Appendix~\ref{app:solid-angle} computes the probability of positive
curvature.  Appendices~\ref{app:inertia-lower} and~\ref{app:inertia-upper}
prove the two bounds and the remaining parts of the theorem, and
Appendix~\ref{app:inertia-moments} proves the moment and typical-size lemmas.
Three unnumbered paragraphs treat the signed cones, and the main route does
not need them.

We use the notation of Section~\ref{sec:fixed-inertia}, with $d=p+q$.  The
columns $G_i=(G_{i,+},G_{i,-})\in\R^p\times\R^q$ are independent standard
Gaussian vectors, and $Z(x)=\sum_ix_iG_i$.  As there, the transverse
resolution factors are $s_{kn}=\min\{1,\sqrt{a_n/b_{kn}}\}$, their product is
$S_n=\prod_ks_{kn}$, and the active coordinates form the set
$J_n=\{k:s_{kn}n\le1\}$.  Put $D_n=n^{|J_n|/2}\prod_{k\in J_n}s_{kn}$.  Since
$s_{kn}>1/n$ for $k\notin J_n$ and $q$ is fixed,
\begin{equation}\label{eq:Dn-Sn}
 -\log D_n=-\log S_n+O_q(\log n).
\end{equation}

\subsection{Spectrally adapted cones}\label{app:adapted}

\begin{lemma}[Adapted cover]\label{lem:adapted-cover}
Order the eigenbasis so that $a_{1n}=a_n$, and put
$T_n=\operatorname{diag}(I_p,s_{1n},\ldots,s_{qn})$.  There are fixed
matrices $B_1,\ldots,B_M$, with $M=M(p,q)$, such that the simplicial cones
$K_{jn}=T_nB_j\R_+^d$ have the following properties.
\begin{enumerate}
\item Every nonzero $v\in K_{jn}$ has $v^\top H_nv>0$.
\item For every nonzero functional $g$, some $j$ satisfies $g^\top v>0$
for every nonzero $v\in K_{jn}$.
\item The determinant satisfies $|\det(T_nB_j)|=S_n|\det B_j|$.
\item For a constant $C$ independent of $n$, every $v\in K_{jn}$ and every
$k$ satisfy $|v_{-,k}|\le Cs_{kn}\|v_+\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a finite set of unit vectors $c_j$ in the open region
$\{w:w_1^2>2\|w_-\|^2\}$ that spans $\R^d$ and is symmetric under
$w\mapsto-w$.  Every nonzero functional is then positive on some $c_j$, and
compactness of the sphere makes this margin uniform.  Put
$B_j=[c_j,c_j+\varepsilon u_{j,1},\ldots,c_j+\varepsilon u_{j,p-1},
c_j+\varepsilon e^-_1,\ldots,c_j+\varepsilon e^-_q]$, where the $u_{j,\cdot}$
span the positive subspace modulo the positive part of $c_j$ and the $e^-_k$
are the negative eigenvectors.  We call this the distinguished form.  For a
fixed $\varepsilon>0$ small enough, every nonzero vector of each reference cone
$C_j=B_j\R_+^d$ lies in the region above, and every nonzero functional is
strictly positive on every nonzero vector of some $C_j$.  For $v=T_nw$ with
$0\ne w\in C_j$, every positive eigenvalue contributes nonnegatively and
$b_{kn}s_{kn}^2=\min\{b_{kn},a_n\}\le a_n$, so
\[
 v^\top H_nv\ge a_nw_1^2-\sum_kb_{kn}s_{kn}^2w_{-,k}^2
 \ge a_n\bigl(w_1^2-\|w_-\|^2\bigr)>0.
\]
For a nonzero functional $g$ we have $g^\top T_nw=(T_ng)^\top w$ and
$T_ng\ne0$.  The reference margin, applied to $T_ng$, therefore gives
$g^\top v>0$ for every nonzero $v$ in the corresponding scaled cone.  The
determinant identity holds because $\det T_n=S_n$.  The last property follows
from $|w_{-,k}|\le C\|w_+\|$ on the reference cones, since $v_+=w_+$ and
$v_{-,k}=s_{kn}w_{-,k}$.
\end{proof}

The higher-moment argument below uses the distinguished form, and the reason
is a count of scales.  Express a transformed column in the coordinates of
$T_nB_j$.  The coefficients of the $p-1$ generators $c_j+\varepsilon u_{j,i}$,
which we call stable, have unit scale.  The coefficients of the $q$
generators $c_j+\varepsilon e^-_k$, which we call transverse, have scales
$s_{kn}^{-1}$.  The coefficient of $c_j$ itself, which we call the
distinguished coordinate, may carry every transverse scale.  Treating the
distinguished coordinate as the arbitrary objective $g$ of
Lemma~\ref{lem:anisotropic-witness} therefore leaves exactly one density
factor $s_{kn}^{-1}$ per negative direction.

\paragraph{The signed cones used in Lean.}
Write $\kappa=1/(4(q+1))$. For each of the $2^d$ sign choices, let $u$
have signed magnitudes $1$ on the positive axes and $\kappa s_{kn}$ on the
negative axes. The generator matrix is
$B=\operatorname{diag}(u)(I+\mathbf 1\mathbf 1^\top)$.
For coefficients $\mu\ge0$ of sum $t>0$, the $j$th component of $B\mu$ is
$u_j(t+\mu_j)$. After division by $|u_j|$, its magnitude lies between $t$ and $2t$.
The largest positive eigenvalue contributes at least $a_nt^2$, while the
total negative contribution has magnitude at most $4q\kappa^2a_nt^2$.
Choosing the signs of $u$ to agree with those of a functional makes the
functional strictly positive on every nonzero vector of this cone.  Moreover
$\operatorname{diag}(u)=T_n\operatorname{diag}(u^\circ)$, where $u^\circ$ has
entries $\pm1$ and $\pm\kappa$ and does not depend on $n$.  The signed cones
therefore also satisfy Lemma~\ref{lem:adapted-cover}, with the $M=2^d$ fixed
matrices $\operatorname{diag}(u^\circ)(I+\mathbf 1\mathbf 1^\top)$ and with
$C=2$ in its last property.  Their reference cones
$\operatorname{diag}(u^\circ)(I+\mathbf 1\mathbf 1^\top)\R_+^d$ contain cones
of the distinguished form above.  To see
this, take an interior ray $c$ and use
$c+\varepsilon e_j$ for every axis except the first, with $\varepsilon>0$
sufficiently small. These generators are independent since $c_1\ne0$.
Narrowing a cone can only enlarge its maximal set, so the upper moment
bounds for the distinguished cones also apply to this family.

\subsection{Solid angle}\label{app:solid-angle}

\begin{lemma}[Solid-angle product]\label{lem:solid-angle}
Let $G=(G_+,G_-)\sim N(0,I_p)\otimes N(0,I_q)$.  Then
$cS_n\le\Prb\{G^\top H_nG>0\}\le CS_n$.  Consequently, with probability at
least $1-C3^nS_n$, no difference of distinct subset sums has positive
curvature, and every subset sum is maximal in every improvement-cone order.
\end{lemma}

\begin{proof}
Write $G_{+,i}$ and $G_{-,k}$ for the coordinates.  If $G^\top H_nG>0$ then
$\sum_kb_{kn}G_{-,k}^2<a_n\|G_+\|^2$, so $|G_{-,k}|<s_{kn}\|G_+\|$ for every
$k$ with $b_{kn}>a_n$.  Conditioning on $G_+$, multiplying the
one-dimensional small-ball bounds, and using fixed moments of $\|G_+\|$ gives
the upper bound.  For the lower bound, restrict $G_{+,1}$ to $[1,2]$ and the
other positive coordinates to a small box.  Restrict $G_{-,k}$ to an interval
of length $cs_{kn}$ when $b_{kn}>a_n$, and the other $G_{-,k}$ to a small
fixed interval.  Then $\sum_kb_{kn}G_{-,k}^2<a_n\le a_nG_{+,1}^2$, and the
probability is at least $cS_n$.  Finally, a difference of subset sums at
Hamming distance $h$ is $N(0,hI_d)$, and positivity of a quadratic form is
scale invariant.  A union bound over fewer than $3^n$ signed patterns shows
that, with probability at least $1-C3^nS_n$, no difference of distinct subset
sums has positive curvature.  Every nonzero step in an improvement cone has
positive curvature, so on this event no such difference lies in any
improvement cone, and every subset sum is maximal.
\end{proof}

In the isotropic case the solid angle has a closed form.  For
$H=\operatorname{diag}(\lambda I_p,-I_q)$ with $0<\lambda\le1$, it equals the
regularized incomplete beta value $I_{\lambda/(1+\lambda)}(q/2,p/2)$, which is
of order $\lambda^{q/2}$, the value of $S_n$ for this form.

\subsection{Lower bound}\label{app:inertia-lower}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:fixed-inertia}]
The plan follows the planar proof.  The maximal strings form a net of the
transverse subset sums, so each maximal string covers at most $3^{|J_n|}$
occupied boxes.  A second-moment count of colliding pairs then shows that
many boxes are occupied.

Fix $K_{jn}$.  As in Lemma~\ref{lem:net}, every $x$ is maximal or dominated by
a maximal $m$, and the last property of Lemma~\ref{lem:adapted-cover} gives
$|Z(m)_{-,k}-Z(x)_{-,k}|\le Cs_{kn}\sum_i\|G_{i,+}\|$.  The event
$E=\{\sum_i\|G_{i,+}\|\le C_0n\}$ has probability at least $1/2$ for a
suitable $C_0$ and is independent of the negative coordinates.  On $E$, the
negative coordinates of maximal strings form a rectangular net with radius
$r_k=CC_0s_{kn}n$ in coordinate $k$.

Project to the active coordinates $J_n$ and partition $\R^{J_n}$ into boxes
of side $r_k$ in coordinate $k$.  A net neighborhood meets at most $3^{|J_n|}$
boxes, so $N_{jn}\ge Q_n/3^q$ on $E$, where $Q_n$ counts occupied boxes.
Cauchy--Schwarz gives $Q_n\ge4^n/(2^n+P_n)$, with $P_n$ the number of ordered
distinct same-box pairs.  At Hamming distance $h$ the projected difference is
$N(0,hI_{J_n})$, so a pair shares a box with probability at most
$C\prod_{k\in J_n}(s_{kn}n)\,h^{-|J_n|/2}$.  With $2^n\binom nh$ pairs at
distance $h$ and
$\sum_{h\ge1}\binom nh h^{-|J_n|/2}\le C_q2^nn^{-|J_n|/2}$, we get
$\E P_n\le C4^nD_n$.
Jensen's inequality and independence of $E$ from $Q_n$ give
$\E N_{jn}\ge c\min\{2^n,D_n^{-1}\}$.
\end{proof}

\subsection{Upper bound and remaining parts}\label{app:inertia-upper}

The upper bound uses the following coordinatewise form of the
Brunsch--R\"oglin witness argument.  Each objective may have its own density
bound, and the moment bound multiplies them.

\begin{lemma}[Anisotropic witness bound]\label{lem:anisotropic-witness}
Let $\mathcal S\subseteq\{0,1\}^n$, and let $g:\mathcal S\to\R$ be
arbitrary. Consider $k\ge1$ random linear objectives with mutually independent
coefficients. Each coefficient in objective $j$ has a quasiconcave density
supported in $[-1,1]$ and bounded by $\phi_j\ge1/2$.  Let $N_g$ count the
Pareto optima in $\mathcal S$ for these $k$ objectives together with $g$.
Then for every fixed positive integer $c$ we have
$\E N_g^c\le C_{c,k}(n+1)^{2ck}\bigl(\prod_{j=1}^k\phi_j\bigr)^c$.
\end{lemma}

\begin{proof}
Put $m=c(k+1)$. If $n<m$, then $N_g^c\le 2^{nc}\le 2^{mc}$ deterministically.
Since $(\prod_j\phi_j)^c\ge 2^{-kc}$, a constant depending only on $c,k$
covers this case, including $n=0$. Now suppose $n\ge m$.
Fix a certificate and condition on the unselected coefficients.  Let
$X_j\in\R^m$ be the selected coefficients of objective $j$.  With the
stage-zero completion in Lemma~\ref{lem:block-certificates}, an invertible
$m\times m$ integer matrix $Q_j$ with entries in $\{-1,0,1\}$ maps $X_j$ to
$Q_jX_j=(Y_j,Z_j)$, where $Y_j$ holds the revealed outputs and $Z_j\in\R^c$
the hidden ones.  The certificate succeeds only if $Z=(Z_1,\ldots,Z_k)$ lies
in a set $\mathcal C(Y)$, a product of boxes of side $\varepsilon$ in $\R^c$
whose location may depend on all of $Y=(Y_1,\ldots,Y_k)$. The pairs
$(Y_j,Z_j)$ are independent across $j$.

Round each lower corner down to the $\varepsilon$-grid. The resulting box of
side $2\varepsilon$ contains the original box. Enumerate the grid corners.
Among the first $l$, choose the box of greatest conditional mass given
$Y_j$, breaking ties by index. This is a measurable rule using $Y_j$ alone.
Theorem~40 of \citet{brunsch-roeglin-2015}, with $K=1$, bounds its mean hit
probability by $2^c m^{m-c}\phi_j^c(2\varepsilon)^c$, uniformly in $l$.
The same bound holds for the supremum $M_j(Y_j)$ over the grid by monotone
convergence. Conditional on $Y$, the joint hit probability is at most
$\prod_j M_j(Y_j)$. Independence of the $Y_j$ gives
\[
 \Prb\{Z\in\mathcal C(Y)\}
 \le (4^cm^{m-c})^k \varepsilon^{kc}\prod_{j=1}^k\phi_j^c .
\]
Corollary~24 and Lemma~25 of the same paper give
$O_{k,c}((n+1)^{2kc}\varepsilon^{-kc})$ certificate--box pairs and an error
that vanishes as $\varepsilon\downarrow0$ for fixed $n$. Summing proves the bound.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:fixed-inertia}]
Transform the columns to the coordinates of $T_nB_j$.  Their covariance
dominates a fixed multiple of the identity, because $\|T_nB_j\|$ is bounded.
Split off an independent isotropic Gaussian component of that fixed variance,
condition on the residuals and on the distinguished coordinate, and truncate
at $C\sqrt n$ standard deviations.  After coordinatewise rescaling, the $p-1$
stable objectives have density bounds $O(\sqrt n)$ and the $q$ transverse
objectives have density bounds $O(\sqrt n/s_{kn})$.
In dimension one a signed linear score has a unique largest subset sum almost surely.
For $d\ge2$, Lemma~\ref{lem:anisotropic-witness} with $k=d-1$ and $c=1$ gives
$\E N_{jn}\le n^D/S_n$ on the truncation event.  The truncation fails with
probability $e^{-\Omega(n)}$, which is small enough to pay for the cap $2^n$.
For each fixed moment order $c$, increase the truncation constant so
that the tail also pays for the cap $2^{cn}$. The same argument gives
\begin{equation}\label{eq:fixed-moments-upper}
 \E N_{jn}^c\le n^{C_c}\min\{2^{cn},S_n^{-c}\}.
\end{equation}
\end{proof}

\paragraph{A direct Gaussian witness for the first moment.}
This paragraph proves the first-moment upper bound for the signed cones by a
Gaussian shift.  Put $\tau=1/(4(d+1)n^2)$ and use boxes of side
$r_j=\tau|u_j|/(4(d+1))$ in the original coordinates.
For each candidate word $x$, translate column $i$ by $-\tau u$ if $x_i=1$ and
by $+\tau u$ otherwise.  After the translation, $Z(y)-Z(x)$ increases by
$d_H(x,y)\tau u$ for every rival $y$, where $d_H$ is the Hamming distance.
Since $B^{-1}\tau u=\tau\mathbf 1/(d+1)$ and
$\sum_j|(B^{-1})_{\ell j}|r_j<\tau/(d+1)$ for every $\ell$, a rival in the
same original box strictly dominates $x$ after the translation. For fixed
original columns, each box therefore accounts for at most one candidate that
survives its own translation. On $|G_{ij}|\le2n$, the Gaussian change of
density costs at most $\exp(dn(2n+1)\tau)\le e$. The enlarged box gives subset
sums of magnitude at most $n(2n+1)$ in each coordinate, hence at most
$O_d(n^{4d}/S_n)$ grid boxes. Outside the truncation box the contribution
is at most $2^n\,2dn\exp(1/2-2n)$. This proves the required first-moment
bound directly under the original Gaussian law.

\begin{proof}[Proof of the remaining parts of Theorem~\ref{thm:fixed-inertia}]
Part~2 follows from Part~1 and \eqref{eq:Dn-Sn} by taking logarithms,
dividing by $n$, and squeezing.  For Part~3, the form
$H_n=\operatorname{diag}(\lambda_nI_p,-I_q)$ gives $S_n=\lambda_n^{q/2}$ once
$\lambda_n<1$, so $\beta=q\alpha/2$.  When $\alpha=0$ the minimum in $s_{kn}$
gives $\beta=0$.  With $a_{in}=e^{-\alpha_in+o(n)}$
and $b_{kn}=e^{-\gamma_kn+o(n)}$, the largest positive eigenvalue has rate
$\alpha_*=\min_i\alpha_i$ and
$-n^{-1}\log s_{kn}\to(\alpha_*-\gamma_k)_+/2$.  Summing over $k$ gives
$\beta=\frac12\sum_k(\alpha_*-\gamma_k)_+$.  Part~4 is
Lemma~\ref{lem:solid-angle}.  For Part~5, a supported maximal point uniquely maximizes
a linear functional and is therefore a vertex of the zonotope
$\sum_i[0,G_i]$, whose vertex count is at most
$2\sum_{j=0}^{d-1}\binom{n-1}j$.  For Part~6, repeat the proof of
Theorem~\ref{thm:poly-resolution} with the adapted cones.  The coordinate
changes have inverse norm at most $C/\min_ks_{kn}\le C/S_n$, so the density
bounds and hence the running time are polynomial in $n$, $A_n/\sigma_n$, and
$S_n^{-1}$.
\end{proof}

\subsection{Moments and typical size of the frontier}\label{app:inertia-moments}

Let $F^{(n)}_{j,m}$ be the frontier size of the adapted cone $K_{jn}$ after the
first $m$ of $n$ centered columns, and put $L_n=\min\{n\log2,\log S_n^{-1}\}$.

\begin{lemma}[Frontier moments]\label{lem:frontier-moments}
For every fixed $r>0$, uniformly in $m\le n$,
\[
 \log\E\bigl[(F^{(n)}_{j,m})^r\bigr]\le rL_n+O_{p,q,r}(\log n),
 \qquad
 \log\E\bigl[(F^{(n)}_{j,n-1})^r\bigr]\ge rL_n-O_{p,q,r}(\log n).
\]
\end{lemma}

\begin{proof}
For the upper bound, fix an integer $c\ge r$.
Lemma~\ref{lem:anisotropic-witness} allows any feasible family, so the proof
of \eqref{eq:fixed-moments-upper} applies unchanged to the prefix family
$\{0,1\}^m\times\{0\}^{n-m}$ and gives
$\E[(F^{(n)}_{j,m})^c]\le n^{C_c}\min\{2^{cm},S_n^{-c}\}$.  The right side is
at most $n^{C_c}e^{cL_n}$ for every $m\le n$, and Lyapunov's inequality passes
from $c$ to $r$. For the lower bound, the
finite estimate in the proof of Lemma~\ref{lem:typical-frontier} below gives
$F^{(n)}_{j,n-1}\ge e^{L_n}/n^{O_{p,q}(1)}$ with probability at least
$1-3/n^2$.  That estimate uses only first moments of the sum of positive-part
norms and of the collision count, so it does not depend on the present lemma.
Since $\E[X^r]\ge t^r\Prb\{X\ge t\}$ for every $t>0$, taking
$X=F^{(n)}_{j,n-1}$ and $t=e^{L_n}/n^{O_{p,q}(1)}$ proves the claim.
\end{proof}

\paragraph{A second proof for the signed cones.}
We now give a second proof, for the signed cones, of the integer-moment upper
bound used in Lemma~\ref{lem:frontier-moments}.  With
$B=\operatorname{diag}(u)(I+\mathbf1\mathbf1^\top)$, it uses the ordinary,
common-density Theorem~4 of \citet{brunsch-roeglin-2015} directly.  Fix a
base array $z$ and group words $x$ by the vector
$\sum_ix_i\lfloor z_i/u\rfloor$, with division and floor taken
coordinatewise. Add $B\delta Y_i$ to each column, where the coordinates of
the $Y_i$ are independent uniform variables on $[0,1]$. Within a group the
integer parts cancel in every comparison. In $B^{-1}$ coordinates the remaining
coefficients are bounded centers plus the independent terms $\delta Y_{ij}$.
Theorem~4 therefore bounds each group's $c$th frontier moment by a polynomial
in $n$ and $\delta^{-1}$. With $\Gamma$ groups, raising their sum to the $c$th
power costs at most $\Gamma^{c-1}$ times the sum of their $c$th powers.

Take $R=c(n+1)$ and
$\delta^{-1}=(d+1)(1+dn)(R+1)$. For $|z_{ij}|\le R+1$ there are at most
$(2+2n(R+2))^d/\prod_j|u_j|$ groups. Each coordinate shift has magnitude at
most $(d+1)\delta$. A Gaussian change of variables on $|z_{ij}|\le R$ costs
a density ratio of at most $e$; the complement contributes at most
$2^{cm}\,2dm\,e^{1/2-R}$ at prefix $m\le n$. Since
$\prod_j|u_j|=\kappa^q S_n$, these estimates bound the $c$th frontier moment
of the signed cones by $n^{C_c}\min\{2^{cm},S_n^{-c}\}$ for every positive
integer $c$, uniformly over all prefixes $m\le n$, including $m=0$.

\begin{lemma}[Typical frontier]\label{lem:typical-frontier}
Suppose $-n^{-1}\log S_n\to\beta\in[0,\infty]$ and put
$h=\min\{\beta,\log 2\}$. For $m=n$ and $m=n-1$, the quantities
$n^{-1}\log F^{(n)}_{j,m}$ converge jointly in probability to $h$.
On any common probability space with the stated Gaussian law at each $n$,
both limits hold almost surely.
\end{lemma}

\begin{proof}
Write $c_n=e^{L_n}=\min\{2^n,S_n^{-1}\}$. We bound both frontier counts
within polynomial factors of $c_n$. Fix $n\ge2$ and $m\in\{n-1,n\}$.
The first-moment upper bound in Theorem~\ref{thm:fixed-inertia}, applied
to $m$ columns with the spectrum at $n$, gives $\E F^{(n)}_{j,m}\le n^C c_n$
after increasing $C$. Markov's inequality bounds the probability that the
count exceeds $n^{C+2}c_n$ by $n^{-2}$.

For the lower bound, the sum of the norms of the positive parts of the $m$
columns has expectation at most $C_p n$. Except with probability $n^{-2}$,
it is at most $C_p n^3$. On this event the net argument of
Appendix~\ref{app:inertia-lower} applies with transverse box widths
$C' n^3s_{kn}$ in all $q$ negative coordinates. Let $P$ count ordered pairs
of distinct words in the same box. A pair at Hamming distance $\ell\ge1$
has difference distributed as $N(0,\ell I_q)$, so its collision probability
is at most $C_{p,q} n^{3q}S_n$. Thus $\E P\le C_{p,q}4^m n^{3q}S_n$. Except with
probability $n^{-2}$, the same bound holds for $P$ with an extra factor $n^2$.
On the intersection of these two events the net gives
\[
 F^{(n)}_{j,m}\ge \frac{1}{3^q}\frac{4^m}{2^m+P}
 \ge \frac{c_n}{3^q(2+C_{p,q} n^{3q+2})}.
\]
The second inequality holds because $c_n\le 2\cdot 2^m$ and $c_n S_n\le1$.
Gaussian subset sums are distinct almost surely, so these estimates also
count distinct aggregates.

A union bound over the two prefixes gives failure probability at most
$6/n^2$. Off these failure events, each normalized logarithm differs from
$L_n/n$ by $O_{p,q}(\log n/n)$, and $L_n/n\to h$. This proves the joint
limit in probability. The failure probabilities are summable, so the first
Borel--Cantelli lemma gives both limits almost surely on any such coupling.
\end{proof}

\section{Proof of Lemma~\ref{lem:random-subset-sum}}\label{app:random-subset-sum}

The random-subset-sum theorem concerns uniform variables, so our first proof
finds enough uniform variables hidden inside the Gaussians.  A second proof
truncates the Gaussians instead and applies Lueker's corollary for bounded
laws.  Lean checks this second route, taking that corollary as an external
input.  The appendix ends with a weaker Gaussian-shift estimate.  It gives
only an inverse-polynomial chance of an exponentially accurate subset sum,
but that suffices for the hardness reductions of Section~\ref{sec:concave}.

\begin{proof}[Proof of Lemma~\ref{lem:random-subset-sum}]
We import the random-subset-sum theorem of \citet{lueker-1998} in the
normalized form of \citet{da-cunha-et-al-2023}.  There is a constant
$C_{\mathrm{rss}}>0$ with the following property.  Let $U_1,\ldots,U_k$ be
independent and uniform on $[-1,1]$, let $0<\eta<1/3$, and suppose
$k\ge C_{\mathrm{rss}}\log(1/\eta)$.  Then with probability at least $1-\eta$,
every target in $[-1,1]$ is within $\eta$ of a subset sum of the $U_i$.

Gaussian variables are neither uniform nor bounded, so we first extract
uniform variables from them.  Let $\varphi$ be the standard normal density, and
put $\vartheta=2\varphi(1)\in(0,1)$.  The function
$(\varphi-\frac\vartheta2\mathbf1_{[-1,1]})/(1-\vartheta)$ is a probability
density.  Hence $N(0,1)$ is the mixture
$\vartheta\,U[-1,1]+(1-\vartheta)\,\mathcal H$ for some law $\mathcal H$.
Couple the $a_i$ through independent mixture indicators, and let
$K\sim\mathrm{Bin}(m,\vartheta)$ count the uniform components.  Chernoff's
inequality gives $\Prb\{K<\vartheta m/2\}\le e^{-\vartheta m/8}$.  Put
$\eta_m=\exp(-\vartheta m/(4C_{\mathrm{rss}}))$.  Conditional on the
indicators, the uniform components are independent and uniform on $[-1,1]$.
On the event $K\ge\vartheta m/2$ there are at least
$C_{\mathrm{rss}}\log(1/\eta_m)=\vartheta m/4$ of them, and $\eta_m<1/3$ for
large $m$.  The imported theorem therefore gives, with conditional probability
at least $1-\eta_m$, a subset of the uniform components whose sum lies within
$\eta_m$ of $1/4$.  Take $c_0=\vartheta/(4C_{\mathrm{rss}})$, so that
$\eta_m=e^{-c_0m}$, and $c_1=\min\{\vartheta/8,c_0\}$.  A union bound over the
two failure events gives
$\Prb\{R_m(a;1/4)>e^{-c_0m}\}\le e^{-\vartheta m/8}+e^{-c_0m}\le2e^{-c_1m}$.
\end{proof}

\paragraph{A bounded-law proof.}
The second proof truncates the Gaussians and applies Corollary~3.3 of
\citet{lueker-1998}, which covers bounded laws.  Lean checks this proof and
takes one consequence of that corollary as an external hypothesis.
Set $Y_i=a_i\mathbf1_{\{|a_i|\le1\}}$. Every subset sum of the $Y_i$ is a
subset sum of the $a_i$, since we may discard the indices at which truncation
set a term to zero. The $Y_i$ are independent and bounded, and their common
law dominates $\varphi(1)$ times Lebesgue measure on $[-1,1]$.  That law
therefore has a uniform component, even though the rest of its mass includes
an atom at zero.
Write $\mu_-=\E\min(Y_i,0)<0$ and $\mu_+=\E\max(Y_i,0)>0$.
For sufficiently small fixed $\xi>0$, the interval
$[(\mu_-+\xi)m,(\mu_+-\xi)m]$ eventually contains any fixed target $t$.
Lueker's corollary concerns how closely the subset sums of the $Y_i$ cover
this interval.  It bounds their expected covering gap by
$C_{\mathrm{L}}e^{-\alpha_{\mathrm{L}}m}$ for some constants
$C_{\mathrm{L}},\alpha_{\mathrm{L}}>0$.  No target in the interval has
residual larger than this gap, so the expected residual of the bounded sample
at $t$ is at most $C_{\mathrm{L}}e^{-\alpha_{\mathrm{L}}m}$.  This pointwise
bound is the consequence that Lean takes as given.
By Markov's inequality, the residual at $t$ exceeds
$e^{-\alpha_{\mathrm{L}}m/3}$ with probability at most
$C_{\mathrm{L}}e^{-2\alpha_{\mathrm{L}}m/3}$, which is at most
$e^{-\alpha_{\mathrm{L}}m/3}$ for all large $m$.  Discarding the zeroed
indices transfers the subset to the Gaussian sample.  Taking $t=1/4$, we get
$R_m(a;1/4)\le e^{-\alpha_{\mathrm{L}}m/3}$ except with probability at most
$e^{-\alpha_{\mathrm{L}}m/3}$, which proves the lemma with
$c_0=c_1=\alpha_{\mathrm{L}}/3$.

\paragraph{A weaker Gaussian-shift estimate suffices for the hardness reductions.}
The Lean proof of Theorem~\ref{thm:concave-endpoint} uses only an
inverse-polynomial chance of a hit, meaning a subset sum within $2^{1-m}$ of
$1/4$.  The proof of Theorem~\ref{thm:window} relies on the same estimate.
Take $m$ independent standard Gaussian coefficients, and treat the first as an
anchor that every subset must contain.  The second-moment estimate in the
proof of Theorem~\ref{thm:rank-two-negative} (Appendix~\ref{app:negative}),
applied with $N=m$ and $m-1$ free coefficients, gives probability at least
$1/(16m)$ that such a subset has sum within $2^{1-m}$ of zero.
If the first coefficient is drawn from $N(1/4,1)$ instead, then with
probability at least $1/(16m)$ some subset sum lies within $2^{1-m}$ of $1/4$,
because the shift adds exactly $1/4$ to every sum that contains the anchor.
The likelihood ratio of $N(1/4,1)$ to $N(0,1)$ has second moment $e^{1/16}$
under $N(0,1)$.  By Cauchy--Schwarz, the shifted probability of a hit is
therefore at most $e^{1/32}$ times the square root of the original one.
Hence, under the original law, a hit has probability at least
$e^{-1/16}/(16m)^2\ge1/(1024m^2)$.

The reduction runs the hypothetical algorithm on two independent halves of
the search input, as in the proof of Theorem~\ref{thm:concave-endpoint}.  Both
halves hit with probability at least $1/(1024^2m^4)$. If the mean running time
on one half is at most $P(m)$, a cap of $4\cdot1024^2m^4P(m)$ on each call
retains at least half this probability by Markov's inequality and a union
bound. Guessing the precision once, with the exponent $D$ from that proof,
costs a further factor of at most $2m^D$. These bounds suffice for the same
lattice contradiction, including when the two calls share a random tape.
For an odd input length $N$, the Lean proof uses the exponent $3+\delta/2$ in
\eqref{eq:vv-threshold}.  The consequence of Assumption~\ref{ass:vv} holds for
every fixed $\delta>0$, so it covers this exponent too.

\clearpage
\section{Formal verification and reproducibility}\label{app:verification}

Table~\ref{tab:lean-coverage} lists the results Lean checks and the external
hypotheses used by those proofs. The continuous upper bounds count exact
real operations. The rounded upper bounds charge schoolbook bit operations.

\noindent\begin{minipage}{\linewidth}
\captionsetup{type=table}
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}
  >{\raggedright\arraybackslash}p{.40\linewidth}
  >{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
\textbf{Result group} & \textbf{What Lean checks} & \textbf{External inputs} \\
\midrule
Geometry and exactness (Sections~\ref{sec:model}--\ref{sec:cones}) &
Vertex enumeration, rational reduction, cone construction, exact Pareto
recurrences and worked examples. &
Weak NP-completeness of Subset Sum for Proposition~\ref{prop:hard}. \\
\addlinespace
Gaussian work bounds (Section~\ref{sec:smoothing}, Appendix~\ref{app:smoothing-proofs}) &
Uniform-box and covariance-splitting proofs of expected work.
Higher work moments. &
Theorem~\ref{thm:br} for independent uniform coefficients. The covariance
proof uses its quasiconcave-density case at the second moment. \\
\addlinespace
Rounded upper bounds (Proposition~\ref{prop:rounded} and Corollary~\ref{cor:common-precision}(1)) &
Dyadic comparisons, operand lengths and expected schoolbook bit cost, for
fixed forms and for the planar family $H_\lambda$ with $\lambda$ in the
input. &
Theorem~\ref{thm:br} at the fourth moment. \\
\addlinespace
Directional algorithms (Section~\ref{sec:directions}, Appendix~\ref{app:directions-proofs}) &
Gaussian near-winner count, positive and flat-margin algorithms, square
completion and residual covariance split. &
\textemdash \\
\addlinespace
Directional hardness (Section~\ref{sec:obstructions}, Appendix~\ref{app:directions-proofs}) &
Witness decoding, padding probability, rounding, rank loss and capped
success. &
Subset Sum NP-completeness and $\mathrm{NP}\ne\mathrm{RP}$ for the flat
switch and rank-three padding. The ternary-search consequence of
Assumption~\ref{ass:vv} for rank two. \\
\addlinespace
Prescribed witnesses (Section~\ref{sec:witness-lists}, Appendix~\ref{app:witness}) &
List construction and cost, including ties after rounding, and one-sided
testing with isolation. &
Isolation lemma and Subset Sum NP-completeness for
Corollary~\ref{cor:no-witness-reduction}. \\
\addlinespace
Curvature and runtime (Section~\ref{sec:shrinking}, Appendices~\ref{app:shrinking-proofs}--\ref{app:inertia}) &
Apertures, occupancy, frontier entropy and runtime exponents for both
filters, including the almost-sure frontier law on any common probability
space. &
Theorem~\ref{thm:br} for work bounds. Classical maxima comparison bound in
Theorem~\ref{thm:runtime-laws}. \\
\addlinespace
Block and anisotropic estimates (Appendices~\ref{app:blocks} and~\ref{app:inertia}) &
Block moments and work bounds for integer boxes. In the anisotropic proof,
direct counting for short inputs and adaptive boxes for larger inputs. &
The deterministic tuple reconstruction of \citet{brunsch-roeglin-2015}.
Their Theorem~40 supplies the anisotropic single-block bound. \\
\addlinespace
Rounded curvature hardness (Section~\ref{sec:concave}, Appendix~\ref{app:random-subset-sum}) &
Fixed-target estimates, two-copy reduction, rounding, integer masking
and capped calls. &
Corollary~3.3 of \citet{lueker-1998} for Lemma~\ref{lem:random-subset-sum}.
The ternary-search consequence of Assumption~\ref{ass:vv} for the hardness
reductions. \\
\bottomrule
\end{tabular}
\caption{What Lean checks for each group of results, and the
external inputs that the formal proofs take as hypotheses.  The reductions
in the rows on directional hardness and rounded curvature hardness also take
the sampler and clock conventions of
Section~\ref{sec:conventions}, including law transfer and finite-input
access, as explicit hypotheses.}
\label{tab:lean-coverage}
\end{minipage}\par\medskip

\Needspace{5\baselineskip}
The companion archive \nolinkurl{half-full-reproducibility.zip} contains
the Lean formalization, figure data and generator, and Python checks.
The declaration index \nolinkurl{papers/half-full/LEAN-INDEX.md} identifies
the formal statement and external hypotheses for each numbered item.
The archive's \nolinkurl{README.md} gives build and verification instructions.

The figure generator reproduces the data from fixed random seeds. The
Python checks compare the dynamic programs, directional lists, and
hardness constructions with exhaustive enumeration on small instances.

\section*{AI assistance}
Generative AI tools, including OpenAI's ChatGPT and Codex, assisted with
literature searches, developing and reviewing proof arguments, drafting and
revising the manuscript, and writing code for the figures and Lean
formalization. The author takes responsibility for the paper.
Appendix~\ref{app:verification} describes the scope of the Lean checks and
their external inputs.

\bibliographystyle{plainnat}
\bibliography{references,extra}

\end{document}